\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,mathtools,mathrsfs,fullpage}
\usepackage[shortlabels]{enumitem}
\usepackage[pagebackref,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{\ifnum#1>0\quad#2\fi}

\allowdisplaybreaks[2]
\makeatletter
\renewcommand*\l@section{\@tocline{1}{0pt}{1pc}{}{\small}}
\renewcommand*\tocsection[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.3em][l]{#1#2.}}}#3}
\makeatother
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\AH}{AH}
\newcommand{\UAH}{\widetilde{\AH}}
\newcommand{\A}{\mathbb A}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\im}{im}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textup{doi:}\nolinkurl{#1}}}
\title{Fusion product on compactly supported cohomology of arc contact loci}
\hypersetup{pdftitle={Fusion product on compactly supported cohomology of arc contact loci}}
\address{Department of Mathematics, KU Leuven, Celestijnenlaan 200B,
3001 Leuven, Belgium; YMSC, Tsinghua University, 100084 Beijing, China;
BCAM, Mazarredo 14, 48009 Bilbao, Spain}
\email{nero.budur@kuleuven.be}
\date{19 December 2026}
\begin{document}

\begin{abstract}
For a hypersurface germ \(f:(\C^N,0)\to(\C,0)\), we construct
a fusion product on the compactly supported cohomology of arc contact loci. This updates the additive spectral sequence of Budur-Bobadilla-L\^e-Nguyen \cite{BBLN} to a multiplicative one, and leads to a multiplicative formulation of the Arc-Floer Conjecture, namely that this fusion product is the pair-of-pants product on fixed-point Floer cohomology of iterates of the monodromy for a germ with an isolated singularity.
\end{abstract}
\maketitle
\begingroup\small\tableofcontents\endgroup

\section{Introduction}\label{sec:intro}

The additive Arc--Floer conjecture of
\cite[Conjecture~1.5]{BBLN} relates the compactly supported cohomology
of restricted contact loci to the Floer groups of iterates of Milnor
monodromy. On the Floer side, the pair of pants multiplies classes
at two iterates and adds their orders. What operation on contact
loci could account for this multiplication? We construct a product
from principal parts of arcs. Theorem~\ref{main:fusion}
gives the algebraic construction, and
Conjecture~\ref{conj:multiplicative-arc-floer} formulates the
comparison with the pair of pants.

Let \(f:(\C^N,0)\to(\C,0)\) be a holomorphic germ with an isolated
critical point, where \(N\ge2\), and put \(d=N-1\). Fix a source
coordinate \(t\). We consider the centered jet space
\(V_m=(t\C[t]/(t^{m+1}))^N\) and two contact loci:
\begin{equation}\label{eq:intro-R}
 \begin{split}
 R_m&=\{\gamma\in V_m:f(\gamma(t))\equiv t^m\pmod{t^{m+1}}\},\\
 X_m&=\{\gamma\in V_m:f(\gamma(t))\equiv a t^m\pmod{t^{m+1}}
                         \text{ for some }a\in\C^\times\}.
 \end{split}
\end{equation}
The leading coefficient defines
\(\operatorname{ac}_m:X_m\to\C^\times\), and
\(R_m=\operatorname{ac}_m^{-1}(1)\). These are reduced complex
algebraic varieties, defined by the Taylor polynomial of \(f\) through
degree \(m\). The restricted locus \(R_m\) is denoted
\(\mathcal X_m(f,\{0\})\) in \cite{BBLN,BDL}.

A contact jet of order \(m\) records how a parametrized curve meets
the hypersurface. To multiply classes at orders \(m\) and \(\ell\),
we place their principal parts at two distinct points and expand at
infinity. The contact condition at infinity controls the supports of
relative cycles at the two points. This gives a product even when
the contact loci are singular.

For the restricted loci we use the shifted grading
\begin{equation}\label{eq:full-restricted-algebra-intro}
 \AH_m^j(f)=H_c^{2md+j}(R_m;\Q),\qquad
 \AH^*(f)=\Q1\oplus\bigoplus_{m\ge1,\ j\in\Z}\AH_m^j(f).
\end{equation}
The shift is additive in the order and gives the grading suggested
by the additive Arc--Floer question. Indeed, putting \(j=i+d\) gives
\(2md+j=i+(2m+1)d\), the compact-support exponent in
\cite[Remark~1.2 and Conjecture~1.3]{BDL}.
For the unrestricted loci the angular trace requires one further shift.
\begin{equation}\label{eq:full-unrestricted-algebra-intro}
 \UAH_m^j(f)=H_c^{2md+j+1}(X_m;\Q),\qquad
 \UAH^*(f)=\Q1\oplus\bigoplus_{m\ge1,\ j\in\Z}\UAH_m^j(f).
\end{equation}
In both cases \(m\) is the contact order. We adjoin a scalar unit
of order and degree zero. The full restricted algebra
contains the degree-zero subalgebra
\begin{equation}\label{eq:object}
 \AH^0(f)=\Q1\oplus\bigoplus_{m\ge1}H_c^{2md}(R_m;\Q).
\end{equation}
Since \(df(0)=0\), both order-one loci are empty. We also use
fusion and source rotation for smooth and nonisolated germs in the
examples. These constructions use only finite Taylor polynomials.

\subsection{Restricted fusion and the multiplicative Arc--Floer conjecture}

Relative Alexander duality identifies
\begin{equation}\label{eq:intro-AD}
 \AH_m^j(f)\simeq H_{2m-j}(V_m,V_m\setminus R_m;\Q).
\end{equation}
For a finite collection of relative cycles, sufficiently large
separation of the poles sends the boundary of each exterior product
into the outgoing complement. This support statement replaces the
need for a map \(R_m\times R_\ell\to R_{m+\ell}\).

\begin{mainthm}[Restricted fusion]\label{main:fusion}
There are associative products
\[
 \star:\AH_m^i(f)\otimes\AH_\ell^j(f)
       \longrightarrow\AH_{m+\ell}^{i+j}(f),\qquad
 a\star b=(-1)^{ij}b\star a.
\]
They make \(\AH^*(f)\) a unital bigraded algebra, natural under analytic
changes of ambient coordinates. If
\(T_m\gamma(t)=\gamma(e^{2\pi i/m}t)\), then
\[
 T_{m+\ell}^*(a\star b)=(T_m^*a)\star(T_\ell^*b).
\]
\end{mainthm}

Let \(\phi\) be positive Milnor monodromy, exact and equal to the
identity near the boundary of the Milnor fiber. Write
\(\mathrm{HF}^j(\phi^m,+;\Q)\) for fixed-point Floer cohomology
with a small positive Reeb perturbation. We grade a generator \(x\)
by \(j=d-\mu_{\mathrm{CZ}}(x)\) in the determinant trivialization
given by the residue form
\(df\wedge\Omega_f=dx_1\wedge\cdots\wedge dx_N\).

We propose the following multiplicative version of the comparison
of groups in \cite[Conjecture~1.5]{BBLN}.

\begin{conjecture}[Multiplicative Arc--Floer conjecture]
\label{conj:multiplicative-arc-floer}
For \(f\) with an isolated critical point at \(0\), restricted
fusion and the finite-slope pair-of-pants product with the markers
below give isomorphic unital algebras bigraded by \((m,j)\),
\[
 \Q1\oplus\bigoplus_{\substack{m>0\\j\in\Z}}
        H_c^{2md+j}(R_m;\Q)
 \ \simeq\
 \Q1\oplus\bigoplus_{\substack{m>0\\j\in\Z}}
        \mathrm{HF}^j(\phi^m,+;\Q).
\]
\end{conjecture}

For \(n=m+\ell\), use slopes \(m\varepsilon,\ell\varepsilon,
n\varepsilon\) below all positive Reeb periods, with continuation
inside this interval. The two positive ends at \(0,1\) are the
ordered inputs and the negative end at \(\infty\) is the output.
Use the angular map \(\arg Q/(2\pi)\) for
\[
 Q(Z)=Z^{-m}(Z-1)^{-\ell}.
\]
At \(0,1,\infty\) mark the positive real rays of the local roots of
\(Q\) of orders \(m,\ell,n\) with respective leading terms
\[
 e^{-\pi\mathrm i\ell/m}/Z,\qquad 1/(Z-1),\qquad 1/Z .
\]
Take the path to \(1\) along \(Z>1\). For the other path pass
above \(1\) and approach the chosen ray at \(0\) with lifted argument
of \(Z\) tending to \(-\pi\ell/m\). The increment of the lifted
argument of \(Q\) is zero along both paths. These choices match
the roots in \eqref{fus:parameters}. The conjecture asks for a
single identification at each order that respects every product
in which that order occurs.

\subsection{Unrestricted fusion and source rotation}

Since \(\operatorname{ac}_m(\gamma(\lambda t))=
\lambda^m\operatorname{ac}_m(\gamma)\), the circle acts on \(X_m\)
and its subgroup of \(m\)-th roots of unity preserves \(R_m\).
To relate these symmetries, set
\[
 C_m^j=\AH_m^j(f)^{T_m^*},\qquad
 C=\Q1\oplus\bigoplus_{m\ge1,j\in\Z}C_m^j.
\]
Theorem~\ref{main:fusion} makes \(C\) a subalgebra. Let
\(\vartheta\) denote an exterior generator of degree \(1\), so
\(\vartheta^2=0\) and
\(a\vartheta=(-1)^{|a|}\vartheta a\) for a homogeneous class \(a\)
of degree \(|a|\).

\begin{mainthm}[Unrestricted fusion and BV]\label{main:unrestricted}
There are canonical identifications
\[
 \UAH_m^j(f)\simeq C_m^j\oplus\vartheta C_m^{j-1}.
\]
Under these identifications, tensoring restricted fusion with exterior
multiplication defines a unital, associative, graded-commutative product
on
\[
 \UAH^*(f)\simeq
 \Q1\oplus\bigoplus_{m\ge1}(C_m^*\oplus\vartheta C_m^*).
\]
In particular, \(\vartheta1\) is not adjoined at order zero. The operator
induced by source-circle rotation has degree \(-1\) and is
\[
 \Delta(a_m)=0,\qquad \Delta(\vartheta a_m)=m a_m
 \quad(a_m\in C_m^*).
\]
It squares to zero and is a differential operator of order at most two
for this product. Thus \(\UAH^*(f)\) is a Batalin--Vilkovisky algebra.
Its underlying compact-support product has degree \(-1\):
\[
 H_c^k(X_m)\otimes H_c^h(X_\ell)
 \longrightarrow H_c^{k+h-1}(X_{m+\ell}).
\]
\end{mainthm}

The identification is normalized by the actual leading coefficient:
the cover \((\lambda,\gamma)\mapsto\gamma(\lambda t)\) has
\(\operatorname{ac}_m=\lambda^m\). This accounts for the coefficient
\(m\) in \(\Delta\). Section~\ref{sec:unrestricted} constructs the
identification by finite-cover trace and proves the BV identity.
The construction does not require degeneration of a spectral sequence.

\subsection{Fusion with local coefficients}

With constant coefficients, the angular cover recovers the
invariant part of restricted cohomology. Varying the coefficients
recovers the other eigenspaces together with their multiplication.
Fix a cyclotomic field \(K\subset\C\) containing the roots of unity
under consideration. For such a root \(\chi\) let \(\mathcal L_\chi\)
be the rank-one \(K\)-local system on \(\mathbb G_m\) of positive
holonomy \(\chi\), with fiber at \(1\) identified with \(K\). Put
\[
 \AH_{m,\chi}^j=\ker(T_m^*-\chi\mid\AH_m^j(f)\otimes K),
 \qquad
 U_{m,\chi}^j=H_c^{2md+j+1}
       (X_m;\operatorname{ac}_m^*\mathcal L_\chi).
\]

\begin{mainthm}[Fusion with local coefficients]
\label{main:character-fusion}
There are natural isomorphisms of mixed Hodge structures over \(K\)
\[
 U_{m,\chi}^j\simeq
 \AH_{m,\chi}^j\oplus\AH_{m,\chi}^{j-1}(-1).
\]
Restricted and unrestricted fusion give products
\[
 \begin{aligned}
 \AH_{m,\chi}^i\otimes\AH_{n,\psi}^j
      &\longrightarrow\AH_{m+n,\chi\psi}^{i+j},\\
 U_{m,\chi}^i\otimes U_{n,\psi}^j
      &\longrightarrow U_{m+n,\chi\psi}^{i+j}.
 \end{aligned}
\]
Both products vanish unless \(\chi^n\psi^m=1\).
On the unrestricted summands the lifted circle action gives a
BV operator with \(\Delta(a)=0\) and
\(\Delta(\vartheta a)=m a\) at order \(m\).
The resolution filtration and its localization maps respect
the decomposition into characters, with products multiplying characters.
\end{mainthm}

Section~\ref{sec:local-system-fusion} proves the theorem and
identifies the coefficient systems on the resolution strata.
Over \(\Q\) the projectors onto Galois orbits retain the rational
decomposition.

\subsection{Hodge realization and the resolution filtration}

Both products are morphisms of rational mixed Hodge structures and
have compactly supported algebraic de Rham realizations. More precisely,
\(\vartheta\) has Tate type \(\Q(-1)\), and
\[
 \UAH_m^j(f)\simeq C_m^j\oplus C_m^{j-1}(-1),\qquad
 \Delta:\UAH_m^j(f)\longrightarrow\UAH_m^{j-1}(f)(-1)
\]
are statements in mixed Hodge structures. Section~\ref{sec:derham-mhs}
proves these assertions using algebraic compact-support specialization
for restricted fusion and finite descent for unrestricted fusion.
Period comparison identifies the de Rham products with the complexifications
of the Betti products. No field of definition
over \(\Q\) is imposed on \(f\). The localization approach is inspired
by \cite[Sections~3.1--3.2, equation~(3.2)]{DeRhamLoops}.

Choose a polynomial representative as in
Section~\ref{sec:resolution-strata}. Fix a bound \(M\) and a projective
\(M\)-separating log resolution \(h:Y\to\C^N\) of \((f,\{0\})\),
working over an affine neighborhood of the origin. Write
\[
 \operatorname{div}(f\circ h)=\sum_iN_iE_i,\qquad
 K_{Y/\C^N}=\sum_i(\nu_i-1)E_i.
\]
Here \(M\)-separating means that \(N_i+N_s>M\) whenever distinct
components \(E_i,E_s\) meet. Choose nonnegative integers \(b_i\) such
that \(\mathcal O_Y(-\sum_i b_iE_i)\) is relatively very ample and
generated, and set
\[
 \mathfrak a=h_*\mathcal O_Y(-\textstyle\sum_i b_iE_i).
\]
The BBLN filtration is the ideal-order filtration for \(\mathfrak a\).
We use its decreasing cohomological indexing \(P^p\), in which the
layer has ideal order \(-p\).

For \(E_i\subset h^{-1}(0)\), let
\(E_i^\circ=E_i\setminus\bigcup_{s\ne i}E_s\). Its angular cover
\(T_i\to E_i^\circ\) is locally
\[
 T_i=\{(x,a):u(x)a^{N_i}=1\},\qquad f\circ h=u z^{N_i},
\]
where \(a\) is a nonzero normal vector to \(E_i\) and \(z\) is its
local normal coordinate. This equation is unchanged by changing the
normal frame. If \(N_i\mid m\), put
\(k_i=m/N_i\) and \(a_i(m)=k_i(\nu_i-N_i)\).

The additive spectral sequence of \cite[Theorem~1.1]{BBLN} computes
the compactly supported cohomology of \(R_m\) for each fixed \(m\).
Theorem~\ref{main:spectral} gives its multiplicative refinement
over \(\Q\), pairing different contact orders on every page.

\begin{mainthm}[Multiplicative BBLN spectral sequence]
\label{main:spectral}
For the common choices above and \(m\le M\), there is a spectral
sequence of mixed Hodge structures
\begin{equation}\label{eq:intro-spectral}
 E_1^{p,q}(m)=
 \bigoplus_{\substack{E_i\subset h^{-1}(0),\ N_i\mid m\\-k_i b_i=p}}
 H_c^{p+q+2a_i(m)}(T_i;\Q)(a_i(m)-md)
 \ \Longrightarrow\ \AH_m^{p+q}(f).
\end{equation}
Fusion induces products
\[
 E_r^{p,q}(m)\otimes E_r^{p',q'}(\ell)
 \longrightarrow E_r^{p+p',q+q'}(m+\ell),\qquad m+\ell\le M,
\]
which are morphisms of mixed Hodge structures and satisfy the graded
Leibniz rule. The limiting algebra is \(\operatorname{Gr}_P\AH^*(f)\)
in this range. The first-page product is the explicit algebraic
specialization of Proposition~\ref{prop:eone-specialization}.

The same ideal-order filtration on \(X_m\) gives a multiplicative
spectral sequence converging to \(\UAH_m^*(f)\), with
\begin{equation}\label{eq:intro-unrestricted-spectral}
 \widetilde E_r^{p,q}(m)=E_r^{p,q}(m)^{T_m^*}
       \oplus\vartheta E_r^{p,q-1}(m)^{T_m^*}.
\end{equation}
Here \(\vartheta\) carries the Tate twist \((-1)\), has filtration degree
zero, and satisfies
\(d_r(\vartheta x)=-\vartheta d_r(x)\).
The source-circle operator is \(\Delta(\vartheta x)=m x\) on every page,
and \(d_r\Delta+\Delta d_r=0\). On the divisor summands of the first
page, taking invariants replaces \(H_c^*(T_i)\) by
\(H_c^*(E_i^\circ)\).
\end{mainthm}

The multiplicative assertion requires a common ideal for the input and
output orders. A fixed ideal defines a filtered algebra in all contact
orders; its layers need not retain the single-divisor description
\eqref{eq:intro-spectral} beyond a chosen separating range.
The intrinsic mixed Hodge algebra is independent of the resolution.
The filtration can change with \(\mathfrak a\); equal integral closures
give the same filtration, and taking a power reindexes it.
The de Rham description reduces a diagonal cup-product formula to a
normal-residue calculation. We prove that calculation for the leading
homogeneous-fiber model; its assertion for every divisor is stated
separately as Conjecture~\ref{conj:first-page-cup}.

The weight argument in the proof of \cite[Proposition~1.2]{BBLN}
bounds the pages on which rational differentials can be nonzero.
Theorem~\ref{main:degeneration} gives sufficient conditions for
all these differentials to vanish.

The weight filtration gives effective degeneration criteria. For clarity,
twisting the order-\(m\) page by \((md)\) changes its summands to
\(H_c^{j+2a_i(m)}(T_i)(a_i(m))\), where \(j=p+q\).

\begin{mainthm}[Weight criteria]\label{main:degeneration}
The spectral sequence \eqref{eq:intro-spectral} degenerates at \(E_1\)
under either of the following hypotheses:
\begin{enumerate}
\item every \(H^s(T_i;\Q)\) is pure of weight \(s\);
\item every \(H^s(T_i;\Q)\) is pure of weight \(2s\), and no possible
source and target of a differential have discrepancy shifts differing
by \(a_{\rm target}=a_{\rm source}-1\).
\end{enumerate}
Under the purity hypothesis in (2), its numerical condition holds
if \(\nu_i=cN_i\) with one constant \(c\) on all contributing divisors.
Indeed, for fixed \(m\) all shifts are then \(m(c-1)\).
Vanishing of odd cohomology on every \(T_i\) is another sufficient
condition.
Each conclusion also gives degeneration of the unrestricted sequence.
More generally, that sequence degenerates whenever the invariant part
of the restricted sequence does.
\end{mainthm}

Section~\ref{sec:degeneration} proves these criteria and a separate
criterion for degree zero. It distinguishes them from the
degeneration results for essential central arrangements and
semihomogeneous singularities. For plane curves, the open-and-closed
decomposition of \cite{BDL} groups several divisor strata together;
the ungrouped BBLN sequence can have nonzero differentials, as the cusp
calculation in Section~\ref{sec:examples} illustrates. Degeneration
at a single order computes the associated graded vector space there.
For the resulting identifications to respect products, we use the
same ideal for both inputs and the output, with degeneration at all
three orders.

\subsection{Marked theta bases in every degree}

The resolution varieties give labels for classes, but connecting maps
can kill these classes and surviving classes need not have preferred
lifts. A \emph{marking} consists of an ordered resolution filtration,
ordered angular homology generators, and ordered absolute linear
functionals on the cohomology of its closed stages. These data are
realized by affine models and Lefschetz flags in
Section~\ref{sec:marked-angular-basis}.

\begin{mainthm}[Marked theta bases]\label{main:basis}
A marking determines rational bases
\(\{\theta_{m,j,\lambda}\}_\lambda\) of every \(\AH_m^j(f)\), compatible
with the chosen filtration. They are obtained from the actual
localization kernels and cokernels, followed by unique lifts normalized
by the specified absolute functionals. The construction commutes with
isomorphisms transporting the marking and requires no degeneration
assumption. Applying the finite invariant projector, retaining an ordered
independent set in each filtration degree, and taking the two copies
\(a,\vartheta a\) gives filtration-compatible marked bases of
\(\UAH_m^*(f)\).
\end{mainthm}

The marking fixes the choices in this vector-space construction.
The normalized lifts need only be rational linear maps.
The examples include classes killed by
localization and symmetries that prevent an invariant unmarked basis.

\subsection{The degree-zero subalgebra}

We study finite generation of the restricted subalgebra \(\AH^0(f)\)
by relating successive orders. The unrestricted group
\(\UAH_m^0(f)=C_m^0\oplus\vartheta C_m^{-1}\) can also receive
classes from restricted degree \(-1\). On the restricted groups
we construct maps of rational vector spaces
\[
 D_m:\AH_{m+1}^0(f)\longrightarrow\AH_m^0(f),\qquad m\ge1.
\]
They are defined by the family
\begin{equation}\label{eq:intro-lowering-family}
 \mathcal Z_m=\{(\gamma,b)\in V_{m+1}\times\C:
 f(\gamma(t))\equiv b t^m+t^{m+1}\pmod{t^{m+2}}\},
\end{equation}
using generization along the positive real ray, source rescaling, and
the affine trace. With target twist \((-d)\), these maps are morphisms
of mixed Hodge structures.

\begin{mainthm}[Compatibility and stabilization]\label{main:stable}
For \(x\in\AH_{k+1}^0(f)\), \(y\in\AH_\ell^0(f)\), and \(k,\ell\ge1\),
\begin{equation}\label{eq:intro-balance}
 D_{k+\ell}(x\star y)=(D_kx)\star y.
\end{equation}
If \(f^{-1}(0)\) is normal with a canonical singularity, then \(D_m\)
is an isomorphism for all sufficiently large \(m\ge M_0\). In that case
\[
 \AH_i^0(f)\star\AH_j^0(f)=0\quad(i\ge M_0,\ j>0),
\]
and \(\AH^0(f)\) is finitely generated over \(\Q\) if and only if
\(\AH_{M_0}^0(f)=0\).
\end{mainthm}

For \(e=\operatorname{mult}_0(f)\), the additive description of
\(H_c^*(R_e)\) in terms of the Milnor fiber of the initial form
is given in \cite[Proposition~1.6]{BBLN}.
Proposition~\ref{prop:deep-cup} gives a multiplicative refinement
using restriction and affine trace at all orders \(ke\), \(k\ge1\).

Theorem~\ref{thm:jacobian-stability} gives an explicit bound for
\(M_0\). Compatibility is proved separately in
Section~\ref{sec:balancing}. It combines with the leading-fiber cup
formula of Proposition~\ref{prop:deep-cup} to determine the complete
degree-zero multiplication for a smooth projective tangent cone.

For the plane cusp \(f=y^2-x^3\) the degree-zero algebra is just
\(\Q\). Nevertheless the full algebra detects the intersection
pairing on the punctured elliptic curve \(\{y^2-x^3=1\}\).
It also has products of classes supported on different components.
At orders \(4\) and \(4\), the two opposite signs of the leading
\(y\)-coefficient give three times a trace class at order \(8\).
Section~\ref{sec:plane-cusp} computes all orders of this
example, including source monodromy and the unrestricted BV operator.

\subsection{Organization}
Sections~\ref{fus:section} and~\ref{sec:unrestricted} construct
restricted and unrestricted fusion and describe source rotation.
Section~\ref{sec:compact-specialization} develops the specialization
map used in Section~\ref{sec:derham-mhs} to realize the products in
mixed Hodge structures and algebraic de Rham cohomology.
Section~\ref{sec:local-system-fusion} treats the character decomposition.
Sections~\ref{sec:resolution-strata}--\ref{sec:marked-angular-basis}
develop the resolution filtration and marked bases.
Sections~\ref{sec:contact-examples}--\ref{sec:ordinary-arc} study
multiplication through the leading fiber and adjacent orders.
Section~\ref{sec:examples} includes the quadratic surface, a cubic
fourfold fiber and a mixed product for \(D_4\), as well as examples
showing the role of the markings.

\subsection{Conventions}
All unspecified homology and cohomology groups have coefficients in
\(\Q\). Homology without a superscript is ordinary singular homology;
\(\mathrm{BM}\) denotes Borel--Moore homology. We write
\(\mathbb G_m=\C^*\), \(\mathbb A^r=\C^r\), and
\(\mu_r=\{z\in\C^*:z^r=1\}\). We use complex orientations for Thom
maps and traces, and front-face cap products for Alexander duality
as in Section~\ref{fus:section}. The Tate structure \(\Q(r)\) has
weight \(-2r\), and \(H(r)=H\otimes\Q(r)\). An affine bundle of
rank \(a\) gives \(H_c^{q+2a}(E)=H_c^q(B)(-a)\).
For a centered jet, \(\ord_t\gamma\) is the least index with a nonzero
vector coefficient and is \(+\infty\) for the zero jet. A mixed Hodge
structure is abbreviated MHS. The direct sums over contact orders are
understood degree by degree, or as ind-objects when their total MHS is
mentioned.

\begingroup
\renewcommand{\addcontentsline}[3]{}
\subsection*{AI use} AI was an essential collaborator in the development of the project on {\it Loops and mirrors}, which was conceived, guided, and curated by N. Budur. This paper is part of this project, however its AI-generated content has not yet been verified.

\subsection*{Acknowledgements} This work was supported by the grant KU Leuven Methusalem METH/21/03, FWO  G0B3123N, FWO G021127N.  LLMs available with a ChatGPT Pro subscription were used.\par
\endgroup

\section{Restricted fusion and source monodromy}\label{fus:section}

We retain the notation \(V_m\), \(R_m\), and \(\AH_m^j(f)\) from the
introduction. Represent each jet by its polynomial of degree at most
\(m\), with zero constant term. The source coordinate \(t\) remains fixed.

\begin{theorem}\label{fus:thm}
For \(m,\ell\geq1\) there are bilinear maps
\[
 \star:H_c^k(R_m)\otimes H_c^h(R_\ell)
       \longrightarrow H_c^{k+h}(R_{m+\ell})
\]
which are associative and satisfy \(a\star b=(-1)^{kh}b\star a\).
They commute with analytic changes of the ambient coordinates.
With the scalar unit in bidegree \((0,0)\), they make
\(\AH^*(f)\) a unital bigraded algebra: fusion adds contact order and
shifted degree, and its sign is \((-1)^{ij}\) on degrees \(i,j\).
Its degree-zero part is the commutative contact-order graded algebra
\(\AH^0(f)\).
\end{theorem}

\subsection{Relative cycles and rational functions}

Complex orientation and relative Alexander duality give
\begin{equation}\label{fus:duality}
 \mathrm{AD}_m:H_c^k(R_m)\xrightarrow{\sim}
 H_{2Nm-k}(V_m,V_m\setminus R_m).
\end{equation}
Indeed, let \(S=V_m\cup\{\infty\}\) and \(K=R_m\cup\{\infty\}\).
Both compact sets \(K,\{\infty\}\subset S\) are triangulable.
The restriction \(H^*(K)\to H^*(\{\infty\})\) is split surjective,
with kernel \(H_c^*(R_m)\). Apply cap duality to these two compact
subsets of the sphere \cite[Theorem~3.44]{HatcherAT}. By naturality
and the exact sequence of \(S\supset V_m\supset V_m\setminus R_m\),
the kernel on the homology side is the group in \eqref{fus:duality}.
It uses finite singular chains. A relative cycle has compact support,
and its boundary has compact support in \(V_m\setminus R_m\).

We fix the sign by capping the oriented fundamental class with
the cochain on the front face \cite[pp.~239--241]{HatcherAT}.
For classes \(a,b\) of compact-support degrees \(k,h\), let
\(\mathrm{AD}\) denote duality in the product ambient space. Then
\[
 \mathrm{AD}(a\boxtimes b)
   =(-1)^{kh}\,\mathrm{AD}_m(a)\times\mathrm{AD}_\ell(b).
\]
In testing the cap against an exterior product of complementary
cochains the second class crosses the first test cochain of degree
\(2Nm-k\). This gives \((-1)^{(2Nm-k)h}=(-1)^{kh}\).
The computation applies to the relative pairs by excision around
the supports. The same sign uses the shifted degrees since all
shifts in \eqref{eq:full-restricted-algebra-intro} are even.

Let \(m_1,\ldots,m_u\) be positive integers and let
\(n=m_1+\cdots+m_u\). Choose distinct numbers \(b_i\in\C\) and nonzero
numbers \(\epsilon_i\in\C\). For \(\gamma_i\in V_{m_i}\) define
\begin{equation}\label{fus:psi}
 Y(T)=\sum_{i=1}^u\gamma_i\left(\frac{\epsilon_i}{T-b_i}\right),
 \qquad
 \Psi_{\boldsymbol b,\boldsymbol\epsilon}(\gamma_1,\ldots,\gamma_u)
       =j^n_{t=0}Y(1/t).
\end{equation}
Here \(j^n_{t=0}\) means truncation modulo \(t^{n+1}\).
The map \(\Psi_{\boldsymbol b,\boldsymbol\epsilon}:\prod_iV_{m_i}\to V_n\)
is a complex linear isomorphism. Indeed, write \(Y=P/B\), where
\(B(T)=\prod_i(T-b_i)^{m_i}\) is monic of degree \(n\) and every
component of \(P\) has degree less than \(n\). If the output jet is zero,
then \(P/B=O(T^{-n-1})\), whence \(P=0\). Uniqueness of the principal
parts gives \(\gamma_i=0\) for every \(i\), and the dimensions agree.

This linear isomorphism need not send \(\prod_iR_{m_i}\) into \(R_n\).
The next lemma is the support property needed to apply it to relative
cycles.

\begin{lemma}\label{fus:support}
Consider a sequence of configurations and scales satisfying
\begin{equation}\label{fus:separation}
 \frac{|\epsilon_i|}{|b_i-b_j|}\longrightarrow0\quad(i\ne j),
 \qquad
 \epsilon_i^{m_i}\prod_{j\ne i}(b_i-b_j)^{m_j}\longrightarrow1.
\end{equation}
Suppose that \(\gamma_i\to\gamma_i^0\) in \(V_{m_i}\) and that
\(\Psi_{\boldsymbol b,\boldsymbol\epsilon}(\boldsymbol\gamma)\in R_n\)
throughout the sequence. Then \(\gamma_i^0\in R_{m_i}\) for every \(i\).
The same conclusion holds for a sequence of germs if their Taylor
coefficients through degree \(n\) converge, with the limiting germ used
in the definition of the input loci.
\end{lemma}

\begin{proof}
Write \(f_{\leq n}\) for the Taylor polynomial of \(f\) through degree
\(n\). Since \(Y(T)=O(T^{-1})\), the condition on the output is
\[
 f_{\leq n}(Y(T))=T^{-n}+O(T^{-n-1}).
\]
Thus the rational function
\begin{equation}\label{fus:poly}
 H(T)=B(T)f_{\leq n}(Y(T))
\end{equation}
has polynomial part exactly \(1\).
On \(T=b_i+\epsilon_i z\), with \(|z|=1\), the assumptions give
\[
 B(b_i+\epsilon_i z)\longrightarrow z^{m_i},\qquad
 Y(b_i+\epsilon_i z)\longrightarrow\gamma_i^0(1/z)
\]
uniformly. In particular \(H\) is uniformly bounded on these circles,
which are pairwise disjoint for sufficiently large indices.

Write the principal part of \(H\) at \(b_i\) as
\(\sum_{a\geq1}c_{i,a}(T-b_i)^{-a}\). Only finitely many terms occur,
with a bound on their number depending on \(n\) and the fixed orders.
The contour formula for Laurent coefficients gives
\(\lVert c_{i,a}\rVert\leq C|\epsilon_i|^a\), with a constant
independent of the sequence index. Therefore, on
\(T=b_i+\epsilon_i z\) for a fixed \(|z|\geq2\), the principal parts
at the other centers tend to zero. The principal part at \(b_i\) is
bounded by \(C'/|z|\), where \(C'\) is independent of \(z\).
Taking limits in \eqref{fus:poly} gives
\[
 z^{m_i}f_{\leq n}(\gamma_i^0(1/z))=1+O(|z|^{-1})
 \quad\text{as }|z|\longrightarrow\infty.
\]
Equivalently,
\(f(\gamma_i^0(t))=t^{m_i}\bmod t^{m_i+1}\).
The estimates use only Taylor coefficients through degree \(n\), and
remain valid when these coefficients converge.
\end{proof}

For the definition of the operation, choose real numbers
\(\beta_1<\cdots<\beta_u\), put \(b_i=L\beta_i\), and set
\begin{equation}\label{fus:parameters}
 \epsilon_i=
 \exp\left(-\frac{1}{m_i}\sum_{j\ne i}m_j\log(b_i-b_j)\right).
\end{equation}
In this formula \(\log x\) is real for \(x>0\), and
\(\log x=\log|x|+\pi\mathrm i\) for \(x<0\).
Then \eqref{fus:separation} holds as \(L\to+\infty\), and its second
normalization is an equality for every \(L\).

Let \(c_i\) be relative cycles in \eqref{fus:duality}. Their exterior
product \(c=c_1\times\cdots\times c_u\) has boundary supported in a
compact subset of
\(\prod_iV_{m_i}\setminus\prod_iR_{m_i}\). Lemma~\ref{fus:support}
implies that \((\Psi_{\boldsymbol b,\boldsymbol\epsilon})_\#c\) is a
relative cycle for \((V_n,V_n\setminus R_n)\) for all sufficiently large
\(L\). Indeed, otherwise a sequence of boundary points has a convergent
subsequence, and the lemma places its limit in \(\prod_iR_{m_i}\), a
contradiction. The same argument is uniform when the \(\beta_i\) vary in
a compact subset of the ordered real configuration space.

The eventual relative homology class is independent of \(L\), of the
\(\beta_i\), and of the cycles representing the input classes. Varying
\(L\) or the \(\beta_i\) gives a relative prism after choosing a
sufficiently large lower bound for \(L\). For independence of cycles,
use the exterior-product boundary formula. Every extra term supported
in an input complement has compact support outside \(\prod_iR_{m_i}\),
so its entire image lies in \(V_n\setminus R_n\) for large \(L\).
Every chain witnessing a relative boundary is treated by the same
compactness argument. More generally, for chains moving over a
compact parameter space, apply the argument in the product with the
parameter space to the compact support of the boundary, disjoint
from the family of input loci. The separation bound may depend on
the chains, bounding chains and homotopies under consideration.

For \(a_i\in H_c^{k_i}(R_{m_i})\) take representatives \(c_i\) of
\(\mathrm{AD}_{m_i}(a_i)\). Define fusion by the eventual class
\begin{equation}\label{fus:signed-product}
 \mathrm{AD}_n(a_1\star\cdots\star a_u)=
 (-1)^{\sum_{i<j}k_i k_j}
 \big[(\Psi_{\boldsymbol b,\boldsymbol\epsilon})_\#
            (c_1\times\cdots\times c_u)\big].
\end{equation}
Thus the input is dual to the ordinary cohomological exterior product.
The exponent splits into the within-block sums and the pairwise products
of block degrees for any grouping. It is also invariant under permutation.
Consequently the comparisons below can be made on the underlying
relative products. Additivity of the relative dimensions gives
compact-support degree \(\sum_i k_i\).

\subsection{The effect of truncating an intermediate jet}

\begin{lemma}\label{fus:denominator}
For each \(i\), let \(D_i(z)\) be a monic polynomial of degree \(m_i\),
and let \(P_i(z)\) be the polynomial part of
\(D_i(z)\gamma_i(1/z)\). Thus \(\deg P_i<m_i\) and
\[
 \frac{P_i(z)}{D_i(z)}=\gamma_i(1/z)+O(z^{-m_i-1}).
\]
Replacing the \(i\)-th summand of \eqref{fus:psi} by
\[
 \frac{P_i((T-b_i)/\epsilon_i)}{D_i((T-b_i)/\epsilon_i)}
\]
preserves the support conclusion of Lemma~\ref{fus:support}, uniformly
when the \(D_i\) range in compact sets of monic polynomials. It also
preserves the eventual relative homology operation.
\end{lemma}

\begin{proof}
The numerators depend continuously on the inputs and denominators.
Pass to a subsequence along which these data converge, and choose \(R>1\)
such that all roots of all denominators have modulus less than \(R-1\).
The monic common denominator is
\[
 B_D(T)=\prod_i\epsilon_i^{m_i}
                 D_i((T-b_i)/\epsilon_i).
\]
On the circle \(\Gamma_i=b_i+\epsilon_i\{|z|=R\}\), the \(i\)-th
summand is bounded and the other summands tend to zero. Moreover
\(B_D(b_i+\epsilon_i z)\to D_i^0(z)\), where the superscript denotes
the limiting polynomial. Consequently
\(H=B_Df_{\leq n}(Y)\) is bounded on all these circles. If the output
is in \(R_n\), its polynomial part is \(1\).

For \(T\) outside \(\Gamma_i\), the sum of the principal parts of
\(H\) at the poles enclosed by \(\Gamma_i\) is
\[
 \frac{1}{2\pi\mathrm i}
       \int_{\Gamma_i}\frac{H(\zeta)}{T-\zeta}\,d\zeta.
\]
Its norm is at most
\(C_R|\epsilon_i|/\operatorname{dist}(T,\Gamma_i)\).
As in the preceding lemma, taking limits in the \(i\)-th coordinate
for \(|z|\geq2R\) gives
\[
 D_i^0(z)f_{\leq n}(P_i^0(z)/D_i^0(z))=1+O(|z|^{-1}).
\]
Since \(D_i^0\) is monic and the jets agree through order \(m_i\),
this is the required input contact condition.
Finally interpolate the coefficients of \(D_i\) from those of
\(z^{m_i}\) to their prescribed values, taking the matched numerator
throughout. This is a compact family, so the support statement gives a
relative prism for every fixed finite chain at sufficiently large
separation.
\end{proof}

\subsection{Associativity and symmetry}

We give the parameter comparison, including the choices of roots.
Let the three input orders be \(p,q,r\), and write \(K=p+q\).
First fuse the first two inputs at centers \(0,s\), with scales
\(e_1,e_2\) given by \eqref{fus:parameters}. Before truncation their
rational representative is
\[
 W(z)=\gamma_1(e_1/z)+\gamma_2(e_2/(z-s)).
\]
Fuse its \(K\)-jet with \(\gamma_3\) at centers \(0,L\), using
\[
 E=\exp(-r(\log L+\pi\mathrm i)/K),\qquad E_3=L^{-K/r}.
\]
For each fixed \(s\), Lemma~\ref{fus:denominator}, with denominator
\(z^p(z-s)^q\), replaces the first outer input by \(W\). The resulting
rational function is
\begin{equation}\label{fus:nested}
 \gamma_1\left(\frac{Ee_1}{T}\right)
 +\gamma_2\left(\frac{Ee_2}{T-Es}\right)
 +\gamma_3\left(\frac{E_3}{T-L}\right).
\end{equation}
This equality is an equality of rational functions, so it restores
precisely the terms lost in the intermediate truncation.

Let \(s\to\infty\) through values admissible for the fixed input chains.
For each such \(s\), choose \(L=L(s)\) sufficiently large for the entire
outer denominator homotopy and such that \(s|E|/L\to0\).
The centers \(0,Es,L\) and scales \(Ee_1,Ee_2,E_3\) in
\eqref{fus:nested} satisfy \eqref{fus:separation}. Multiplying each scale
by the root tending to \(1\) of the reciprocal normalization factor
makes the second condition exact. Interpolation to these roots preserves
the support estimates.

To compare this configuration with ordered real centers, put
\(\theta=-\pi r/K\), retaining this real value as a lifted argument.
For the two internal differences choose arguments \(\theta+\pi\) and
\(\theta\), respectively. For the differences from the cluster to the
third center choose arguments near \(\pi\), and in the reverse direction
choose arguments near zero. The limiting arguments of the first two
normalized scales are
\[
 -\frac{q(\theta+\pi)+r\pi}{p}
       =\theta-\frac{\pi q}{p},\qquad
 -\frac{p\theta+r\pi}{q}=\theta.
\]
They agree with the arguments of \(Ee_1,Ee_2\), so these are the
branches obtained by the corrections just described.

Rotate the gap \(Es\) through the lifted angle \(-\theta\), and then
increase its positive real length from \(s|E|\) to \(L/3\), continuing
all scale roots along the path. The cluster stays in a disk disjoint from
the third center, so the remote differences keep their indicated argument
branches. At every intermediate internal gap \(\delta\geq s|E|\), exact
normalization gives
\begin{equation}\label{fus:clusterbound}
 \left(\frac{|\epsilon_i|}{\delta}\right)^{m_i}
 \leq\frac{C}{L^r\delta^K}\leq\frac{C}{s^K},
 \qquad (m_1,m_2)=(p,q).
\end{equation}
The third scale divided by either remote gap also tends to zero.
Thus Lemma~\ref{fus:support} gives a relative prism throughout the path.
Its endpoint is an ordered real configuration with exactly the branches
in \eqref{fus:parameters}.

For the right parenthesization, take outer centers \(0,L\) of orders
\(p,q+r\), and inner centers \(0,s\) in the right cluster. The right
outer scale is the positive number \(L^{-p/(q+r)}\). The same denominator
homotopy restores the inner rational representative. Its internal gap
is already positive, and the same estimate widens it to \(L/3\).
Both parenthesizations therefore give the direct three-input operation.
Associativity follows from associativity of the exterior product.

For symmetry, let \(T_j:V_j\to V_j\) be the source rotation
\(T_j\gamma(t)=\gamma(e^{2\pi\mathrm i/j}t)\). It preserves \(R_j\).
Rotate two centers once positively about their midpoint and continue the
scale roots. The final scales differ from the original ones by
\(e^{-2\pi\mathrm i\ell/m}\) and \(e^{-2\pi\mathrm im/\ell}\).
The support estimate is uniform along this path. If \(\mu\) denotes
the operation on relative homology, then
\[
 \mu((T_m^{-\ell})_*x,(T_\ell^{-m})_*y)=\mu(x,y).
\]
Writing \(g=\gcd(m,\ell)\), the orders of these two rotations divide
\(m/g\) and \(\ell/g\), which are coprime. Iterating the equality and
using the Chinese remainder theorem proves invariance under either
rotation separately. A positive half turn exchanges the centers. Relative
to the branches for the reversed real order, its only discrepancy is
\(T_m^{-\ell}\) on the first input, which can now be removed. The sign
from exchanging the two relative chains is
\[
 (-1)^{(2Nm-k)(2N\ell-h)}=(-1)^{kh}.
\]
This proves graded commutativity.

\begin{proposition}[Source monodromy]\label{prop:source-monodromy}
The source rotations preserve fusion:
\[
 T_{m+\ell}^*(a\star b)=T_m^*a\star T_\ell^*b.
\]
The same assertion holds for every finite number of inputs.
\end{proposition}

\begin{proof}
Put $n=\sum_i m_i$, $\omega=e^{2\pi\mathrm i/n}$, and
$\zeta_i=e^{2\pi\mathrm i/m_i}$. In the principal-parts construction,
rotate the centers by $b_i(s)=e^{\mathrm i s}b_i$ and continue the
scales by
\[
 \epsilon_i(s)=e^{-\mathrm i s(n-m_i)/m_i}\epsilon_i,
 \qquad 0\le s\le 2\pi/n.
\]
The normalization in \eqref{fus:separation} remains an equality, and
the separation estimates are uniform in $s$. Hence this path gives a
relative prism for every fixed finite input chain at sufficiently
large separation. At its endpoint,
$b_i'=\omega b_i$ and $\epsilon_i'=\omega\zeta_i^{-1}\epsilon_i$.
Writing $\Psi$ for the initial principal-parts map and $\Psi'$ for
the final one, substitution in \eqref{fus:psi} gives
\[
 \Psi'=T_n\circ\Psi\circ\prod_iT_{m_i}^{-1}.
\]
Thus, on relative homology, the operation $\mu$ satisfies
\[
 (T_n)_*\mu(x_1,\ldots,x_u)
 =\mu((T_{m_1})_*x_1,\ldots,(T_{m_u})_*x_u).
\]
Under Alexander duality, pushforward by $T_r$ corresponds to pullback
by $T_r^{-1}$. Replacing the rotations by their inverses proves the
stated formula on compact-support cohomology.
\end{proof}

\subsection{Changes of target coordinates and the identity}

Let \(h:(\C^N,0)\to(\C^N,0)\) be an analytic coordinate change.
Its jet map \(h_m(\gamma)=j^m(h\circ\gamma)\) is a polynomial
automorphism of \(V_m\), takes \(R_m(f)\) to
\(R_m(f\circ h^{-1})\), and preserves complex orientation. Linear
changes commute with \eqref{fus:psi}. For a general change, set
\[
 h_v(x)=v^{-1}h(vx)\quad(0<v\leq1),\qquad
 h_0=dh(0),\qquad f_v=f\circ h_v^{-1}.
\]
The Taylor coefficients of \(h_v,h_v^{-1}\), and \(f_v\) through any
fixed degree are continuous for \(0\leq v\leq1\). Transport input
chains by \(h_{v,m_i}\), perform the rational-function construction,
and transport the output back by \(h_{v,n}^{-1}\).
This gives relative cycles in the fixed output pair for all sufficiently
large separations, uniformly in \(v\). Otherwise a convergent sequence
of offending boundary points and parameters would contradict the
varying-germ assertion of Lemma~\ref{fus:support}. The resulting relative
prism compares the coordinate change with its linear part and proves
naturality.

Finally, \(H_c^{2md}(R_m)\star H_c^{2\ell d}(R_\ell)\) lies in
\(H_c^{2(m+\ell)d}(R_{m+\ell})\); these degrees are even.
We adjoin \(\Q\) in bidegree \((0,0)\) by scalar multiplication.
For an isolated critical point with \(N\ge2\), the Milnor fiber is
connected by \cite[Theorem~6.5]{Milnor68}, so this scalar summand
also identifies with its zeroth cohomology. This proves
Theorem~\ref{fus:thm}.

\section{Unrestricted contact loci and the BV operator}
\label{sec:unrestricted}

We now allow the leading coefficient of $f\circ\gamma$ to vary.
Finite covering descent reduces the resulting cohomology to the
source-monodromy invariants of the restricted theory and one angular
factor. We use this identification to define fusion, and then prove
that actual source-circle rotation supplies its BV operator. This
proves the unrestricted algebra assertion in the introduction;
Theorem~\ref{thm:unrestricted-hodge} gives its Hodge and de Rham
realizations.

\subsection{The angular cover and its normalization}

Recall the unrestricted locus and its leading-coefficient map
\[
 X_m=\{\gamma\in V_m:f(\gamma(t))\equiv a t^m
           \pmod{t^{m+1}}\text{ for some }a\in\C^*\},
 \qquad
 \operatorname{ac}_m:X_m\longrightarrow\C^*,\quad\gamma\longmapsto a.
\]
Thus $R_m=\operatorname{ac}_m^{-1}(1)$. As throughout the paper,
these loci carry their reduced structures. Put
\begin{equation}\label{unres:invariants}
 C_m^j=\AH_m^j(f)^{T_m^*},\qquad
 C_m=\bigoplus_{j\in\Z}C_m^j,\qquad
 C=\Q1\oplus\bigoplus_{m\ge1}C_m.
\end{equation}
Proposition~\ref{prop:source-monodromy} makes $C$ a subalgebra of
$\AH^*(f)$. The projector onto $C_m^j$ is
$m^{-1}\sum_{s=0}^{m-1}(T_m^*)^s$.

For a circle action $A:S^1\times Z\to Z$, let
$\Delta_A:H_c^q(Z)\to H_c^{q-1}(Z)$ be defined by
\begin{equation}\label{unres:circle-operation}
 A^*x=1\boxtimes x+\eta\boxtimes\Delta_Ax,
 \qquad \eta\in H^1(S^1;\Q),\quad\int_{S^1}\eta=1.
\end{equation}
Here $S^1$ has its positive orientation. This pullback preserves
compact supports: the map $(s,z)\mapsto(s,A(s,z))$ is a homeomorphism
of $S^1\times Z$, and the projection to $Z$ is proper. K\"unneth
therefore gives the displayed definition. For multiplication on
$\C^*$, denote this operator by $\Delta_{\rm rot}$. Fix the classes
\begin{equation}\label{unres:angular-generators}
 \omega\in H_c^2(\C^*;\Q),\quad\int_{\C^*}\omega=1,
 \qquad
 \varepsilon=\Delta_{\rm rot}\omega\in H_c^1(\C^*;\Q).
\end{equation}
To fix the sign explicitly, write $s=\log|z|$ and
$t=\arg(z)/(2\pi)$. For $\rho\in C_c^\infty(\R)$ of integral one
we may use the representatives
\[
 \omega=\rho(s)\,ds\wedge dt,\qquad
 \varepsilon=-\rho(s)\,ds.
\]
Indeed rotation adds the circle coordinate to $t$, and we put the
circle factor first in \eqref{unres:circle-operation}. In particular
$dt\wedge\varepsilon=\omega$ and $\Delta_{\rm rot}\varepsilon=0$.

\begin{proposition}[Canonical angular decomposition]
\label{prop:unrestricted-splitting}
The morphism
\begin{equation}\label{unres:cover}
 p_m:\C^*\times R_m\longrightarrow X_m,
 \qquad p_m(\lambda,\gamma)(t)=\gamma(\lambda t),
\end{equation}
is a finite \'etale cover of degree $m$. Introduce a formal symbol
$\vartheta$ of degree $1$. There are canonical isomorphisms
\begin{equation}\label{unres:splitting}
 J_m:C_m^j\oplus\vartheta C_m^{j-1}
       \xrightarrow{\sim}\UAH_m^j(f)
       =H_c^{2md+j+1}(X_m;\Q)
\end{equation}
characterized by
\begin{equation}\label{unres:normalized-pullback}
 p_m^*J_m(a+\vartheta b)
       =\varepsilon\boxtimes a+m\omega\boxtimes b.
\end{equation}
If $(p_m)_*$ denotes the finite-cover trace, then
\begin{equation}\label{unres:normalized-trace}
 J_m(a)=\frac1m(p_m)_*(\varepsilon\boxtimes a),\qquad
 J_m(\vartheta b)=(p_m)_*(\omega\boxtimes b).
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1: identify the covering.}
The pullback of $\operatorname{ac}_m$ by
$\C^*\to\C^*$, $\lambda\mapsto\lambda^m$, is trivialized by
\[
 (\lambda,\gamma)\longmapsto
       (\lambda,p_m(\lambda,\gamma)).
\]
Its inverse rescales the source by $\lambda^{-1}$. Since the power
map is finite \'etale of degree $m$, so is $p_m$. Its deck action is
\[
 \zeta\cdot(\lambda,\gamma)
       =(\lambda\zeta^{-1},\gamma(\zeta t)),\qquad\zeta^m=1.
\]

\emph{Step 2: compute the invariant cohomology.}
Pullback identifies $H_c^*(X_m;\Q)$ with the deck-invariant part of
$H_c^*(\C^*\times R_m;\Q)$; its inverse on invariants is
$m^{-1}(p_m)_*$. Rotation acts trivially on $H_c^*(\C^*)$, since it
is properly isotopic to the identity. K\"unneth consequently gives
\[
 p_m^*H_c^*(X_m;\Q)
  =H_c^*(\C^*;\Q)\otimes H_c^*(R_m;\Q)^{T_m^*}.
\]
The two nonzero angular groups are spanned by $\varepsilon$ and
$\omega$. This proves \eqref{unres:splitting} with the normalization
\eqref{unres:normalized-pullback}; the covering trace gives
\eqref{unres:normalized-trace}.

\emph{Step 3: explain the factor $m$.}
The angular coordinate on $X_m$ is $a=\lambda^m$. Pullback by this
power map is the identity on $H_c^1(\C^*)$ and multiplication by
$m$ on $H_c^2(\C^*)$. The first assertion follows by writing the
power map as $(s,e^{i\theta})\mapsto(ms,e^{im\theta})$ on
$\R\times S^1$: it has degree one on the oriented radial factor.
The second assertion is its degree on the oriented surface.
Thus \eqref{unres:normalized-pullback} uses the leading coefficient
$a$, rather than a chosen root of $a$. Every map in its definition is
specified, so the decomposition involves no choice of lifts or of a
vector-space splitting.
\end{proof}

\subsection{Fusion and circle rotation}

Let $\Lambda(\vartheta)=\Q\oplus\Q\vartheta$ be the exterior algebra
on the degree-one symbol $\vartheta$. The graded tensor product
$C\otimes\Lambda(\vartheta)$ is taken with the convention
$a\vartheta=(-1)^{|a|}\vartheta a$ for homogeneous $a\in C$.
Its subalgebra
\[
 \Q1\oplus\bigoplus_{m\ge1}(C_m\oplus\vartheta C_m)
\]
omits $\vartheta1$ in contact order zero. Through $J_m$, it has the
underlying bigraded vector space $\UAH^*(f)$. Define its fusion
product $\widetilde\star$ by this identification. Explicitly,
\begin{equation}\label{unres:product}
\begin{aligned}
 a\widetilde\star b&=a\star b,&
 (\vartheta a)\widetilde\star b&=\vartheta(a\star b),\\
 a\widetilde\star(\vartheta b)&=(-1)^{|a|}\vartheta(a\star b),&
 (\vartheta a)\widetilde\star(\vartheta b)&=0.
\end{aligned}
\end{equation}
In this formula and below, $J_m$ is suppressed on the contact-order
$m$ summand. This definition retains the restricted fusion on the
invariant summands and fixes the angular normalization by
\eqref{unres:normalized-trace}. In ordinary compact-support degrees
it has the form
\begin{equation}\label{unres:raw-degree}
 H_c^k(X_m)\otimes H_c^h(X_\ell)
       \longrightarrow H_c^{k+h-1}(X_{m+\ell}).
\end{equation}
The extra shift in $\UAH$ is therefore part of the construction.

\begin{theorem}[Unrestricted fusion and BV]
\label{thm:unrestricted-bv}
The product $\widetilde\star$ makes $\UAH^*(f)$ a unital associative
bigraded algebra, graded commutative in the degree $j$. The source
action
\[
 A_m:S^1\times X_m\longrightarrow X_m,
 \qquad A_m(e^{is},\gamma)(t)=\gamma(e^{is}t)
\]
defines, by \eqref{unres:circle-operation}, a degree-$-1$ operator
$\Delta$ satisfying
\begin{equation}\label{unres:bv-formula}
 \Delta(a_m)=0,\qquad
 \Delta(\vartheta a_m)=m a_m\quad(a_m\in C_m),\qquad
 \Delta(1)=0.
\end{equation}
The operator is square-zero and satisfies the BV identity with
$\widetilde\star$. The algebra and operator commute with analytic
changes of ambient coordinates.
\end{theorem}

\begin{proof}
\emph{Step 1: establish the algebra identities and grading.}
Theorem~\ref{fus:thm} and Proposition~\ref{prop:source-monodromy}
give the graded-commutative algebra $C$. Its graded tensor product
with $\Lambda(\vartheta)$, and the displayed subalgebra containing
the scalar unit, inherit associativity and graded commutativity.
Formula \eqref{unres:splitting} transports these identities to
$\UAH^*(f)$. The sign in the unshifted degrees of
\eqref{unres:raw-degree} is $(-1)^{(k-1)(h-1)}$, since the even
shifts $2md$ do not affect parity.

\emph{Step 2: compute the actual circle operator.}
The action $A_m$ lifts through $p_m$ to multiplication on its
$\C^*$ factor:
\[
 A_m(e^{is},p_m(\lambda,\gamma))
       =p_m(e^{is}\lambda,\gamma).
\]
Pullback is injective on compact-support cohomology. Applying the
circle operator to \eqref{unres:normalized-pullback} therefore gives
\[
 p_m^*\Delta J_m(a+\vartheta b)
       =m\varepsilon\boxtimes b
       =p_m^*J_m(mb).
\]
This proves \eqref{unres:bv-formula}. The factor $m$ is also visible
in $\operatorname{ac}_m(A_m(e^{is},\gamma))
=e^{ims}\operatorname{ac}_m(\gamma)$.

\emph{Step 3: verify the BV identity.}
Define the contact-order derivation $E$ by
$E(a_m)=m a_m$, $E(\vartheta a_m)=m\vartheta a_m$, and $E(1)=0$.
It is a derivation because fusion adds contact orders. Let
$\partial_\vartheta$ be the degree-$-1$ derivation determined by
$\partial_\vartheta(a)=0$ and
$\partial_\vartheta(\vartheta a)=a$. Both derivations preserve the
subalgebra used above; they commute, and
$\partial_\vartheta^2=0$. Step~2 says that
\begin{equation}\label{unres:euler-bv}
 \Delta=E\partial_\vartheta.
\end{equation}
It follows that $\Delta^2=0$. To spell out the second-order
assertion, write multiplication by juxtaposition and define
\[
 \{x,y\}=(-1)^{|x|}
 \bigl(\Delta(xy)-(\Delta x)y-(-1)^{|x|}x\Delta y\bigr).
\]
The derivation rules give the explicit formula
\[
 \{x,y\}=(-1)^{|x|}(\partial_\vartheta x)(Ey)
                    +(Ex)(\partial_\vartheta y).
\]
Consequently
\[
 \{x,yz\}=\{x,y\}z
       +(-1)^{(|x|-1)|y|}y\{x,z\}.
\]
This is the second-order BV identity. Together with
$\Delta^2=0$ and $\Delta(1)=0$, it proves the claim.

\emph{Step 4: prove naturality.}
An ambient coordinate change commutes with source rescaling, hence
with $p_m$, its deck action, and $A_m$. It preserves restricted
fusion by Theorem~\ref{fus:thm}. It therefore commutes with the
normalized traces defining $J_m$, the product
\eqref{unres:product}, and the operator
\eqref{unres:bv-formula}.
\end{proof}

For homogeneous $a_m\in C_m$ and $b_\ell\in C_\ell$, the bracket is
\begin{equation}\label{unres:bracket}
\begin{aligned}
 \{a_m,b_\ell\}&=0,\\
 \{a_m,\vartheta b_\ell\}&=m(a_m\star b_\ell),\\
 \{\vartheta a_m,b_\ell\}
       &=(-1)^{|a_m|+1}\ell(a_m\star b_\ell),\\
 \{\vartheta a_m,\vartheta b_\ell\}
       &=(m-\ell)\vartheta(a_m\star b_\ell).
\end{aligned}
\end{equation}
These formulas compute the BV operations from restricted fusion
without a further collision count.

\begin{remark}\label{unres:scope}
Theorem~\ref{thm:unrestricted-bv} concerns the normalized operation
\eqref{unres:product}, of raw degree $-1$, and proves its
cohomological BV identity. On $R_m$, source rotation preserves the
leading coefficient only for $m$th roots of unity. The full circle
acts on $X_m$.
\end{remark}

\section{Compact supports and algebraic specialization}
\label{sec:compact-specialization}

We construct the specialization map that will realize fusion on
compact-support complexes. In Section~\ref{sec:derham-mhs} we apply
it to the principal-parts family. The filtered multiplication of
Section~\ref{sec:multiplicative-spectral} requires the same map on
whole diagrams of open sets. We therefore work in the derived
category and keep track of naturality, the normalization on a ray
and changes of parameter.

\subsection{Compact-support complexes}

For a complex algebraic variety $X$, let $C_c^H(X)$ denote its
compact-support cohomology object in the bounded derived category of
rational mixed Hodge structures. Thus
$H^r(C_c^H(X))=H_c^r(X;\Q)$ with its canonical mixed Hodge structure.
The notation also applies to singular and nonproper varieties.
We use the algebraic de Rham realization $C_{c,\mathrm{dR}}(X)$ and
the period comparison
\begin{equation}\label{eq:dr-period}
 C_{c,\mathrm{dR}}(X)\simeq C_c(X;\Q)\otimes_{\Q}\C.
\end{equation}
Here $C_c(X;\Q)$ is the rational realization of $C_c^H(X)$.
More precisely, for $a:X\to\operatorname{Spec}\C$ we take
$C_c^H(X)=Ra_!\Q_X^H$, with $\Q_X^H=a^*\Q^H$ the constant complex.
We use the algebraic six operations, their compatibility with Betti
realization, and the relative mixed Hodge structure of a compactification
and its boundary
\cite[Theorem~0.1 and \S\S4.3--4.4]{SaitoMHM},
\cite[Proposition~8.3.9]{Del}. For comparison with the simplicial
construction see \cite[Theorems~0.1--0.2]{SaitoMHC}, applied to the
compactification and the boundary, and localization. For finite
diagrams we use the enhanced derived category of mixed Hodge modules
and its six operations \cite[Propositions~3.20, 3.22 and
Corollaries~3.21, 3.23]{Tubach}. Thus a filtered complex is a
coherent diagram, with equivalences detected at its vertices.
We take reduced structures on all fibers and locally closed loci.

For clarity, a de Rham model can be obtained by choosing a proper
hyperresolution of $X$ by smooth varieties, together with compatible
smooth proper compactifications $\overline X_\bullet$ whose boundaries
$D_\bullet$ are divisors with simple normal crossings. The
diagram is chosen so that the proper face maps extend to these pairs
and the inverse image of each boundary has the corresponding boundary
as its support, so the diagram carries the compact-support transition
maps. The associated
simple complex of
\[
 R\Gamma\bigl(\overline X_\bullet,
   \Omega^\bullet_{\overline X_\bullet}
           (\log D_\bullet)(-D_\bullet)\bigr)
\]
computes $C_{c,\mathrm{dR}}(X)$. Indeed, for a smooth pair with
boundary $z_1\cdots z_s=0$ the forms $g\,dz_I$ restricting to zero on
every component are characterized by the divisibilities $z_i\mid g$
for $i\le s$ and $i\notin I$. These give exactly the twist $(-D)$
of the logarithmic forms. Resolving restriction to the boundary by
its component intersections gives this kernel as the relative
complex. Proper cohomological descent then gives the displayed
model. The rational structure in \eqref{eq:dr-period} is the Betti
rational structure for arbitrary complex coefficients of $f$.

We write $\Q(a)$ for the Tate structure of weight $-2a$. The affine
trace, with its complex orientation, is
\begin{equation}\label{eq:dr-affine-trace}
 C_c^H(X\times\mathbb A^e)[2e](e)\xrightarrow{\sim}C_c^H(X).
\end{equation}
Our convention gives $H_c^{2e}(\mathbb A^e;\Q)=\Q(-e)$.
We retain the untwisted mixed Hodge structure on
\[
 \AH_m^j(f)=H_c^{2md+j}(R_m;\Q).
\]
The shifts $2md$ for $R_m$ and $2md+1$ for $X_m$ change the
cohomological indexing and leave the mixed Hodge structure intact.

\subsection{Algebraic specialization with compact supports}

\begin{lemma}\label{lem:dr-specialization}
Let $\pi:\mathcal Z\to\mathbb A^1_q$ be a morphism of complex
algebraic varieties, and suppose that a trivialization
$\mathcal Z|_{q\ne0}\simeq\mathbb G_m\times X$ over $\mathbb G_m$
has been specified. There is a functorial morphism
\[
 \sigma_{\mathcal Z}:C_c^H(\mathcal Z_0)\longrightarrow C_c^H(X).
\]
On cohomology it is the compact-support localization boundary followed
by the K\"unneth projection and the map
\begin{equation}\label{eq:dr-boundary-normalization}
 \lambda:H_c^1(\mathbb G_m;\Q)
   =\Q^{\{0,\infty\}}/\Q(1,1)\longrightarrow\Q,
 \qquad [(a,b)]\longmapsto a-b.
\end{equation}
There is no cohomological shift or Tate twist in $\sigma_{\mathcal Z}$.
The construction is natural for morphisms of the relative
compact-support objects respecting the punctured trivializations,
including the closed-restriction and open-extension diagrams below.
It is also compatible with the base change $q\mapsto q^h$, for $h\ge1$,
equipped with the pulled-back trivialization. For each root of
unity $\xi$, evaluation at $\xi$ in place of $1$ in the given
trivialization gives the same derived specialization.
\end{lemma}

\begin{proof}
We give a derived construction, so no choice of a splitting of a
cohomology complex is required. Let $\mathbb Q^H_{\mathcal Z}$ be the
constant mixed Hodge complex, and put $E=R\pi_!\mathbb Q^H_{\mathcal Z}$.
Let $i_a:\{a\}\hookrightarrow\mathbb A^1$ and
$j:\mathbb G_m\hookrightarrow\mathbb A^1$ denote the inclusions.
Base change identifies $i_0^*E=C_c^H(\mathcal Z_0)$ and, using the
specified trivialization, $j^*E$ with the constant complex of fiber
$V=C_c^H(X)$. Apply $R\Gamma(\mathbb A^1,-)$ to
\[
 j_!j^*E\longrightarrow E\longrightarrow i_{0*}i_0^*E
       \xrightarrow{+1}.
\]
The first term has zero cohomology: the constant-sheaf localization
triangle identifies its global sections with the fiber of
$R\Gamma(\mathbb A^1;\Q)\otimes V\to V$, and this map is the identity.
Thus restriction $r_0:R\Gamma(\mathbb A^1,E)\to i_0^*E$ is an
isomorphism. Define
\begin{equation}\label{eq:dr-derived-specialization}
 \sigma_{\mathcal Z}=r_1r_0^{-1}:
 i_0^*E\longrightarrow i_1^*E=V.
\end{equation}
Every arrow is defined in the mixed Hodge category.

For the cohomological description, the localization boundary has
target
\[
 H_c^{r+1}(\mathbb G_m\times X)
 =\bigl(H_c^1(\mathbb G_m)\otimes H_c^r(X)\bigr)
  \oplus\bigl(H_c^2(\mathbb G_m)\otimes H_c^{r-1}(X)\bigr).
\]
To compare with \eqref{eq:dr-derived-specialization}, take Betti
realizations and restrict to the closed nonnegative ray.
The adjunction morphism from the constant complex with fiber
$R\Gamma(\mathbb A^1,E)$ to $E$ is $r_0$ at zero and, on the
contractible positive ray, is the constant morphism $r_1$.
For the constant complex with fiber $W=R\Gamma(\mathbb A^1,E)$
on $[0,1)$, localization at zero gives an isomorphism
\[
 H^r(W)\longrightarrow H_c^{r+1}((0,1);W),
\]
since $H_c^*([0,1);\Q)=0$. With the interval oriented towards
zero, this sends $w$ to the inward generator tensored with $w$.
The adjunction above induces $r_0$ on the closed term and $r_1$
on the open term. Naturality therefore identifies the boundary
on the ray, evaluated on this generator, with $r_1r_0^{-1}$.
Restriction to the ray kills the second K\"unneth summand. In the first, the boundary of the
class at zero is $[(1,0)]$ for the compactification
$\{0,\infty\}\subset\mathbb P^1$. Evaluation towards zero gives
\eqref{eq:dr-boundary-normalization}.

All restrictions are natural transformations, and $r_0$ is an
equivalence also for any finite coherent diagram with a compatible
punctured trivialization, since it is so at every vertex. For
$g(q)=q^h$ the natural map
$R\Gamma(\mathbb A^1,E)\to R\Gamma(\mathbb A^1,g^*E)$ commutes with
both endpoint restrictions and induces the identity on the endpoint
fibers. Base change and invertibility of $r_0$ give the assertion.

Finally multiplication by $\xi$ acts trivially on
$R\Gamma(\mathbb G_m,\Q^H)$ in the derived category. Indeed, it is
homotopic to the identity on the underlying space. The average of
its finitely many powers is therefore an idempotent inducing the
identity on cohomology. It is consequently invertible, hence the
identity, and multiplication by $\xi$ fixes this average.
Thus evaluation at $\xi$ agrees with evaluation at $1$. By the
projection formula this remains true after tensoring with the
constant diagram of punctured fibers. Restriction from
$\mathbb A^1$ to $\mathbb G_m$ now gives $r_\xi=r_1$.
\end{proof}

\section{De Rham realization and mixed Hodge structures}
\label{sec:derham-mhs}

The poles used in Section~\ref{fus:section} separate as a parameter
tends to zero. We express the resulting product by specialization
in a single algebraic family and check the formula on the original
relative cycles. This gives the Hodge and de Rham realizations of
restricted fusion. Finite descent on the angular cover then gives
the corresponding statements for unrestricted fusion and rotation.

\subsection{The algebraic principal-parts family}

Fix positive integers $m,\ell$, and put $n=m+\ell$ and
$K=\operatorname{lcm}(m,\ell)$. On $\mathbb G_m$ set
\begin{equation}\label{eq:dr-algebraic-parameters}
 b_1=0,\qquad b_2=q^{-K},\qquad
 \epsilon_1=e^{-\pi\mathrm i\ell/m}q^{K\ell/m},\qquad
 \epsilon_2=q^{Km/\ell}.
\end{equation}
These are algebraic functions of $q$, and
$\epsilon_1^m(b_1-b_2)^\ell=
\epsilon_2^\ell(b_2-b_1)^m=1$.
Let $W=V_m\times V_\ell$, and let
$\Psi_q:W\xrightarrow{\sim}V_n$ be the principal-parts linear
isomorphism \eqref{fus:psi}. Define
\begin{equation}\label{eq:dr-closure}
 \mathcal Z=
 \overline{\{(q,w)\in\mathbb G_m\times W:
                         \Psi_q(w)\in R_n\}}^{\,\mathrm{red}}
       \subset\mathbb A^1\times W.
\end{equation}
The bar denotes Zariski closure. Its punctured part is canonically
$\mathbb G_m\times R_n$, with second coordinate $\Psi_q(w)$.

\begin{lemma}\label{lem:dr-special-support}
There is a closed inclusion
$\iota:\mathcal Z_0\hookrightarrow R_m\times R_\ell$.
Under the period comparison, the map
\begin{equation}\label{eq:dr-fusion-formula}
 C_c^H(R_m)\otimes C_c^H(R_\ell)
  \xrightarrow{\boxtimes}C_c^H(R_m\times R_\ell)
  \xrightarrow{\iota^*}C_c^H(\mathcal Z_0)
  \xrightarrow{\sigma_{\mathcal Z}}C_c^H(R_n)
\end{equation}
induces the fusion product.
\end{lemma}

\begin{proof}
\emph{Step 1: the special fiber.}
Every point of $\mathcal Z_0$ is an analytic limit of points of its
punctured part: each irreducible component of the closure meets
$q\ne0$, and algebraic curve selection supplies such a sequence.
The parameters \eqref{eq:dr-algebraic-parameters} satisfy the separation
conditions \eqref{fus:separation} as $q\to0$. Lemma~\ref{fus:support}
therefore puts the limiting inputs in $R_m\times R_\ell$. This proves
the claimed inclusion, with reduced structures.

\emph{Step 2: a common support for relative cycles.}
We give the Betti argument also for an open semialgebraic ambient
$W$ in a complex vector space. Let a closed semialgebraic family
in $W\times[0,\epsilon]$ be given, with fibers $Z_q$. For a finite
$(D-k)$-chain $c$, $D=\dim_\R W$, whose boundary avoids $Z_0$,
choose a finite union $B$ of open balls containing
$\operatorname{supp}\partial c$, with compact closure in
$W\setminus Z_0$. After shortening the interval, closedness gives
$\overline B\cap Z_q=\varnothing$ throughout it. Thus $c$ represents
a single class in
\[
 H_{D-k}(W,B)\simeq H_c^k(W\setminus B).
\]
The family is closed in the product of $W\setminus B$ with this
interval. Closed restriction gives a morphism from the constant
compact-support direct image of the product to that of the family.
By naturality of the endpoint maps, the restrictions of the one
class to the fibers are its specializations whenever the punctured
direct image is constant. By naturality of relative Alexander
duality, all these restrictions are represented by $c$.

The same argument works if the ambient open set varies with $q$.
Suppose the total family is closed in an open subset of the product
and the support of $c$ is in the ambient open set at zero.
Choose a relatively compact semialgebraic open neighborhood $W'$
of that support whose closure lies in this open set at zero.
After shortening the interval, the product of $\overline{W'}$
with the interval stays in the ambient open subset. Construct the
restriction morphism there as above and compose with extension
by zero from the part of the family in $W'$ to the whole family.
This represents the same chain in every fiber by excision.
Only the punctured direct image of the whole family needs to be
constant for the endpoint comparison.

\emph{Step 3: comparison of products.}
For inputs of degrees $i,j$ and their front-cap representatives
$c_1,c_2$, the representative of the cohomological exterior product
is $c=(-1)^{ij}c_1\times c_2$ by the convention of
\eqref{fus:signed-product}. Its boundary misses $\mathcal Z_0$ by Step~1.
Apply Step~2 along the positive ray to $\mathcal Z$. On a small
positive fiber the trivialization is the complex linear isomorphism
$\Psi_q$, so the resulting relative cycle is $(\Psi_q)_\#c$.
Equation~\eqref{eq:dr-algebraic-parameters} gives precisely the
ordered-real convention \eqref{fus:parameters} with $L=q^{-K}$.
This proves \eqref{eq:dr-fusion-formula}.
\end{proof}

\begin{theorem}\label{thm:derham-mhs}
Fusion makes $\AH^*(f)$ a bigraded algebra of rational mixed Hodge structures:
each map
\[
 \AH_m^i(f)\otimes\AH_\ell^j(f)
       \longrightarrow\AH_{m+\ell}^{i+j}(f)
\]
is a morphism of mixed Hodge structures. Formula
\eqref{eq:dr-fusion-formula}, applied to compactly supported algebraic
de Rham complexes, defines a product whose period comparison is an
isomorphism with $\AH^*(f)\otimes_\Q\C$. The scalar unit has Hodge
type $(0,0)$. The construction requires no smoothness assumption on
the contact loci.
\end{theorem}

\begin{proof}
Exterior products, restriction for closed inclusions, and the
specialization of Lemma~\ref{lem:dr-specialization} are mixed Hodge
morphisms. Lemma~\ref{lem:dr-special-support} identifies their
composition with fusion. The algebra identities have already been
proved on rational cohomology; they are also identities of mixed
Hodge morphisms, since the forgetful functor on mixed Hodge structures
is faithful. Period comparison intertwines all three arrows.
The shifts $2md$ are even and additive, so the sign is
$(-1)^{ij}$ and the product adds the displayed degrees.
\end{proof}

This result permits computations by algebraic de Rham cocycles and
localization while retaining the rational structure. It also constrains
the answer: a product is zero whenever the weights of its target are
disjoint from the sums of the weights of its two sources. The Hodge
and weight filtrations are strict for every fusion map. These
statements concern the actual product, rather than an arbitrarily
transported product on a vector space of the same dimension.

\subsection{The angular complex and unrestricted fusion}

The two angular classes in \eqref{unres:splitting} have different
Tate types. We record a mixed Hodge complex model which makes their
use compatible with filtrations as well as with cohomology.

\begin{lemma}[The angular mixed Hodge complex]
\label{lem:angular-mixed-complex}
For each integer $m\ge1$, the multiplication action of $\mu_m$ on
$\mathbb G_m$ admits an equivariant quasi-isomorphism
\begin{equation}\label{eq:angular-complex}
 \Q[-1]\oplus\Q(-1)[-2]\xrightarrow{\sim}C_c^H(\mathbb G_m),
\end{equation}
where the source has trivial $\mu_m$-action. Its maps on cohomology
are the classes $\varepsilon$ and $\omega$ used in
\eqref{unres:splitting}. The construction can be tensored with any
finite diagram of mixed Hodge complexes, including a filtered complex.
\end{lemma}

\begin{proof}
The compact-support localization triangle for
$\{0\}\subset\mathbb A^1$ gives a map
$\Q[-1]\to C_c^H(\mathbb G_m)$. Choose its sign to give
$\varepsilon$. It is equivariant under multiplication by $\mu_m$.
The Gysin map for the inclusion $i_1:\{1\}\hookrightarrow\mathbb G_m$
gives $\Q(-1)[-2]\to C_c^H(\mathbb G_m)$ and induces the
integral-one class $\omega$. Replace this map by the average of its
translates under $\mu_m$. The result is equivariant and still induces
$\omega$, since each translate has complex-oriented trace one.
Together the two maps induce isomorphisms on the only nonzero
cohomology groups, in degrees $1$ and $2$. Their sum is therefore
a quasi-isomorphism. Tensoring and applying these same two maps
at every vertex proves the assertion for diagrams. No splitting of
the other factor is chosen.
\end{proof}

\begin{theorem}[Hodge and de Rham structures for unrestricted fusion]
\label{thm:unrestricted-hodge}
The canonical identification \eqref{unres:splitting} is an isomorphism
of rational mixed Hodge structures
\begin{equation}\label{eq:unrestricted-mhs}
 \UAH_m^j(f)\simeq C_m^j\oplus C_m^{j-1}(-1).
\end{equation}
Unrestricted fusion is a morphism of mixed Hodge structures, and its
source-circle operator is a morphism
\begin{equation}\label{eq:unrestricted-bv-mhs}
 \Delta:\UAH_m^j(f)\longrightarrow\UAH_m^{j-1}(f)(-1).
\end{equation}
The compactly supported algebraic de Rham realization gives the same
product and BV operator under period comparison. Thus the comparison
is an isomorphism of BV algebras after complexification, with the
Tate factor in \eqref{eq:unrestricted-bv-mhs} retained in its Hodge
interpretation.
\end{theorem}

\begin{proof}
\emph{Step 1: identify the mixed Hodge structures.}
The pullback and trace of the finite \'etale cover
\eqref{unres:cover} are mixed Hodge morphisms. So is the projector
$m^{-1}\sum_{r=0}^{m-1}(T_m^*)^r$ onto $C_m^j$.
K\"unneth and Lemma~\ref{lem:angular-mixed-complex} identify the two
angular factors with $\Q$ and $\Q(-1)$. The normalization by $m$
in \eqref{unres:splitting} is rational, so it proves
\eqref{eq:unrestricted-mhs}. In particular, this is the canonical
mixed Hodge structure of $X_m$, not a newly assigned structure.

\emph{Step 2: verify the operations.}
Restricted fusion is a mixed Hodge morphism by
Theorem~\ref{thm:derham-mhs}. Restrict it to the invariant summands
and use \eqref{unres:product}. The exterior generator $\vartheta$
has Tate type $\Q(-1)$, so each nonzero term of that product has
the same Tate type on both sides. This proves the product assertion.
The formula $\Delta(\vartheta b)=mb$ removes precisely that
$\Q(-1)$ factor. It therefore gives
\eqref{eq:unrestricted-bv-mhs}; without the indicated target twist
it need not be a mixed Hodge morphism.

\emph{Step 3: identify de Rham realization.}
Apply algebraic de Rham realization to the finite-cover pullback and
trace, the two maps of \eqref{eq:angular-complex}, and the restricted
specialization product \eqref{eq:dr-fusion-formula}. The resulting
operations obey \eqref{unres:product} and $\Delta=E\partial_\vartheta$.
For the angular coordinate $a=\operatorname{ac}_m$, the ordinary
logarithmic angular class is represented by $da/a$. Its pullback
under $a=\lambda^m$ is $m\,d\lambda/\lambda$, which gives exactly
the coefficient $m$ in the BV formula. The comparison identifies
$(2\pi i)^{-1}da/a$ with the integral-one rational angular class;
the Tate convention accounts for this period. Compact supports are
handled by the localization and Gysin maps above, not by an ordinary
logarithmic form alone. Period comparison intertwines every map,
proving the assertion.
\end{proof}

\subsection{Choices and invariance}

The mixed Hodge structures on $R_m$ and $X_m$ are independent of
compactifications and hyperresolutions. Their definition uses only
the finite Taylor polynomial occurring in \eqref{eq:intro-R}.
An analytic change of target coordinates induces a polynomial
isomorphism on each finite jet space; the naturality of fusion proved
in Section~\ref{fus:section} therefore gives an isomorphism of the
mixed Hodge algebras for the corresponding germs, including the
unrestricted BV algebra.

The restricted product uses the ordered-real roots of \eqref{fus:parameters}.
Changing the ordered centers or making a compatible change of $K$
does not change it. Arbitrarily changing the individual roots acts
by finite source monodromy on the inputs, and is not included in this
independence assertion. Such monodromy need not act trivially on restricted cohomology.
On the invariant inputs defining unrestricted fusion it is trivial,
so individual changes of these roots do not alter the unrestricted
product.

A source change $t\mapsto t+O(t^2)$ belongs at every jet level to
a connected group of automorphisms preserving $R_m$. A path in
that group gives a proper isotopy, hence the action on compact-support
cohomology is trivial. A source change with linear term $at$ sends
$R_m$ to the locus with leading coefficient $a^m$. If $a^m=1$,
its action on $R_m$ is that of a power of $T_m$ on cohomology.
If $a^m\ne1$, a comparison with the coefficient-one locus requires
an identification of the two fibers. On $X_m$ all nonzero source
scalings act. The normalization \eqref{unres:splitting} uses the
actual leading coefficient, and introduces no choice of an $m$-th
root. Changing a point representative in the averaged Gysin map
of Lemma~\ref{lem:angular-mixed-complex} changes neither this
cohomological identification nor the unrestricted product.

\begin{remark}[Rotations of the specialization parameter]
\label{rem:torsion-symmetry}
We record the symmetries of \eqref{eq:dr-fusion-formula} as a
derived morphism. The argument applies also to the enlarged jets
and to the diagrams of ideal-order bounds in
Section~\ref{sec:multiplicative-spectral}.
With $K,n$ as in \eqref{eq:dr-algebraic-parameters}, put
$\xi=e^{-2\pi\mathrm i/(nK)}$ and $S=T_m\times T_\ell$. Then
\[
 \Psi_{\xi q}(S w)=T_n\Psi_q(w).
\]
Indeed, $(\xi q)^{-K}=e^{2\pi\mathrm i/n}q^{-K}$ and
$\epsilon_i(\xi q)e^{2\pi\mathrm i/m_i}
=e^{2\pi\mathrm i/n}\epsilon_i(q)$ for $(m_1,m_2)=(m,\ell)$.
Thus $(q,w)\mapsto(\xi q,S w)$ acts on the closure with central
action $S$ and punctured action $(\xi,T_n)$. Every ideal order
is preserved by source rescaling, so this action also preserves
the closures defined by imposing an output ideal-order bound.
By $r_\xi=r_1$ in Lemma~\ref{lem:dr-specialization} and naturality
of closed restriction and open extension, the derived pairing
intertwines $S^*$ and $T_n^*$.

For $q\mapsto e^{-2\pi\mathrm i/K}q$ the centers stay fixed and
the two scales acquire the phases of $T_m^{-\ell}$ and
$T_\ell^{-m}$. The same argument gives invariance under their
joint action, hence under each separately by coprimality of their
orders. For the interchange use the reversed orders and
$q'=e^{\pi\mathrm i/K}q$. Translating the new centers by $q^{-K}$
restores the original pair in reversed order. The scale of the
order-$m$ input acquires the phase of $T_m^\ell$, already removed
by the preceding invariance. The other scale agrees.

The output translation used here acts trivially on the punctured
diagram. Indeed the universal translation of the pole coordinate
by $u\in\A^1$ acts at infinity by a source change tangent to the
identity. It preserves all ideal orders and induces an endomorphism
of the constant output diagram over $\A^1_u$. Pullback of constant
diagrams from the point is fully faithful by the projection formula
and $R\Gamma(\A^1,\Q^H)=\Q$. The endomorphism is the identity at
$u=0$, hence on the entire line, and we may pull it back along
$u=q^{-K}$. This proves symmetry with the usual graded tensor sign.
\end{remark}

\section{Local coefficients and character-resolved fusion}
\label{sec:local-system-fusion}

The untwisted cohomology of $X_m$ sees the invariant part of
restricted cohomology. Kummer coefficients recover the other
eigenspaces and their products. We prove
Theorem~\ref{main:character-fusion}, describe the Kummer coefficients
on the resolution strata and compute the resulting Hodge series
in Subsection~\ref{subsec:character-hodge-series}.

\subsection{The angular local system}

Fix a cyclotomic field $K\subset\C$ containing the roots of unity
under consideration. All assertions involving finitely many contact
orders can be made over one such field. For a root of unity
$\chi\in K$, let $\mathcal L_\chi$ be the rank-one $K$-local system
on $\mathbb G_m$ whose holonomy around the positive generator of
$\pi_1(\mathbb G_m,1)$ is multiplication by $\chi$. We rigidify its
fiber at $1$ by $K$. The tensor identifications
$\mathcal L_\chi\otimes\mathcal L_\psi\simeq
\mathcal L_{\chi\psi}$ use these rigidifications. They also determine the multiplicative
identification $\operatorname{mult}^*\mathcal L_\chi\simeq
\mathcal L_\chi\boxtimes\mathcal L_\chi$, where
$\operatorname{mult}(a,b)=ab$: the two holonomy representations
agree, and the identification is fixed at $(1,1)$. These finite-order
local systems carry the weight-zero Hodge structure obtained from a
finite cyclic cover. We take an individual character summand over $K$.
Over $\Q$ we use the projector obtained by summing once over the
distinct characters of its Galois orbit.

Put
\begin{equation}\label{eq:character-contact-complex}
 \mathcal V_m=R(\operatorname{ac}_m)_!\Q_{X_m}[2md],
 \qquad
 U_{m,\chi}^j=
 H_c^{2md+j+1}(X_m;\operatorname{ac}_m^*\mathcal L_\chi).
\end{equation}
Here $d=N-1$ as in the introduction. The cohomology sheaves of
$\mathcal V_m$ are local systems. They are trivialized by
$a=\lambda^m$, with fiber $\AH_m^*(f)$. With the usual convention
for parallel transport of cohomology, their positive holonomy is
$(T_m^{-1})^*$. Indeed the lifted path transports points by $T_m$,
and transport of cohomology is pullback by its inverse. Write
\[
 \AH_{m,\chi}^j=
 \ker(T_m^*-\chi:\AH_m^j(f)\otimes K\longrightarrow
                         \AH_m^j(f)\otimes K).
\]
This fixes the character convention throughout this section.

\begin{theorem}[Fusion retaining the angular characters]
\label{thm:coefficient-fusion}
There are natural isomorphisms of mixed Hodge structures over $K$
\begin{equation}\label{eq:character-angular-splitting}
 U_{m,\chi}^j\simeq
 \AH_{m,\chi}^j\oplus\AH_{m,\chi}^{j-1}(-1).
\end{equation}
Both sides vanish if $\chi^m\ne1$. Restricted fusion and its
unrestricted extension induce products
\begin{equation}\label{eq:character-products}
 \AH_{m,\chi}^i\otimes\AH_{n,\psi}^j
 \longrightarrow\AH_{m+n,\chi\psi}^{i+j},
 \qquad
 U_{m,\chi}^i\otimes U_{n,\psi}^j
 \longrightarrow U_{m+n,\chi\psi}^{i+j}.
\end{equation}
Both products vanish unless $\chi^n\psi^m=1$.
The latter product has the four formulas of
\eqref{unres:product}, with the eigenspaces in place of the invariant
spaces. It is associative and graded commutative. On every nonzero
sector the lifted source-circle action gives
\begin{equation}\label{eq:character-bv}
 \Delta(a)=0,\qquad \Delta(\vartheta a)=m a.
\end{equation}
It is a BV operator, and its Hodge interpretation has target twist
$(-1)$ as in \eqref{eq:unrestricted-bv-mhs}.
The products, circle operators, and all localization maps preserve
the character decomposition of the resolution filtration.
\end{theorem}

\begin{proof}
\emph{Step 1: identify the retained eigenspace.}
After the finite cover $a=\lambda^m$, the family is the product
$\mathbb G_m\times R_m$. Tensoring its direct-image local system
with $\mathcal L_\chi$ makes its holonomy on the
$T_m^*$-eigenspace of eigenvalue $\rho$ equal to
$\rho^{-1}\chi$. For a rank-one local system on $\mathbb G_m$
with holonomy $c\ne1$, its ordinary cochain complex is the
acyclic two-term complex $K\xrightarrow{c-1}K$; duality gives the
same vanishing for compact supports. Thus only $\rho=\chi$
contributes. Its two angular groups are $K$ in compact-support
degree $1$ and $K(-1)$ in degree $2$. The finite-cover trace,
normalized exactly as in \eqref{unres:normalized-pullback}, proves
\eqref{eq:character-angular-splitting}. The eigenspace projectors
are morphisms of mixed Hodge structures over $K$.

\emph{Step 2: construct the products.}
Proposition~\ref{prop:source-monodromy} gives
\[
 T_{m+n}^*(a\star b)=\chi\psi(a\star b)
 \quad\text{if }T_m^*a=\chi a,\quad T_n^*b=\psi b.
\]
This gives the first product in \eqref{eq:character-products}.
When the input sectors are nonzero, $\chi^m=\psi^n=1$. Since
$T_{m+n}^{m+n}=1$, a nonzero output requires
\[
 1=(\chi\psi)^{m+n}=\chi^n\psi^m.
\]
Tensor the restricted product with exterior
multiplication in the angular generator, and use
\eqref{eq:character-angular-splitting}, to obtain the second.
The proofs of associativity, graded commutativity, and the Hodge
assertion are the proofs for \eqref{unres:product}, now on each
character summand. This construction is a fiberwise tensor operation
on the angular local systems over the same $a\in\mathbb G_m$;
it does not assert a map of contact loci multiplying two independent
leading coefficients.

\emph{Step 3: lift rotation and prove the BV assertion.}
The pullback of $\operatorname{ac}_m^*\mathcal L_\chi$ around
one source-circle orbit has holonomy $\chi^m$. If the sector is
nonzero, this is $1$, so parallel transport along the orbit defines
a circle-equivariant lift, normalized to be the identity at the
identity of the circle. On the angular cover the calculation in
Theorem~\ref{thm:unrestricted-bv} applies with these coefficients
and gives \eqref{eq:character-bv}. Equivalently,
$\Delta=E\partial_\vartheta$, where $E$ multiplies contact order
$m$ by $m$. The two derivations commute, so the same calculation
proves the square-zero and second-order identities.

\emph{Step 4: retain the filtration.}
Source rotation preserves each ideal-order stratum. Hence the
finite character projectors commute with all closed restrictions,
open extensions and connecting maps. For the pairing one also
needs simultaneous equivariance at the three contact orders.
Remark~\ref{rem:torsion-symmetry} gives this for the full diagram
defining \eqref{eq:filtered-specialization-product} below. Thus the
pairing sends the tensor of the $\chi$- and $\psi$-summands to the
$\chi\psi$-summand. The same angular cover and the equivariant
quasi-isomorphism of Lemma~\ref{lem:angular-mixed-complex} apply
at every filtration step. They give the lifted rotation formula on
the character diagrams. Since finite projectors split in characteristic
zero, localization and passage to the spectral sequence retain
these summands and maps.
\end{proof}

\begin{remark}\label{rmk:character-rationality}
Taking the Galois-invariant sum of the character sectors gives a
rational object. Equivalently, at contact order $m$ one uses the
regular cyclic local system $(a\mapsto a^m)_*\Q$ and its rational
idempotents. Thus adjoining individual roots of unity is a device
for displaying the summands, not an additional choice in the
rational construction. A compatible family of eigenspaces is
necessary for a product; independent choices of bases are not.
\end{remark}

For $\chi=e^{2\pi\mathrm i c}$, $c\in\Q$, the connection
$\nabla=d-c\,da/a$ has positive holonomy $\chi$. Finite cyclic
descent supplies its $K$-structure. Localization, tensor product
and trace commute with period comparison, giving the same
character products in the Betti and de Rham realizations.

\subsection{Local systems on resolution strata}

Let $E_I^\circ$ be a stratum of a log resolution, and write
$f\circ h=u\prod_{i\in I}y_i^{N_i}$ in a normal-crossing chart.
Let $P_I\to E_I^\circ$ be the product of the punctured normal line
bundles of its components. It is a torus bundle of relative
dimension $r=|I|$, with angular map
\[
 a_I(p,(v_i))=u(p)\prod_{i\in I}v_i^{N_i}.
\]
The expression glues across changes of the normal coordinates.
Denote its projection by $\pi_I$.

\begin{proposition}[The coefficient on an angular stratum]
\label{prop:character-resolution}
One has
\[
 R(\pi_I)_!a_I^*\mathcal L_\chi=0
 \quad\text{unless}\quad \chi^{N_i}=1\text{ for every }i\in I.
\]
When these equalities hold, the sheaf
$\mathcal L_{I,\chi}=R^0(\pi_I)_*a_I^*\mathcal L_\chi$ is a
rank-one finite-order local system on $E_I^\circ$, and
\begin{equation}\label{eq:angular-stratum-cohomology-sheaves}
 R^{r+k}(\pi_I)_!a_I^*\mathcal L_\chi
 \simeq\mathcal L_{I,\chi}\otimes
       \bigl(\bigwedge^{r-k}K^r\bigr)(-k),\qquad 0\le k\le r.
\end{equation}
All other cohomology sheaves vanish. These are statements about
cohomology sheaves, not a splitting of the derived direct image.
\end{proposition}

\begin{proof}
\emph{Step 1: compute on a torus fiber.}
The holonomy around the $i$th coordinate circle is
$\chi^{N_i}$. If one of these scalars is not $1$, the corresponding
one-variable complex is acyclic. K\"unneth makes the entire
fiber cohomology vanish, and compact-support base change proves
the first assertion.

\emph{Step 2: descend the constant fiber coefficient.}
If all the scalars are $1$, the coefficient system is constant on
each connected torus fiber. Its fiberwise flat sections define
$\mathcal L_{I,\chi}$. In a normal-coordinate chart it is the
pullback of $\mathcal L_\chi$ by the unit $u$. Changes of normal
coordinates provide its transition isomorphisms; equivalently it
is an eigensheaf of the cyclic torsor with exponent
$\gcd_{i\in I}N_i$ associated to that unit. Torus-bundle transition
maps are translations, which act trivially on torus cohomology.
The standard compact-support cohomology of $(\mathbb G_m)^r$
therefore gives \eqref{eq:angular-stratum-cohomology-sheaves}.
\end{proof}

The normal affine factors in a contact stratum contribute their
usual traces and Tate twists. Proposition~\ref{prop:character-resolution}
therefore gives the character coefficients of the resolution
filtration without replacing the cyclic covers by their dimensions.
The boundary maps between strata remain the localization maps with
these coefficient systems. In particular, a fiberwise decomposition
of a torus does not justify discarding the extension data of the
filtered contact complex.

\subsection{Hodge series of the character complexes}\label{subsec:character-hodge-series}

Continue with the cyclotomic field \(K\subset\C\) and the
angular local systems \(\mathcal L_\chi\). We fix the indicated
embedding of \(K\) into \(\C\) when computing Hodge numbers. These local
systems are variations of Hodge structure of type \((0,0)\) with
finite monodromy; their cohomology has a mixed Hodge structure with
\(K\)-action.
For a complex algebraic variety \(Y\) and a finite-monodromy local
system \(\mathcal L\) of this kind on \(Y\), write
\[
 E_c(Y,\mathcal L;u,v)
 =\sum_{k,a,b}(-1)^k
 \dim_\C\operatorname{Gr}_F^a\operatorname{Gr}_{a+b}^W
 \bigl(H_c^k(Y,\mathcal L)\otimes_K\C\bigr)u^av^b.
\]
Here \(F\) and \(W\) are the Hodge and weight filtrations. For the
constant rational local system we omit \(\mathcal L\). Put \(q=uv\).
Thus \(E_c(\A^r;u,v)=q^r\), and the Tate twist \((1)\) multiplies
the Hodge polynomial by \(q^{-1}\).

Using the centered contact loci \(X_m\) and leading-coefficient maps
\(\operatorname{ac}_m\) from \eqref{eq:intro-R}, define
\begin{equation}\label{eq:zeta-character-series}
 \begin{split}
 a_{m,\chi}&=q^{-Nm}
 E_c(X_m,\operatorname{ac}_m^*\mathcal L_\chi;u,v),\\
 Z_{H,\chi}(f;T)&=\sum_{m\ge1}a_{m,\chi}T^m,
 \qquad Z_H(f;T)=Z_{H,1}(f;T).
 \end{split}
\end{equation}
Our normalization differs by the constant factor \(q^N\) from the
convention using \(q^{-N(m+1)}\) for jets of order \(m\).

We keep the angular complexes \(\mathcal V_m\) of
\eqref{eq:character-contact-complex} together with their Kummer
realizations and the fusion, rotation and localization maps of
Theorem~\ref{thm:coefficient-fusion}. Taking the Hodge Euler
characteristic of
\(R\Gamma_c(X_m,\operatorname{ac}_m^*\mathcal L_\chi)(Nm)\)
at each order gives \eqref{eq:zeta-character-series}. This step
retains the alternating Hodge numbers and forgets the maps.
In particular, a linear fusion map alone gives no product
identity between the Hodge polynomials of its source and target.

The character series are rational functions of $T$ over $\Q(u,v)$.
More precisely, for a log resolution $h$ with numerical data
$N_i,\nu_i$ as in Section~\ref{sec:resolution-strata} below, one has
\[
 Z_{H,\chi}(f;T)=
 \sum_{\substack{\varnothing\ne I\subset I_0\\
                  \chi^{N_i}=1\ (i\in I)}}
 E_c(E_I^\circ\cap h^{-1}(0),\mathcal L_{I,\chi};u,v)
 \prod_{i\in I}\frac{(q-1)q^{-\nu_i}T^{N_i}}
                       {1-q^{-\nu_i}T^{N_i}}.
\]
Indeed, apply the character formula of Denef and Loeser
\cite[\S2.1, Theorem~2.2.1 and Proposition~2.2.2]{DLmotivic}
on $\A^N$ with center $\{0\}$, taking the Kummer coefficient
of positive holonomy $\chi$. Under Hodge realization the
coefficient on a contributing stratum is the one in
Proposition~\ref{prop:character-resolution}. Each positive normal
order contributes a term in the indicated geometric series.
The factor $q^N$ in our normalization cancels the prefactor
$q^{-N}$ in the resolution formula. For an isolated analytic germ
use the polynomial representative constructed at the beginning
of Section~\ref{sec:resolution-strata}. The resulting finite-jet
isomorphisms preserve the leading coefficient.

\section{Resolution strata and angular varieties}
\label{sec:resolution-strata}

Let \(d=N-1\). We describe a closed filtration that computes every
\(\AH_m^j(f)=H_c^{2md+j}(R_m;\Q)\), including its Tate twists.
The angular varieties attached to a fixed resolution will also supply
the labels for the marked theta bases of
Section~\ref{sec:marked-angular-basis}.

\subsection{Polynomial representatives and angular varieties}

We work with a polynomial representative of the germ. This entails no loss
of generality after a choice of analytic right-equivalence. Here is the
finite-determinacy argument that we use. Let
\(\mathcal O=\C\{x_1,\ldots,x_N\}\), let
\(\mathfrak m=(x_1,\ldots,x_N)\), and let
\(J(f)=(\partial_1f,\ldots,\partial_Nf)\). If
\(\mu=\dim_\C\mathcal O/J(f)<\infty\), then
\(\mathfrak m^\mu\subset J(f)\). For
\(r\in\mathfrak m^{\mu+3}\), it follows that
\[
 r\in\mathfrak m^3J(f),\qquad
 \nabla r=B\nabla f,\qquad B\in\operatorname{Mat}_N(\mathfrak m^2).
\]
For \(f_s=f+sr\), the matrix \(1+sB\) is invertible on a common
neighbourhood of \(0\), for \(0\le s\le1\). Thus
\(r=v_s\cdot\nabla f_s\) for holomorphic vector fields
\(v_s\in(\mathfrak m^3)^N\) depending continuously on \(s\).
The uniform cubic bound gives a common smaller neighborhood on which
the negative flow exists up to time one. Differentiating gives
\(\frac{d}{ds}(f_s\circ\Phi_s)=0\), hence \(f_s\circ\Phi_s=f\).
Taking \(f+r\) to be the Taylor polynomial through degree \(\mu+2\)
proves the assertion. The chosen right-equivalence induces an
isomorphism on every centered jet space and restricted contact locus.
We fix this choice throughout the construction.

Fix a projective log resolution
\(h:Y\to\C^N\) of \(f^{-1}(0)\) and the ideal \(\mathfrak m\).
Thus \(Y\) is smooth, \(h\) is an isomorphism away from
\(f^{-1}(0)\), and the supports of \(\operatorname{div}(f\circ h)\)
and \(h^{-1}(0)\) are simple normal crossings divisors. Write
\[
 \operatorname{div}(f\circ h)=\sum_{i\in I_0}N_iE_i,
 \qquad
 K_{Y/\C^N}=\sum_{i\in I_0}(\nu_i-1)E_i,
\]
where \(I_0\) is a finite ordered index set, \(N_i>0\), and a
nonexceptional component has \(\nu_i=1\). For a nonempty subset
\(I\subset I_0\), put
\[
 E_I^\circ=\bigcap_{i\in I}E_i\setminus\bigcup_{j\notin I}E_j.
\]
Consider a connected component \(S\) of \(E_I^\circ\) contained in
\(h^{-1}(0)\). For a line bundle \(L\), let \(L^\times\) denote
its total space with the zero section removed. Define
\begin{equation}\label{eq:marked-angular-torus}
 \mathcal P_S=\prod_{i\in I}^{S}(N_{E_i/Y}|_S)^\times,
 \qquad
 T_S=\left\{(p,(v_i))\in\mathcal P_S:
          u(p)\prod_{i\in I}v_i^{N_i}=1\right\}.
\end{equation}
Here \(N_{E_i/Y}\) is the normal line bundle of \(E_i\) in \(Y\),
and the product is the fiber product over \(S\). The equation means the following. In normal
coordinates \((z_i)_{i\in I}\), write
\(f\circ h=u\prod_{i\in I}z_i^{N_i}\), and regard \(v_i\) as the
coordinate of a nonzero normal vector. If \(z_i'=c_i z_i\), then
\(v_i'=c_i|_S v_i\) and
\(u'=u\prod_{i\in I}(c_i|_S)^{-N_i}\). Hence the equation is
independent of the coordinates. Its derivative in a normal torus
coordinate is nonzero. Consequently \(T_S\) is smooth of complex
dimension \(N-1=d\). It may have several connected components.

For a tuple \(w=(w_i)_{i\in I}\) of positive integers, define
\begin{equation}\label{eq:marked-angular-labels}
 m(w)=\sum_{i\in I}N_iw_i,
 \qquad
 a(w)=\sum_{i\in I}(\nu_i-N_i)w_i.
\end{equation}
The tuple \(w\) records the orders of contact of the lifted arc with
\(E_i\). For each fixed \(m\), only finitely many tuples satisfy
\(m(w)=m\).

\subsection{The resolution filtration}

\begin{proposition}\label{prop:marked-filtration}
For every \(m>0\) and every sufficiently large integer \(L\), the
variety
\[
 R_m^{L}:=\{\gamma\in V_L:f(\gamma)\equiv t^m\pmod {t^{m+1}}\}
          =R_m\times\C^{N(L-m)}
\]
has a finite filtration by closed algebraic subsets whose successive
differences are disjoint unions of smooth varieties \(U_{S,w}\), indexed
by the preceding pairs \((S,w)\) with \(m(w)=m\). For every integer
\(j\), there are isomorphisms of rational vector spaces
\begin{equation}\label{eq:marked-angular-degree}
 \begin{split}
 \dim_\C U_{S,w}&=N(L+1)-\sum_{i\in I}\nu_iw_i-1,\\
 H_c^{2md+2N(L-m)+j}(U_{S,w};\Q)
   &\simeq H_{2d-2a(w)-j}(T_S;\Q).
 \end{split}
\end{equation}
More precisely, there is an isomorphism of mixed Hodge structures
\begin{equation}\label{eq:marked-angular-hodge}
 H_c^{2md+2N(L-m)+j}(U_{S,w};\Q)(N(L-m))
 \simeq
 H_c^{j+2a(w)}(T_S;\Q)(a(w)-md).
\end{equation}
Here \((r)\) denotes the Tate twist, with \(\Q(1)\) of weight
\(-2\). These groups vanish unless
\(0\le 2a(w)+j\le2d\). In particular, the term with \(j=0\)
vanishes unless \(0\le a(w)\le d\).
\end{proposition}

\begin{proof}
By blowing up intersections of components, choose a regular toroidal
refinement that is \(m\)-separating. This means that the multiplicities
of any two intersecting components have sum greater than \(m\).
Such a refinement exists by \cite[Lemma~2.9]{BBLN}.

Write \(w=kv\), where \(v\in\Z_{>0}^{I}\) is primitive. Its ray
occurs in the refined fan whenever
\(N(v):=\sum_iN_iv_i\le m\). Indeed, if it lay in the relative
interior of a regular cone of dimension at least two, it would be a
positive integral combination of at least two primitive ray generators.
Those two rays would correspond to intersecting divisors whose
multiplicities have sum at most \(N(v)\), contradicting separation.
The corresponding divisor has multiplicity \(N(v)\) and
\(\nu(v)=\sum_i\nu_i v_i\). The latter identity follows by
computing the Jacobian in monomial coordinates.

Over \(S\), the open part of this divisor is
\(\mathcal P_S/\mathbb G_{m,v}\), where
\(\mathbb G_{m,v}=\{(z^{v_i})_{i\in I}:z\in\C^\times\}\)
is the one-dimensional subtorus with cocharacter \(v\). The punctured normal line
of the open divisor is \(\mathcal P_S\). Indeed, complete \(v\) to an integral
torus basis in each normal chart. Changes of frame act by the
restricted units and their monomials in this basis, so both
identifications glue. The angular cover is then exactly \(T_S\).
An arc of total order \(m\) meeting the open divisor has contact
\(k=m/N(v)\) with it.

\emph{The projective jet calculation.}
We give the stratum argument for an arbitrary projective separating
resolution. This will also allow weights on nonexceptional components
in Section~\ref{sec:multiplicative-spectral}. For the filtration
by exceptional weights on a composition of smooth blowups see
\cite[Lemmas~2.3 and 2.5--2.7]{BBLN}.

Write \(h:Y\to X\) for the refined resolution over the affine base,
using \(E_i,N_i,\nu_i\) for its components and their data. Choose
a relatively very ample and generated divisor \(W=-\sum_i b_i E_i\)
with \(b_i\ge0\). One may take \(W\) exceptional. Indeed, subtract
from a relatively very ample divisor the pullback of its pushforward,
which is principal on affine space. Sections of the resulting
exceptional divisor are regular functions downstairs by normality,
since the exceptional image has codimension at least two. A positive
coefficient on an exceptional prime would force every section to
vanish there, contrary to relative generation.

Choose generators \(g_1,\ldots,g_s\) of
\(\mathfrak a=h_*\mathcal O_Y(W)\subset\mathcal O_X\), including
sections giving a relative projective embedding. Thus evaluation
as sections gives a closed immersion
\[
  Y\hookrightarrow X\times\mathbb P^{s-1},\qquad
  P\longmapsto(h(P),[g_1(P):\cdots:g_s(P)]).
\]
Extend a jet of \(R_m^L\) arbitrarily to an arc. Its generic point
is outside \(f=0\), so it lifts uniquely by properness. Separation
forces the center of the lift to lie on precisely one \(E_i^\circ\),
with contact \(k=m/N_i\). Global generation gives
\(\mathfrak a\mathcal O_Y=\mathcal O_Y(W)\), hence the ideal order
is \(b=kb_i\). Take \(L\) larger than all these finitely many
orders. The conditions \(\ord_\gamma\mathfrak a\ge b\) are closed.
On the exact-order locus the projective coordinates
\[
 [t^{-b}g_1(\gamma):\cdots:t^{-b}g_s(\gamma)]
                       \pmod {t^{L-b+1}}
\]
determine the lifted jet through degree \(L-b\), regularly wherever
one of their constant terms is nonzero. Its center therefore
partitions this locus into open and closed pieces, the inverse
images of the disjoint \(E_i^\circ\). Indeed, each is also the
inverse image of the closed \(E_i\) there. Separate the connected
components of the original strata to obtain the pieces \(U_{S,w}\).

Fix one such piece and put \(e=k(\nu_i-1)\) and \(h_0=\max(e,b)\).
Increase \(L\) so that \(L\ge 2h_0\) and \(L-h_0\ge k\) on every
piece. In local \'etale coordinates on \(Y\), extend the determined
\((L-h_0)\)-jet to an \(L\)-jet \(\eta\) by setting the new
coefficients to zero. All lifts of \(\gamma\) have the form
\(\eta+t^{L-h_0+1}u\) in these coordinates, where
\[
 (dh)_\eta u\equiv t^{-(L-h_0+1)}(\gamma-h(\eta))
                                      \pmod {t^{h_0}} .
\]
Indeed the quadratic terms vanish modulo \(t^{L+1}\). The system is
solvable by arc lifting. Conversely an upstairs solution extends to
an arc by smoothness, so it is in the indicated lifting space.
The matrix agrees modulo \(t^{h_0}\) with the differential on an
actual lifted arc. Its Smith exponents sum to \(e\) by the relative
Jacobian formula, so the kernel has dimension \(e\) over \(\C\).
Solving on open sets of nonvanishing maximal minors gives a locally
trivial affine-space bundle of rank \(e\) over \(U_{S,w}\).

The same upstairs jets form a locally trivial affine-space bundle
of rank \(NL-k\) over \(T_S\). In normal coordinates one fixes
the center, the first \(k-1\) vanishing normal coefficients and
the specified \(k\)-th normal coefficient. The upstairs space is
smooth, hence so is \(U_{S,w}\) by the first bundle description.
Both projections induce ordinary homology isomorphisms. Returning
to the original indices, \(\nu_i=\nu(v)\) for the refined divisor,
and therefore
\[
 \dim_\C U_{S,w}=N(L+1)-k\nu(v)-1.
\]
Poincar\'e duality on \(U_{S,w}\), followed by the homology isomorphisms,
gives \eqref{eq:marked-angular-degree}, since
\[
 2\dim_\C U_{S,w}-\bigl(2md+2N(L-m)+j\bigr)
       =2d-2a(w)-j.
\]
The two affine fibrations are algebraic. Their compact-support Thom
isomorphisms, with their Tate twists, give
\[
 H_c^q(U_{S,w};\Q)
 \simeq
 H_c^{q-2(NL-\sum_i\nu_iw_i)}(T_S;\Q)
       (-NL+\textstyle\sum_i\nu_iw_i).
\]
Substitution of \(q=2md+2N(L-m)+j\) proves
\eqref{eq:marked-angular-hodge}; equivalently, one may use the mixed
Hodge structures in the proof of \cite[Proposition~1.2]{BBLN}.
Finally, \(H_c^r(T_S;\Q)=0\) for \(r<0\) or \(r>2d\), which
proves the asserted range.
\end{proof}

For any fixed positive integer \(M\), one \(M\)-separating refinement
is also \(m\)-separating for every \(1\le m\le M\). Choose its
relatively very ample divisor once, and then choose a common
\(L\ge M\) large enough for all these finitely many orders.
Proposition~\ref{prop:marked-filtration} then supplies their closed
filtrations simultaneously. Thus the original resolution supplies
finitely many angular varieties \(T_S\) for all orders, while one
refinement and one jet level suffice for any prescribed finite range
of orders. The resulting filtrations, and the choices made from them,
remain part of the data.

\section{The multiplicative contact spectral sequence}
\label{sec:multiplicative-spectral}

We construct a common ideal-order filtration for restricted and
unrestricted fusion. The restricted specialization supplies the
filtered product; finite angular descent supplies the unrestricted
product and BV operator. We identify both first pages, and then
separate the proved specialization formula from the remaining
normal-multiplicity conjecture.

\subsection{A fixed ideal and its open filtration}

Fix a finitely generated ideal $\mathfrak a\subset\mathcal O_{\C^N,0}$
containing $f^c$ for some integer $c\ge1$. For a centered arc $\gamma$, define
\[
 \ord_\gamma\mathfrak a
   =\min_s\ord_t g_s(\gamma(t)),
\]
where $g_s$ are any finite set of generators of $\mathfrak a$.
This integer is independent of the generators. On an arc of contact
order $m$ with $f$, it is at most $cm$. Choose an integer
$C\ge\max(1,c)$, and put
\[
 L_m=Cm,\qquad e_m=N(L_m-m),\qquad
 \mathcal R_m=R_m^{L_m}=R_m\times\mathbb A^{e_m}.
\]
The ideal order on $\mathcal R_m$ is determined by these finite jets.
For every integer $v$ define
\begin{equation}\label{eq:ideal-open-strata}
 U_{m,v}=\{\gamma\in\mathcal R_m:
                       \ord_\gamma\mathfrak a\le v\},\qquad
 S_{m,v}=U_{m,v}\setminus U_{m,v-1}.
\end{equation}
Thus $U_{m,v}$ is open in $\mathcal R_m$, $S_{m,v}$ is closed in
$U_{m,v}$, $U_{m,v}=\varnothing$ for $v<0$, and
$U_{m,v}=\mathcal R_m$ for $v\ge cm$.
These statements remain algebraic for holomorphic generators $g_s$:
only their Taylor polynomials through degree $L_m$ are used.

Set
\begin{equation}\label{eq:ideal-filtered-complex}
 \mathcal C_m=C_c^H(\mathcal R_m)[2md+2e_m](e_m),\qquad
 P^p\mathcal C_m=C_c^H(U_{m,-p})[2md+2e_m](e_m).
\end{equation}
The transition maps are extensions by zero. We take this finite
diagram (suppressing repeated extreme stages) in the enhanced
derived category of mixed Hodge structures, using the six operations
of Section~\ref{sec:compact-specialization}. Its full stage is canonically
$C_c^H(R_m)[2md]$ by affine trace, so
$H^j(\mathcal C_m)=\AH_m^j(f)$. Its
increasing filtration on cohomology is
\begin{equation}\label{eq:ideal-cohom-filtration}
 P_v\AH_m^j(f)=
 \im\left(H_c^{2md+2e_m+j}(U_{m,v};\Q)(e_m)
                      \longrightarrow\AH_m^j(f)\right),
 \qquad P^p\AH_m^j(f)=P_{-p}\AH_m^j(f).
\end{equation}
The image in this formula is a sub-mixed-Hodge structure.
For the scalar summand put $P_v\Q1=0$ for $v<0$ and
$P_v\Q1=\Q1$ for $v\ge0$.

We recall why these diagrams give actual filtered complexes.
For a finite poset and a vertex $a$, let $L_aD$ be the diagram
which is $D$ on vertices $b\ge a$ with identity transitions there,
and zero elsewhere. In the derived category of diagrams and in
the homotopy category of coherent diagrams of derived objects,
$L_a$ is
left adjoint to evaluation at $a$. Thus the comparison is fully
faithful on maps out of each $L_aD$. These objects generate both
categories by finite cones and shifts. Indeed, for a diagram $F$
take the cofiber of $L_aF_a\to F$ at a minimal remaining vertex
and proceed in order. This kills that vertex and preserves the
zeros at the vertices already removed. Hence the comparison is
an equivalence. On a linear sequence one may replace the arrows
successively by mapping cylinder inclusions, functorially for maps
of complexes. A morphism in the derived category of diagrams then
gives a roof of filtered maps. A stagewise quasi-isomorphism induces
an isomorphism on the first page by localization.

\subsection{The ideal-order estimate}

Use the parameters \eqref{eq:dr-algebraic-parameters}, but apply
principal parts to jets of lengths $L_m,L_\ell$. They give linear
isomorphisms
\[
 \Psi_q:V_{L_m}\times V_{L_\ell}\xrightarrow{\sim}V_{L_{m+\ell}}.
\]
The normalization of the scales continues to use the contact orders
$m,\ell$, not the jet lengths $L_m,L_\ell$.

\begin{lemma}\label{lem:ideal-winding}
Suppose that $q\to0$, the input jets converge to
$(\gamma_1^0,\gamma_2^0)\in\mathcal R_m\times\mathcal R_\ell$,
and the output belongs to $\mathcal R_{m+\ell}$. Write
$a_i=\ord_{\gamma_i^0}\mathfrak a$. For all sufficiently small
parameters in this sequence,
\[
 \ord_{\Psi_q(\gamma_1,\gamma_2)}\mathfrak a\le a_1+a_2.
\]
The contact-support conclusion of Lemma~\ref{fus:support} remains
valid at these jet lengths. More precisely, on a compact set of
input data, let $v_i$ be fixed upper bounds for the ideal orders
of the limiting input contact jets. Then the output ideal order
is at most $v_1+v_2$ uniformly for sufficiently small $|q|$ whenever
the output has the required contact. The same holds through the
compact matched-denominator homotopies used in associativity.
\end{lemma}

\begin{proof}
Choose one constant linear combination $g$ of the generators of
$\mathfrak a$ whose order on $\gamma_i^0$ is $a_i$ for both
$i=1,2$. The excluded choices form two proper linear subspaces of
the space of coefficients. Replace $g$ by its Taylor polynomial
through degree $L_{m+\ell}$; all relevant orders are unchanged.
Let
\[
 Y_q(T)=\gamma_1\!\left(\frac{\epsilon_1}{T-b_1}\right)
       +\gamma_2\!\left(\frac{\epsilon_2}{T-b_2}\right).
\]
Choose a sufficiently large $R$ such that
$g(\gamma_i^0(1/z))$ has no zero on $|z|=R$ and has winding number
$-a_i$ there. On $T=b_i+\epsilon_i z$, $|z|=R$, the function
$g(Y_q(T))$ converges uniformly to $g(\gamma_i^0(1/z))$.
The circles are disjoint for small $q$, and the winding numbers
are consequently $-a_1,-a_2$.

Every finite pole of $g(Y_q)$ lies inside these circles. The argument
principle on their exterior in $\mathbb P^1$, which contains
$\infty$, therefore gives
\[
 \ord_\infty g(Y_q)\le a_1+a_2.
\]
If the output ideal order were larger, the first $L_{m+\ell}$
coefficients would contradict this inequality, since
$a_1+a_2\le c(m+\ell)\le L_{m+\ell}$. The boundary nonvanishing
also excludes the possibility $g(Y_q)\equiv0$.

For the contact-support assertion, use
$B(T)=(T-b_1)^m(T-b_2)^\ell$ in the proof of
Lemma~\ref{fus:support}. Although $Y_q$ now has larger pole bounds,
$Bf_{\le m+\ell}(Y_q)$ still has polynomial part $1$ when the
output has the required contact. Its pole orders remain bounded,
so the same contour estimates apply.

We spell out the point needed for denominator homotopies. If the
$i$th local rational input is $P_i(z)/D_i(z)$, where $D_i$ is monic
of degree $L_{m_i}=Cm_i$, with $m_1=m$ and $m_2=\ell$, and the quotient agrees with
$\gamma_i(1/z)$ through order $L_{m_i}$, enclose all roots of $D_i$
in $|z|<R$. For large common $R$, the branch on the exterior is
\[
 D_i(z)^{1/C}=z^{m_i}\exp\left(
            C^{-1}\log(D_i(z)/z^{Cm_i})\right),
\]
where the logarithm is taken near $1$. Replace $B$ by
\[
 \prod_i\epsilon_i^{m_i}
       D_i\!\left((T-b_i)/\epsilon_i\right)^{1/C}.
\]
Its product with $f(Y_q)$ is holomorphic outside the pole discs,
tends to $1$ at infinity, and is uniformly bounded on their
boundaries. Exterior Cauchy decomposition supplies the same support
estimate. No extension of the displayed roots across a pole disc is
used. The ideal-order argument also applies, because the matched
$L_{m_i}$-jet determines each $a_i\le cm_i\le L_{m_i}$.
A sequence violating a fixed bound on compact input and homotopy
data would have a convergent subsequence contradicting the estimates
at its limit. The same proof with any finite collection of disjoint
pole discs adds the limiting bounds, provided the ratio of each
radius to its distance from every other center tends to zero.
\end{proof}

\begin{theorem}[Filtered fusion]\label{thm:filtered-fusion}
The product on $\AH^*(f)$ is filtered for
\eqref{eq:ideal-cohom-filtration}:
\[
 P_v\AH_m^i(f)\star P_w\AH_\ell^j(f)
       \subset P_{v+w}\AH_{m+\ell}^{i+j}(f).
\]
It is induced by a morphism of filtered mixed Hodge complexes.
The associated spectral sequences are multiplicative spectral
sequences of rational mixed Hodge structures, with
\begin{equation}\label{eq:ideal-eone}
 E_1^{p,q}(m)=
 H_c^{2md+2e_m+p+q}(S_{m,-p};\Q)(e_m)
 \quad\Longrightarrow\quad \AH_m^{p+q}(f).
\end{equation}
The differential has bidegree $(r,1-r)$ on page $r$, and multiplication
adds the contact orders and both spectral-sequence indices.
Every differential and page product is a mixed Hodge morphism.
The construction is compatible with de Rham realization and does
not depend on enlarging the additive jet lengths $L_m=Cm$.
\end{theorem}

\begin{proof}
\emph{The convolution diagram.}
Put $n=m+\ell$ and $V=V_{L_m}\times V_{L_\ell}$. Form the closure
$\mathcal Z\subset\mathbb A^1\times V$ of the high-jet
principal-parts family as in \eqref{eq:dr-closure}. Its special
fiber lies in $\mathcal R_m\times\mathcal R_\ell$ by
Lemma~\ref{lem:ideal-winding}. For a bound $B$ put
\[
 W_B=\bigcup_{v+w\le B} U_{m,v}\times U_{\ell,w}.
\]
Up to the shifts and twists in \eqref{eq:ideal-filtered-complex},
$C_c^H(W_B)$ is the convolution stage of the filtered tensor
product. Indeed, take the homotopy colimit of the extensions by zero
from these open rectangles to the full input product, with
$0\le v\le cm$ and $0\le w\le c\ell$. Its natural map to the
extension by zero from $W_B$ is an equivalence. On each rational
stalk in $W_B$ the nonzero terms form a constant diagram on an
upper set with initial index the two actual ideal orders. Outside
$W_B$ all terms vanish. Rational realization detects equivalences.
Applying compact supports and K\"unneth proves the assertion,
naturally in $B$.

Let $\mathcal D_B$ be the closure in $\mathcal Z$ of the punctured
subset with output ideal order greater than $B$. We have
\begin{equation}\label{eq:filtered-bad-exclusion}
       (\mathcal D_B)_0\cap W_B=\varnothing .
\end{equation}
Otherwise a convergent sequence of bad outputs in the family would
have limiting inputs of ideal orders summing to at most $B$, contrary
to Lemma~\ref{lem:ideal-winding}. Here and below a point of the
algebraic closure of a locally closed complex locus is also a limit
in the classical topology.

Set $\mathcal Z^B=\mathcal Z\setminus\mathcal D_B$ and
$C_B=\mathcal Z_0\cap W_B$. The punctured part of $\mathcal Z^B$
is $\mathbb G_m\times U_{n,B}$. By \eqref{eq:filtered-bad-exclusion},
$C_B$ is closed in $W_B$ and open in $(\mathcal Z^B)_0$.
Use closed restriction, open extension and specialization to form
\begin{equation}\label{eq:filtered-specialization-product}
 C_c^H(W_B)\longrightarrow C_c^H(C_B)
 \longrightarrow C_c^H((\mathcal Z^B)_0)
 \xrightarrow{\sigma_{\mathcal Z^B}} C_c^H(U_{n,B}).
\end{equation}
For $B\le B'$ the inclusion $C_B\subset W_B$ is the pullback of
$C_{B'}\subset W_{B'}$. Closed restriction thus commutes with the
open transition maps by base change. The second arrow is compatible
by composition of open extensions. For the last arrow invert $r_0$
in \eqref{eq:dr-derived-specialization} in the category of diagrams
and follow by $r_1$. This constructs a single morphism of filtered
complexes of degree zero, since $e_m$ and $2md$ are additive.
At the full stage the formula is \eqref{eq:dr-fusion-formula} at
the chosen lengths.

\emph{Comparison of lengths.}
First consider the full stage. Under relative Alexander duality,
inverse affine trace is represented by setting the extra input
coefficients to zero. The first $n$ coefficients of the output
then equal the minimal-jet output. Contracting the extra output
coefficients preserves the complement of $\mathcal R_n$, since
contact is determined through degree $n$. Thus the full pairing
is fusion by Lemma~\ref{lem:dr-special-support}. This proves
the asserted containment on cohomology.

We compare the filtered morphisms themselves when $C$ increases.
Denote the longer lengths and their spaces by primes, and let
$i:V\hookrightarrow V'=V\times\mathbb A^a$ be the zero section
of the extra input coefficients, where $a=e'_n-e_n$.
For any space over $V'$ pull back the ambient Thom arrow
\[
 i_!\Q^H_V\longrightarrow\Q^H_{V'}[2a](a).
\]
Proper base change for $i$ gives an arrow from the compact supports
of the inverse image of $iV$ to those of the space, shifted and
twisted as displayed. This construction commutes with closed
restriction and open extension and uses purity only for the ambient
zero section. On $W'_B=W_B\times\mathbb A^a$ it is inverse trace.

Identify $V$ with $iV$ and put
\[
 A^B=(\mathcal Z')^B\cap(\mathbb A^1\times iV),
 \qquad H^B=A^B\cap\mathcal Z.
\]
Off zero both agree with $\mathcal Z^B$ because the first $L_n$
output coefficients agree on $iV$. The inclusion $H^B\subset A^B$
is closed. Also $\mathcal D_B$ maps into $\mathcal D'_B$ by taking
closures, so $H^B$ is open in $\mathcal Z^B$. On the central fiber
$C_B$ lies in $H^B_0$ by \eqref{eq:filtered-bad-exclusion} at the
longer lengths. Thus the product obtained by restricting from $W_B$
to $A^B_0\cap W_B$ and extending to $A^B_0$ has the same
specialization as \eqref{eq:filtered-specialization-product}.
Indeed, restrict from $A^B$ to $H^B$ and extend from $H^B$ to
$\mathcal Z^B$. Both arrows are identities on the punctured family
and their composite on the central input is precisely restriction
to $C_B$ and extension to $(\mathcal Z^B)_0$.

Apply the pulled-back Thom arrow to the entire diagram, including
$A^B\subset(\mathcal Z')^B$. It commutes with
\eqref{eq:dr-derived-specialization} by naturality. On the nonzero
output fiber the inclusion is the graph of the extra coefficients
over the shorter output. It is a section of the affine projection,
and its Gysin map is inverse trace by translation in the fibers.
This proves compatibility under enlargement of the lengths.

\emph{Page maps.}
The associated graded input complexes are given by closed
restriction to $S_{m,-p}$ by localization. This gives
\eqref{eq:ideal-eone} and convergence by finiteness. To see the
page pairing explicitly, take filtered representatives with
inclusion maps as above. Their ordinary tensor filtration computes
the convolution: each intersection of the rectangles is the
rectangle at the coordinatewise minima, and the finite union is
computed by successive pushouts along inclusions. Equivalently,
on underlying vector spaces split each filtration in every
cochain degree and check the colimit on each pair of summands.
For representatives $x\in P^p$, $y\in P^{p'}$ with
$dx\in P^{p+r}$, $dy\in P^{p'+r}$, the identity
\[
 d(x\otimes y)=dx\otimes y+(-1)^{|x|}x\otimes dy
\]
gives the page pairing and its graded Leibniz rule. Indeed this
is the pairing of the associated graded complexes at the first
page, and passage to cohomology gives the same representative
formula at each successive page. Apply the filtered morphism
\eqref{eq:filtered-specialization-product}, inverting the page
isomorphisms in its roof. All maps are mixed Hodge morphisms and
commute with de Rham realization.

The simultaneous rotation of Remark~\ref{rem:torsion-symmetry}
preserves all ideal-order loci: substitution by a source coordinate
of order one preserves the order of every generator. In particular
the rotation preserves the closures $\mathcal D_B$. The argument
of that remark applies to \eqref{eq:filtered-specialization-product}
in the category of diagrams, giving simultaneous equivariance
already for the filtered pairing. We verify the algebra identities
on the pages just below, using the explicit first-page formula.
\end{proof}

\subsection{A closed-family formula for the first-page product}

The first-page operation can be computed without choosing splittings
of the localization sequences. Fix $m,\ell>0$ and put $n=m+\ell$.
For an integer $r\ge0$, let
\begin{equation}\label{eq:eone-contact-closure}
 \mathcal Z_{\ge r}=
 \overline{\{(q,w):q\ne0,\ \Psi_q(w)\in\mathcal R_n,
                \ord_{\Psi_q(w)}\mathfrak a\ge r\}}^{\,\mathrm{red}}
 \subset\mathbb A^1\times(V_{L_m}\times V_{L_\ell}).
\end{equation}
Fix $v,w\ge0$, put $B=v+w$, and remove from
$\mathcal Z_{\ge B}\setminus\mathcal Z_{\ge B+1}$ the part of its
special fiber outside $U_{m,v}\times U_{\ell,w}$. Denote the resulting
locally closed family by $\mathcal T_{v,w}$. Its punctured part is
$\mathbb G_m\times S_{n,B}$.

\begin{proposition}\label{prop:eone-specialization}
The special fiber of $\mathcal T_{v,w}$ is
\[
 C_{v,w}=(\mathcal Z_{\ge B})_0
                   \cap(U_{m,v}\times U_{\ell,w}),
\]
and it is closed in $S_{m,v}\times S_{\ell,w}$. If
$\iota_{v,w}$ denotes this closed inclusion, the first-page product
is induced by
\begin{equation}\label{eq:eone-specialization}
 C_c^H(S_{m,v})\otimes C_c^H(S_{\ell,w})
  \xrightarrow{\boxtimes}C_c^H(S_{m,v}\times S_{\ell,w})
  \xrightarrow{\iota_{v,w}^*}C_c^H(C_{v,w})
  \xrightarrow{\sigma_{\mathcal T_{v,w}}}C_c^H(S_{n,B}),
\end{equation}
with the shifts and Tate twists in \eqref{eq:ideal-eone}.
\end{proposition}

\begin{proof}
By \eqref{eq:filtered-bad-exclusion},
$(\mathcal Z_{\ge B+1})_0$ does not meet the indicated input open
product. A point of $(\mathcal Z_{\ge B})_0$ over that product has
input orders $a\le v$ and $a'\le w$. The winding inequality forces
$B\le a+a'\le v+w=B$, hence $a=v$ and $a'=w$. This proves the
formula and the closedness in the exact-order product.
The deleted special subset is closed in
$\mathcal Z_{\ge B}$: its special fiber lies in the contact product,
where $U_{m,v}\times U_{\ell,w}$ is open. Thus
$\mathcal T_{v,w}$ is an algebraic family to which
Lemma~\ref{lem:dr-specialization} applies.

Take cofibers of \eqref{eq:filtered-specialization-product} from
$B-1$ to $B$. The difference $W_B\setminus W_{B-1}$ is the disjoint
union of the open and closed pieces $S_{m,v}\times S_{\ell,w}$
with $v+w=B$. Indeed each piece is its intersection with the
corresponding open rectangle. The difference
$\mathcal Z^B\setminus\mathcal Z^{B-1}$ is
$\mathcal Z_{\ge B}\setminus\mathcal Z_{\ge B+1}$. Its central fiber
misses $W_{B-1}$ by \eqref{eq:filtered-bad-exclusion} at $B-1$.
Thus on the summand $(v,w)$ the first two arrows on cofibers restrict
to $C_{v,w}$ and extend by zero to this central difference. This
follows by closed--open base change, since the inverse image of
$W_{B-1}$ in that difference is empty.
Specialization commutes with the localization triangles by
\eqref{eq:dr-derived-specialization}. Extension from
$\mathcal T_{v,w}$ to the difference is the identity off zero,
so its specialization already incorporates the indicated extension
by zero on the central fiber. This gives
\eqref{eq:eone-specialization}.
\end{proof}

\emph{Comparison on the first page and completion of the proof of
Theorem~\ref{thm:filtered-fusion}.}
For the chain description put
\[
 V_{m,v}=V_{L_m}\setminus(\mathcal R_m\setminus U_{m,v}).
\]
Since $S_{m,v}$ is closed in $V_{m,v}$ with complement $V_{m,v-1}$,
relative Alexander duality gives
\[
 H_c^{2md+2e_m+j}(S_{m,v};\Q)
     \simeq H_{2m-j}(V_{m,v},V_{m,v-1};\Q).
\]
Write $O=V_{m,v}\times V_{\ell,w}$. The family $\mathcal T_{v,w}$
is closed in the open ambient space
\[
 (\mathbb A^1\times V)\setminus
 \bigl(\mathcal Z_{\ge B+1}\cup(\{0\}\times(V\setminus O))\bigr).
\]
Take the exterior product of two finite relative cycles, with the
Alexander duality sign $(-1)^{ij}$ of Section~\ref{fus:section}
for total degrees $i,j$. Its support stays in this open ambient
for sufficiently small $|q|$ by compactness and
\eqref{eq:filtered-bad-exclusion}. Its boundary misses the central
correspondence and therefore misses the family for small $|q|$.
The relative comparison in Lemma~\ref{lem:dr-special-support}
now identifies \eqref{eq:eone-specialization} with the relative
cycle obtained by applying $\Psi_q$ for small positive $q$.

In this description a boundary may meet the contact locus at
a lower ideal order. On a face in $V_{m,v-1}\times V_{\ell,w}$
the fixed bounds at contact limits are $v-1,w$, and on the other
face they are $v,w-1$. Lemma~\ref{lem:ideal-winding} therefore
places each outgoing boundary in $V_{n,B-1}$ and the full support
in $V_{n,B}$. This applies also to the finite prisms in the
homotopies of Section~\ref{fus:section}. In a nested product first
fix the inner separation, then take the outer separation large
enough for the resulting compact family. For the direct three-center
comparison the three discs give the sum of the three bounds.
Thus the associativity and graded commutativity proofs apply to
these relative pairs. The unit is in filtration degree zero.
This proves the algebra identities on the rational first page,
hence on every page by passage to cohomology. They are identities
of mixed Hodge morphisms since the forgetful functor on mixed
Hodge structures is faithful.

All families in this formula have finite polynomial equations.
Indeed, substitute the Laurent-polynomial matrix $\Psi_q$ into the
contact equations and into the coefficients of $g_s$ of orders
less than $r$. Clear powers of $q$ from the denominators. If $J_r$
is the resulting ideal, the reduced closure is defined by
\[
 \sqrt{J_r:q^\infty},\qquad
 J_r:q^\infty=\{a:q^ha\in J_r\text{ for some }h\ge0\}.
\]
The differences and special fibers specified above then determine
the first-page product. Specialization records multiplicities of
the family; replacing this construction by a count of reduced
special-fiber components would in general lose that information.

\subsection{The BBLN first page on a common separating resolution}

Fix a positive integer $M$. In the algebraic representative used
for Proposition~\ref{prop:marked-filtration}, choose an
$M$-separating log resolution $h:Y\to X$ of $(f,\{0\})$.
Here $X\subset\C^N$ is an affine neighborhood of $0$ on which the
chosen polynomial representative and the resolution are defined.
Write $E_i$ for the components of the reduced total transform,
$N_i=\ord_{E_i}(f\circ h)$, and
$\nu_i=1+\ord_{E_i}(K_{Y/X})$.
The condition of being $M$-separating is
$N_i+N_j>M$ whenever $i\ne j$ and $E_i\cap E_j\ne\varnothing$.
Choose nonnegative integers $b_i$ such that
\[
 W=-\sum_i b_iE_i
\]
is relatively very ample and $\mathcal O_Y(W)$ is generated by its
sections over $X$. Put $\mathfrak a=h_*\mathcal O_Y(W)$, viewed
as an ideal in $\mathcal O_X$. Taking $c$ with $cN_i\ge b_i$ for
every $i$ gives $f^c\in\mathfrak a$.

For $1\le m\le M$, set
\[
 I_m=\{i:h(E_i)\subset\{0\},\ N_i\mid m\},\qquad
 k_i=m/N_i\quad(i\in I_m),\qquad
 E_i^\circ=E_i\setminus\bigcup_{j\ne i}E_j.
\]
Let $\widetilde E_i^\circ\to E_i^\circ$ be the angular-coefficient
cover: where $f\circ h=u y_i^{N_i}$, it is defined by
$z^{N_i}=u^{-1}$. This is the cover appearing in
Proposition~\ref{prop:marked-filtration}.

\begin{theorem}[Multiplicative BBLN spectral sequence]
\label{thm:bbln-multiplicative}
Choose $C$ large enough for the resolution-stratum description at
all contact orders $m\le M$. For the fixed ideal
$\mathfrak a=h_*\mathcal O_Y(W)$, the spectral sequence
\eqref{eq:ideal-eone} has, in this range, the first page
\begin{equation}\label{eq:bbln-eone-mhs}
 E_1^{p,q}(m)=
 \bigoplus_{\substack{i\in I_m\\b_i k_i=-p}}
 H_c^{p+q+2(k_i\nu_i-m)}
       (\widetilde E_i^\circ;\Q)(k_i\nu_i-Nm).
\end{equation}
This is the rational BBLN spectral sequence in the $\AH$ grading,
including its mixed Hodge structures. For $m+\ell\le M$ the
filtered pairing of Theorem~\ref{thm:filtered-fusion} induces
the products on the abutment and all pages. On the first page
these are the maps of Proposition~\ref{prop:eone-specialization}
transported through the displayed identifications.
\end{theorem}

\begin{proof}
An arc lifting to $Y$ with center on $E_i^\circ$ and contact order
$m$ has order $k_i$ along $E_i$. Global generation gives
$\mathfrak a\mathcal O_Y=\mathcal O_Y(W)$, hence
$\ord_\gamma\mathfrak a=b_i k_i$.
Since $h$ is $M$-separating, these are all the lifted arcs of
orders $m\le M$. By the projective jet calculation in
Proposition~\ref{prop:marked-filtration} the closed stage of index
$p$ is $\{\ord_\gamma\mathfrak a\ge-p\}$, with the convention of
\cite[Lemma~2.3]{BBLN}. The filtration by complementary opens
is \eqref{eq:ideal-filtered-complex}, and the associated
stratum in column $p$ is $\{\ord\mathfrak a=-p\}$.

For the component indexed by $i$, denote its high-jet stratum by
$T_{m,i}$ and put $D_i=\dim T_{m,i}=N(L_m+1)-k_i\nu_i-1$.
The affine fibrations in Proposition~\ref{prop:marked-filtration}
give, with their algebraic traces,
\[
 H_c^a(T_{m,i};\Q)
   \simeq H_c^{a-2(D_i-d)}(\widetilde E_i^\circ;\Q)
                   (-(D_i-d)).
\]
This is an isomorphism of mixed Hodge structures; equivalently use
Poincar\'e duality on the smooth stratum and its ordinary-cohomology
identification with the cover. Substitute
$a=2md+2e_m+p+q$ and then apply the affine trace twist $(e_m)$.
The resulting degree is $p+q+2(k_i\nu_i-m)$ and the Tate twist is
$k_i\nu_i-Nm$, proving \eqref{eq:bbln-eone-mhs}.
The multiplication and its compatibility with later pages follow
from Theorem~\ref{thm:filtered-fusion} and
Proposition~\ref{prop:eone-specialization}.
\end{proof}

The fixed ideal gives the filtered algebra and spectral sequence
for every contact order. The single-divisor description
\eqref{eq:bbln-eone-mhs} is asserted only in the finite range
$m\le M$ for the chosen common separating resolution. A finite
resolution need not be separating for all contact orders.

\subsection{The unrestricted spectral sequence and its BV operator}

Use the same ideal $\mathfrak a$ and jet lengths $L_m$ as above. Put
\[
 \mathcal X_m=X_m^{L_m}=X_m\times\mathbb A^{e_m},\qquad
 \widetilde U_{m,v}
   =\{\gamma\in\mathcal X_m:\ord_\gamma\mathfrak a\le v\},
\]
and define
\begin{equation}\label{eq:unrestricted-filtered-complex}
 \widetilde{\mathcal C}_m=C_c^H(\mathcal X_m)[2md+2e_m+1](e_m),
 \qquad
 P^p\widetilde{\mathcal C}_m
 =C_c^H(\widetilde U_{m,-p})[2md+2e_m+1](e_m).
\end{equation}
The underlying cohomology is $\UAH_m^*(f)$ by affine trace.
Source reparametrization by a nonzero scalar preserves the order of
every generator of $\mathfrak a$. Hence the cover $p_m$, now applied
to $L_m$-jets, identifies the inverse image of
$\widetilde U_{m,v}$ with $\mathbb G_m\times U_{m,v}$.

\begin{theorem}[Multiplicative BV spectral sequence]
\label{thm:unrestricted-spectral}
The filtration \eqref{eq:unrestricted-filtered-complex} gives a
multiplicative spectral sequence of rational mixed Hodge structures
converging to $\UAH^*(f)$. For every page $r\ge1$,
\begin{equation}\label{eq:unrestricted-spectral}
 \widetilde E_r^{p,q}(m)
 \simeq E_r^{p,q}(m)^{T_m^*}
       \oplus\vartheta E_r^{p,q-1}(m)^{T_m^*}
 \quad\Longrightarrow\quad\UAH_m^{p+q}(f),
\end{equation}
where $\vartheta$ has total degree $1$, filtration degree $0$, and
Tate type $\Q(-1)$. Products are given by
\eqref{unres:product} applied to the invariant restricted page.
With $\vartheta$ written on the left, the differentials and BV
operators satisfy
\begin{equation}\label{eq:unrestricted-page-operators}
 d_r(\vartheta x)=-\vartheta d_r(x),\qquad
 \Delta(x)=0,\qquad\Delta(\vartheta x)=mx.
\end{equation}
Thus $d_r\Delta+\Delta d_r=0$, and every page is a BV algebra with
a differential compatible with its operations. The BV operator has
bidegree $(0,-1)$ and is a mixed Hodge morphism with target twist
$(-1)$. At the limit these are the product and the associated graded
of the geometric source-circle operator on $\UAH^*(f)$.

On the common $M$-separating resolution, set
$s_i=p+q+2(k_i\nu_i-m)$ and $t_i=k_i\nu_i-Nm$. Then, for $m\le M$,
\begin{equation}\label{eq:unrestricted-bbln-eone}
 \widetilde E_1^{p,q}(m)=
 \bigoplus_{\substack{i\in I_m\\b_i k_i=-p}}
 \left(
 H_c^{s_i}(E_i^\circ;\Q)(t_i)
 \oplus H_c^{s_i-1}(E_i^\circ;\Q)(t_i-1)
 \right).
\end{equation}
The second summand is the $\vartheta$-summand. The products in this
display are induced from restricted specialization and finite-cover
trace; no general diagonal cup-product formula is assumed.
\end{theorem}

\begin{proof}
\emph{Step 1: split the filtered angular factor.}
Finite \'etale descent, applied simultaneously to all the open stages,
gives an isomorphism of filtered mixed Hodge objects
\[
 \widetilde{\mathcal C}_m
 \simeq
 \bigl(C_c^H(\mathbb G_m)[1]\otimes\mathcal C_m\bigr)^{\mu_m}.
\]
The deck group acts on the first factor by multiplication and on the
second by source rotation. Apply the equivariant quasi-isomorphism
of Lemma~\ref{lem:angular-mixed-complex}. Since taking finite-group
invariants over $\Q$ is exact, the result is
\begin{equation}\label{eq:unrestricted-filtered-splitting}
 \widetilde{\mathcal C}_m
 \simeq \mathcal C_m^{T_m^*}
       \oplus\mathcal C_m^{T_m^*}(-1)[-1].
\end{equation}
Scale the second angular summand by $m$ as in
\eqref{unres:splitting}. This identifies the map on the abutment
with the canonical normalization used to define unrestricted fusion.
It also proves \eqref{eq:unrestricted-spectral}, including its Tate
types, because the angular construction commutes with every transition
map and associated graded complex. No formality assertion about
$\mathcal C_m$ is used.

\emph{Step 2: construct the page products and BV operator.}
The equivariance of the filtered pairing in
Theorem~\ref{thm:filtered-fusion} gives products on the invariant
diagrams, hence on $E_r(m)^{T_m^*}$. Tensor with the exterior
angular factor in
\eqref{eq:unrestricted-filtered-splitting} to obtain the products
in the statement. Equivalently, insert the finite-group projectors
in the filtered restricted pairing and transport it through that
display. On every page its associativity and graded commutativity
are those of the invariant restricted product.
The tensor differential is $d_r(\vartheta x)=-\vartheta d_r(x)$.
Contact order is preserved by each differential and is additive under
multiplication. Thus the same derivations $E$ and
$\partial_\vartheta$ as in Theorem~\ref{thm:unrestricted-bv}
prove the BV identity and give
\eqref{eq:unrestricted-page-operators}. In particular their composition
anticommutes with $d_r$. All constructions are mixed Hodge morphisms,
with the target twist for $\Delta$ already proved in
Theorem~\ref{thm:unrestricted-hodge}. Source rotation preserves the
open filtration, so its action on the abutment and on its associated
graded agrees with this finite-cover calculation.

\emph{Step 3: remove the cyclic angular covers.}
On the stratum with $m=k_iN_i$, a lifted arc has normal leading
coefficient $z$ of order $k_i$ along $E_i$. Source rotation multiplies
$z$ by
\[
 \exp(2\pi i k_i/m)=\exp(2\pi i/N_i).
\]
This generates the full deck group of
$\widetilde E_i^\circ\to E_i^\circ$. Finite-cover pullback and
normalized trace therefore give
\[
 H_c^*(\widetilde E_i^\circ;\Q)^{T_m^*}
      \simeq H_c^*(E_i^\circ;\Q).
\]
The affine traces in the proof of
Theorem~\ref{thm:bbln-multiplicative} are equivariant and preserve
complex orientation. Substitution in
\eqref{eq:bbln-eone-mhs} and then
\eqref{eq:unrestricted-spectral} proves
\eqref{eq:unrestricted-bbln-eone}.
\end{proof}

\subsection{Dependence on the ideal}

The underlying mixed Hodge algebras $\AH^*(f)$ and $\UAH^*(f)$,
and the BV operator on the latter, are independent of $h$ and $W$.
Their filtrations in this section depend on $\mathfrak a$. A different principalization of the same ideal does
not change it. More generally, ideals with the same integral
closure have the same order on every arc and hence the same
filtered mixed Hodge complexes. To see the equality of orders,
apply the arc homomorphism to an integral equation: in the discrete
valuation ring $\C[[t]]$, an element integral over an ideal cannot
have smaller order than that ideal.

Changing $W$ can change the filtration. For example, replacing
$W$ by $rW$ multiplies its arc-order function by $r$, and therefore
rescales the indices. If $\mathfrak a^r\subset\mathfrak b$, then
$\ord\mathfrak b\le r\ord\mathfrak a$ on every arc, giving natural
comparisons $P_v^{\mathfrak a}\subset P_{rv}^{\mathfrak b}$.
Ideals with the same radical have such comparisons in both
directions after rescaling. These compare filtrations on the same
underlying algebra; they do not give canonical identifications
of their indexed spectral-sequence pages.

Analytic coordinate changes act naturally when the ideal is
transported with $f$. Indeed, transport the generators along the
family $h_v$ of Section~\ref{fus:section}. Their finite Taylor
coefficients vary continuously, so the limiting-order argument
of Lemma~\ref{lem:ideal-winding} applies uniformly on the coordinate
prism. This proves naturality on the first page and on the
abutment. For the filtered morphism itself, the relevant finite
jets of $h_v$ and its inverse are polynomial in $v$, including
at zero. Transport to fixed input and output stages and form
the closures over $\mathbb A^1_v\times\mathbb A^1_q$.
The support estimates apply at every limiting finite $v$.
The proof of Lemma~\ref{lem:dr-specialization} relative to
$\mathbb A^1_v$ gives a morphism between constant diagrams on
that line. Its restrictions at $0$ and $1$ agree by the projection
formula and contractibility of the line. To compute either restriction,
intersect the sliced family with the closure formed in that slice.
As in the length comparison, this intersection is closed in the
sliced family and open in the independently formed family after
deletion of their bad closures. The retained central input lies
in both by the support estimate, and both comparisons are identities
off $q=0$. Hence the two restrictions compute the desired pairings.
At $v=0$ the coordinate change is linear and commutes with principal
parts. The same naturality holds for the unrestricted filtration
by \eqref{eq:unrestricted-filtered-splitting}.

\subsection{Angular support and the normal multiplicity}
\label{subsec:first-page-normal}

We keep the common $M$-separating resolution and its polarization.
Write $T_i=\widetilde E_i^\circ$. If $m=kN_i$, let $T_{m,i}$ be
the corresponding stratum in $\mathcal R_m$. The rank of the affine
factor in the trace identification used in
\eqref{eq:bbln-eone-mhs}, is
\[
 e_{m,i}=NL_m-k\nu_i.
\]
Thus a class $\alpha\in H_c^s(T_i;\Q)$ labels a first-page class
of total degree $s+2m-2k\nu_i$ and filtration index $-kb_i$.
We denote this labelled class by $\alpha[i,k]$; this notation
does not choose a lift to $\AH^*(f)$.

\begin{proposition}[Angular support]\label{prop:first-page-angular-support}
Suppose $m+\ell\le M$. The first-page product between the
$i$-summand at order $m$ and the $j$-summand at order $\ell$ is
zero if $i\ne j$. For $i=j$, write $m=kN_i$ and $\ell=rN_i$.
The special-fiber correspondence defining this product is supported
over the diagonal $\Delta_{T_i}\subset T_i\times T_i$, and the
limiting outgoing angular point is the same point of $T_i$.
\end{proposition}

\begin{proof}
Consider a sequence in the punctured part of $\mathcal T_{v,w}$
of Proposition~\ref{prop:eone-specialization} limiting at $q=0$
to the two indicated strata, with $v=kb_i$ and $w$ the ideal
order of the second stratum.
Choose regular generators $g_1,\ldots,g_s$ of $\mathfrak a$
giving the projective embedding in the proof of
Proposition~\ref{prop:marked-filtration}. Take a constant linear
combination $g$ attaining the ideal order on both limiting
inputs. On the exterior of sufficiently large rescaled discs,
$Y_q$ stays in a small neighborhood of $0$ by the maximum principle,
so all generators are regular there. The winding argument in
Lemma~\ref{lem:ideal-winding} counts exactly
$v+w$ zeros of $g(Y_q)$, with multiplicities, in the exterior of
the two input discs, including infinity. The output has ideal
order $v+w$, so its order for $g$ is at least $v+w$. Consequently
all these zeros are at infinity, and their total order is $v+w$.
Each quotient $g_s(Y_q)/g(Y_q)$ is therefore holomorphic on this
exterior, including infinity. Its boundary values are uniformly
bounded, so the maximum principle bounds it on the whole exterior.
The same zero count for $f(Y_q)$ excludes zeros at finite points
of this exterior. Hence the lift through $h$ is defined there;
at infinity it extends by the valuative criterion of properness.

Here is the elementary consequence of these bounds that we use.
For a bounded holomorphic function on the exterior of two disjoint
discs, Cauchy's formula writes it as its value at infinity plus
two boundary integrals. Each integral tends to zero away from its
own disc when the ratio of that disc's radius to the distance
between the discs tends to zero. In the rescaled coordinate at
either disc, the other integral tends to zero; the remaining
integral tends to a function vanishing at infinity in that
rescaled coordinate. Thus the constant terms at infinity of the
two rescaled limits equal the limiting value at the original
infinity. Applying this observation to the quotients above shows
that the two lifted input centers and the limit of the lifted
output centers have the same projective coordinates $[g_s]$.
Indeed all quotients are bounded and the argument identifies every
subsequential limit. The closed immersion
\[
 Y\longrightarrow X\times\mathbb P^{s-1},\qquad
 P\longmapsto\bigl(h(P),[g_1(P):\cdots:g_s(P)]\bigr)
\]
therefore identifies the three limiting centers, since each lies
over $0\in X$. The two input centers lie on $E_i^\circ$ and
$E_j^\circ$, so $i=j$. If a different output label occurred along
a subsequence, the common limit would lie in its closed divisor,
contrary to membership in $E_i^\circ$. Hence eventually the output
has label $i$, and its contact with $E_i$ is $k+r$.

It remains to compare the angular coordinates, rather than merely
their images in $E_i^\circ$. Near the common center choose a normal
coordinate $z$ with $f\circ h=u z^{N_i}$, where $u$ is a unit.
Take the centers to be $0,L$, with $L=q^{-K}$, and use the
algebraic roots from \eqref{eq:dr-algebraic-parameters}. These choices
also cover limits along complex values of $q$. Since $m=kN_i$ and
$\ell=rN_i$, they obey
the exact identities
\[
 \epsilon_1^k(-L)^r=1,\qquad \epsilon_2^rL^k=1.
\]
Enlarge the two rescaled discs so that the limiting boundary
values of $Y_q$ and the projective ratios are as close as desired
to their values at the common center. For small $|q|$ the maximum
principle gives the same control on the entire exterior. Thus
the lift there lies in this coordinate neighborhood. The function
\[
 H_q(T)=T^k(T-L)^r z\bigl(h^{-1}(Y_q(T))\bigr)
\]
is holomorphic on this exterior, including infinity. Its rescaled
boundary limits are $s^k z(\widetilde\gamma_1(1/s))$ and
$s^r z(\widetilde\gamma_2(1/s))$, respectively, where
$\widetilde\gamma_a$ is the lifted limiting input arc. These
functions have constant terms equal to the two angular coordinates.
The value of $H_q$ at infinity is the outgoing angular coordinate.
The same Cauchy argument identifies its limit with both input
angular coordinates. In particular there is no root-of-unity
averaging in this assertion.
\end{proof}

The support statement specifies where the first-page operation can
be nonzero. It does not determine the multiplicity with which the
family approaches that support. We separate the corresponding
formula from the specialization formula already proved.

\begin{conjecture}[First-page cup product]\label{conj:first-page-cup}
For the common separating resolution above, the first-page products
with total contact order at most $M$ satisfy
\begin{equation}\label{eq:first-page-cup}
 \alpha[i,k]\cdot_1\beta[j,r]
 =
 \begin{cases}
  (\alpha\smile\beta)[i,k+r],&i=j,\\
  0,&i\ne j.
 \end{cases}
\end{equation}
Here $\alpha\in H_c^s(T_i;\Q)$ and
$\beta\in H_c^t(T_j;\Q)$, and $\smile$ is compactly supported
cup product. The traces and root conventions are those fixed above.
The Tate twists in \eqref{eq:bbln-eone-mhs} are additive in the
same-divisor case, so this formula is compatible with mixed Hodge
structures as well as the contact and cohomological gradings.
\end{conjecture}

We give a sufficient normal comparison criterion and its de Rham
calculation. This makes the multiplicity required by
\eqref{eq:first-page-cup} explicit. An affine-space bundle of rank
$a$ below means a morphism locally trivial with fiber $\mathbb A^a$;
its trace uses the complex orientation.

\begin{proposition}[Normal comparison criterion]
\label{prop:first-page-normal-criterion}
Fix $i,k,r$, and put $m=kN_i$, $\ell=rN_i$, and $n=m+\ell$.
Suppose the following conditions hold for the actual family
$\mathcal T_{kb_i,rb_i}$ in
Proposition~\ref{prop:eone-specialization}, restricted to these
divisor summands.
Special fibers and their identifications below carry their reduced
structures; the maps retain the specialization data of the families.
\begin{enumerate}
\item The angular maps $p_m:T_{m,i}\to T_i$,
$p_\ell:T_{\ell,i}\to T_i$, and $p_n:T_{n,i}\to T_i$
are affine-space bundles of ranks $e_{m,i},e_{\ell,i},e_{n,i}$,
and its special fiber is exactly
\[
 C=T_{m,i}\times_{T_i}T_{\ell,i}.
\]
\item There is a finite morphism
$\nu:\widehat{\mathcal T}\to\mathcal T_{kb_i,rb_i}$
which is an isomorphism over $q\ne0$, and an affine-space bundle
\[
 \widehat p:\widehat{\mathcal T}\longrightarrow
                   T_i\times\mathbb A^1_q
\]
of rank $a=e_{n,i}=e_{m,i}+e_{\ell,i}$.
Over $q\ne0$, this bundle map is the specified outgoing angular
map. The map $\nu_0:\widehat{\mathcal T}_0\to C$ is over $T_i$.
\item On each connected component of $T_i$, the finite map
$\nu_0$ has degree $\mu$, counted on its affine fibers. Equivalently,
a regular value in one such fiber has $\mu$ inverse images,
counted with their complex local degrees.
\end{enumerate}
Then the first-page operation on that component is
\begin{equation}\label{eq:first-page-normal-degree}
 \alpha[i,k]\cdot_1\beta[i,r]
       =\mu(\alpha\smile\beta)[i,k+r].
\end{equation}
In particular, it is cup product if the special normal map has
degree one. It suffices to verify that a fiber value has exactly
one inverse image and that the complex Jacobian of $\nu_0$ in
the affine-fiber directions is invertible there.
\end{proposition}

\begin{proof}
We use compactly supported de Rham complexes and their complex
oriented affine traces. Restriction of the exterior product to
$C$ followed by the two input affine traces is
$\Delta_{T_i}^*(\alpha\boxtimes\beta)=\alpha\smile\beta$.
Since $\nu$ is proper and an isomorphism on the punctured family,
functoriality of compact-support specialization gives
\[
 \sigma_{\mathcal T}
       =\sigma_{\widehat{\mathcal T}}\circ\nu_0^*.
\]
The trace for $\widehat p$ commutes with specialization; this can
be checked in a local trivialization by integration of a compactly
supported vertical $2a$-form. The normalized vertical Thom form
has integral $1$ on every fiber. Hence specialization for this
affine-space bundle induces the identity after trace.

For a finite map of complex affine fibers of degree $\mu$, the
change-of-variables formula gives
\[
 \int_{\widehat{\mathcal T}_{0,P}}\nu_0^*\eta
       =\mu\int_{C_P}\eta\qquad(P\in T_i)
\]
for every compactly supported top-degree form $\eta$ on the fiber.
The branch locus has measure zero, and all regular local sheets
preserve the complex orientation. These identities are compatible
with restriction on the angular base and with the de Rham
differential. Applying them to the specialization formula
\eqref{eq:eone-specialization} proves
\eqref{eq:first-page-normal-degree}.
Period comparison gives the same equality over $\Q$.

For completeness, the local degree has a residue expression.
Choose holomorphic coordinates $z_1,\ldots,z_a$ on a source
fiber and $y_1,\ldots,y_a$ on a target fiber. Write the finite map
as $y_j=G_j(z)$. At an isolated inverse image $z=0$ of $y=0$,
its local contribution is
\begin{equation}\label{eq:first-page-normal-residue}
 \frac{1}{(2\pi\mathrm i)^a}
 \int_{\{|G_1|=\delta_1,\ldots,|G_a|=\delta_a\}}
 \frac{\det(\partial G_i/\partial z_j)\,
                dz_1\wedge\cdots\wedge dz_a}
      {G_1\cdots G_a}.
\end{equation}
The integration cycle is oriented by
$d\arg G_1\wedge\cdots\wedge d\arg G_a>0$. Choose a small target
torus disjoint from the branch locus in a local finite representative.
For instance, take a nonzero analytic equation vanishing on that locus
and positive integral weights $w_j$ giving a unique monomial of
least weight. Such weights exist by separating the finitely many
coordinatewise minimal exponents of its support. For small $\epsilon$
this monomial dominates on the torus of radii
$\delta_j=\epsilon^{w_j}$. The numerator is the pullback of
$dy_1\wedge\cdots\wedge dy_a$, so the integral on the inverse
image of the torus counts the local sheets.
Summing these local contributions gives $\mu$. If the Jacobian
is invertible at the unique inverse image, the holomorphic inverse
function theorem changes coordinates from $z$ to $G$, and
\eqref{eq:first-page-normal-residue} is the product of $a$
one-variable residues, each equal to $1$. For $a=0$, the same
statement means that a single point has degree $1$.
\end{proof}

The criterion concerns the entire one-parameter family and the
finite map on its special fiber. Separate affine-bundle descriptions
of the three resolution strata do not supply these data. Likewise,
the diagonal support in
Proposition~\ref{prop:first-page-angular-support} does not imply
that the residue \eqref{eq:first-page-normal-residue} is $1$.
For a general exceptional divisor, the required normal comparison
is the remaining assertion in Conjecture~\ref{conj:first-page-cup}.

\begin{corollary}[The first exceptional divisor]
\label{cor:first-exceptional-cup}
Let $e=\operatorname{mult}_0(f)$, let $f_e$ be its initial
homogeneous form, and put $F_e=\{f_e=1\}\subset\C^N$.
Suppose the common separating resolution factors through the
blowup of $0$ and is unchanged over
$\mathbb P^{N-1}\setminus\{f_e=0\}$ in its first exceptional
divisor. For the summands corresponding to the strict transform
of that divisor, formula \eqref{eq:first-page-cup} holds in every
cohomological degree. Their angular cover is $F_e$, their
resolution data are $N_i=e$ and $\nu_i=N$, and the formula is
valid for arbitrary higher-order terms of $f$.
\end{corollary}

\begin{proof}
The relevant strata are
\[
 Z_k^{L_{ek}}=\{\gamma\in R_{ek}^{L_{ek}}:
                         \ord_t\gamma\ge k\}
       =F_e\times\mathbb A^{N(L_{ek}-k)}.
\]
The contact equation is exactly $f_e(\gamma_k)=1$. Euler's
identity makes $F_e$ smooth; no smoothness assumption on the
projective tangent cone is needed.

We apply the linear calculation in the proof of
Proposition~\ref{prop:deep-cup} directly to the relative pairs
representing classes on these strata. Here are the features of
that calculation which determine the multiplicity. Put
$m=ek$, $\ell=er$, $n=m+\ell$, and $c=L^{-n}$. In the coordinate
$z=T/L$ the outgoing rational function is
\[
 Y_c(z)=\gamma(a_c/z)+\delta(b_c/(z-1)),\qquad
 a_c=e^{-\pi\mathrm i r/k}c^{1/(ek)},\quad
 b_c=c^{1/(er)}.
\]
Let $M_j(c)$ be its coefficient of $z^{-j}$. The preimage of
$Z_{k+r}^{L_n}$ is defined by
\[
 M_1(c)=\cdots=M_{k+r-1}(c)=0,\qquad
 f_e\bigl(c^{-1/e}M_{k+r}(c)\bigr)=1.
\]
The complex linear subspace in the first equations tends to
\[
 \gamma_1=\cdots=\gamma_{k-1}=0,\qquad
 \delta_1=\cdots=\delta_{r-1}=0,\qquad
 \gamma_k=\delta_r,
\]
and the rescaled last coefficient tends to $\gamma_k$.
To see both statements, use the rational functions
$P(z)/(z^k(z-1)^r)$ with $\deg P<k+r$.
Killing the first $k+r-1$ coefficients at infinity leaves exactly
the functions with constant numerator $A$. Their leading pole
coefficients are $(-1)^r A$ and $A$, and the coefficient at
infinity in degree $k+r$ is $A$. In particular the first $k+r$
coefficients at infinity are linear coordinates on this space
of principal parts before imposing the vanishing conditions.
After multiplying $Y_c$ by $c^{-1/e}$ the higher principal parts
tend to zero uniformly on fixed boundary circles for bounded
input coefficients. Keep those higher input coefficients free.
Prescribe the first $k+r$ coefficients at infinity of the rescaled
function to be $(0,\ldots,0,A)$ and solve for the lower principal
parts in these fixed linear coordinates. The two leading
coefficients in the principal parts are now
$(-1)^r\gamma_k$ and $\delta_r$, while the coefficients with
indices $j<k$ on the first side are nonzero constants times
$c^{(j/k-1)/e}\gamma_j$, and likewise on the other side.
Consequently $\gamma_k,\delta_r$ tend to $A$ and all earlier
coefficients tend to zero.

With the tails and $A$ as parameters, these linear embeddings
converge to the diagonal-model inclusion. Extend them to linear
automorphisms $B_c$ tending to the identity by fixing a complementary
subspace. On imposing $f_e(A)=1$ they identify
\[
 W=F_e\times\mathbb A^{N(L_m-k)}
               \times\mathbb A^{N(L_\ell-r)}
\]
with the preimage of $Z_{k+r}^{L_n}$. The inclusion
$W\hookrightarrow Z_k^{L_m}\times Z_r^{L_\ell}$ is the diagonal
on $F_e$. The outgoing map on $W$ fixes $A$ and is an affine
isomorphism on the tails by uniqueness of the full two-pole
principal parts. The changes of transverse coordinates are
complex linear isomorphisms, giving normal degree one.

A relative cycle representing an arbitrary class on
$Z_k^{L_m}\times Z_r^{L_\ell}$ has compact boundary disjoint
from $W$. Its compact Thom representatives may be chosen inside
the input open ambient spaces for ideal bounds $kb_i,rb_i$:
the compact angular cycles lie on the exact-order strata, so sufficiently
small normal neighborhoods avoid the closed sets of larger ideal order.
Thus these are representatives for the associated-graded pairing.
The isotopy $B_c\to\mathrm{id}$ keeps their boundaries
disjoint for sufficiently small $c$. The relative Thom and
specialization calculation therefore applies to every stratum
class, whether or not it lifts to the abutment of the spectral
sequence. After the affine traces it is precisely
$\Delta_{F_e}^*(\alpha\boxtimes\beta)=\alpha\smile\beta$.
This proves the assertion in every cohomological degree.
\end{proof}

\section{Degeneration of the resolution spectral sequence}
\label{sec:degeneration}

We give sufficient conditions for the restricted spectral sequence
of Theorem~\ref{thm:bbln-multiplicative} and the unrestricted BV spectral
sequence of Theorem~\ref{thm:unrestricted-spectral} to degenerate.
The latter requires only degeneration of the invariant restricted
sequence. For products in a common separating range, degeneration
identifies the first page with the associated graded algebra.
Terms of lower ideal order in the fusion product can remain
undetermined.

Fix a contact order \(m\) and the separating resolution and relatively
ample divisor of that theorem. Retain \(d=N-1\), and put
\[
 \begin{split}
 I_m&=\{i:E_i\subset h^{-1}(0),\ N_i\mid m\},\\
 k_{m,i}&=m/N_i,\qquad a_{m,i}=k_{m,i}(\nu_i-N_i),
 \qquad p_{m,i}=-k_{m,i}b_i.
 \end{split}
\]
Here \(-\sum_i b_iE_i\) is the chosen relatively ample divisor,
and \(T_i\to E_i^\circ\) is the angular cyclic cover; it is smooth
of complex dimension \(d\). We normalize mixed Hodge structures by
\[
 \widehat E_r^{p,q}(m)=E_r^{p,q}(m)(md),\qquad
 \widehat{\AH}_m^j(f)=\AH_m^j(f)(md).
\]
The normalized first page is
\begin{equation}\label{deg:eq:normalized-first-page}
 \widehat E_1^{p,j-p}(m)=
 \bigoplus_{\substack{i\in I_m\\p_{m,i}=p}}
 H_c^{j+2a_{m,i}}(T_i;\Q)(a_{m,i}).
\end{equation}
All differentials are morphisms of mixed Hodge structures, and
\(d_r\) increases total cohomological degree by \(1\) and the
filtration index by \(r\). The Tate normalization is compatible
with multiplication because contact orders add. For multiplicative
statements fix one ideal as in
Theorem~\ref{thm:filtered-fusion} and write
\[
 \widehat{\AH}^{*}(f)
   =\Q\oplus\bigoplus_{m\ge1}\bigoplus_{j\in\Z}
                  \widehat{\AH}_m^j(f)
\]
for the resulting filtered algebra in graded mixed Hodge structures.
We use \eqref{deg:eq:normalized-first-page} simultaneously only
in the separating range of this ideal.

\subsection{Weight and parity criteria}

For a rational mixed Hodge structure \(V\), let
\[
 \operatorname{wt}(V)=
 \{u\in\Z:\operatorname{Gr}_u^W V\ne0\},
\]
where \(W\) denotes its weight filtration. We put
\(\operatorname{wt}(0)=\varnothing\). Recall that a Tate twist
\((a)\) subtracts \(2a\) from every weight. Define finite sets
\begin{equation}\label{deg:eq:weight-sets}
 \mathcal W_m(p,j)=
 \bigcup_{\substack{i\in I_m\\p_{m,i}=p}}
 \bigl(\operatorname{wt}H_c^{j+2a_{m,i}}(T_i;\Q)
                                      -2a_{m,i}\bigr).
\end{equation}
These are exactly the weights of
\(\widehat E_1^{p,j-p}(m)\).

\begin{proposition}[Disjoint-weight criteria]
\label{deg:prop:weights}
Fix \(m\ge1\) and the resolution and relatively ample divisor
used in the resolution spectral sequence.
\begin{enumerate}
\item If
\begin{equation}\label{deg:eq:all-weight-criterion}
 \mathcal W_m(p,j)\cap\mathcal W_m(p',j+1)
       =\varnothing
 \qquad(p<p',\ j\in\Z),
\end{equation}
then the spectral sequence degenerates at \(E_1\).
\item If, for every \(p<p'\),
\begin{equation}\label{deg:eq:zero-weight-criterion}
 \begin{split}
 \mathcal W_m(p,-1)\cap\mathcal W_m(p',0)&=\varnothing,\\
 \mathcal W_m(p,0)\cap\mathcal W_m(p',1)&=\varnothing,
 \end{split}
\end{equation}
then every differential entering or leaving total degree zero
vanishes. Consequently
\[
 \operatorname{gr}\widehat{\AH}_m^0(f)
 \cong
 \bigoplus_{i\in I_m}
 H_c^{2a_{m,i}}(T_i;\Q)(a_{m,i})
\]
as mixed Hodge structures, with the summand indexed by \(i\)
placed in filtration degree \(p_{m,i}\).
\end{enumerate}
\end{proposition}

\begin{proof}
Every later-page term is a subquotient, in the category of mixed
Hodge structures, of the first-page term in the same bidegree.
Its weights are therefore contained in the corresponding set
\(\mathcal W_m(p,j)\). A morphism of mixed Hodge structures
between objects with disjoint weight sets is zero: strictness
for the weight filtration reduces this assertion to its maps on
\(\operatorname{Gr}_u^W\), all of which vanish.

A differential from total degree \(j\) in column \(p\) has
target in total degree \(j+1\) and column \(p+r>p\).
Condition~\eqref{deg:eq:all-weight-criterion} therefore kills
every differential. The two conditions in
\eqref{deg:eq:zero-weight-criterion} kill precisely the possible
incoming and outgoing differentials at total degree zero.
Finite convergence and \eqref{deg:eq:normalized-first-page}
give the asserted associated graded object.
\end{proof}

Fix a common $M$-separating resolution and ideal. If
\eqref{deg:eq:all-weight-criterion} holds for each $m\le M$,
Theorem~\ref{thm:bbln-multiplicative} gives
\[
 \bigoplus_{1\le m\le M}\operatorname{gr}_P\widehat{\AH}_m^{*}(f)
 \cong\bigoplus_{1\le m\le M}\bigoplus_{p,q}\widehat E_1^{p,q}(m)
\]
compatibly with all products for $m+\ell\le M$ and with the scalar
action. The summand $\widehat E_1^{p,q}(m)$ has cohomological
degree $p+q$ and filtration degree $p$. Under
\eqref{deg:eq:zero-weight-criterion} for each such $m$, the same
conclusion holds in degree zero, with the sum over $q=-p$.
For products in all orders use one ideal throughout and apply
the tests to the weights of the actual exact-order groups
\eqref{eq:ideal-eone} twisted by $(md)$. The proof by strictness
applies verbatim to those groups.

\begin{corollary}[A weight-zero criterion]
\label{deg:cor:weight-zero}
Suppose that, for every column \(p\),
\[
 \widehat E_1^{p,-p}(m)\text{ is pure of weight }0,
 \qquad
 \operatorname{Gr}_0^W\widehat E_1^{p,1-p}(m)=0.
\]
Then the resolution spectral sequence degenerates in total
degree zero.
\end{corollary}

\begin{proof}
For an algebraic variety, the weights of \(H_c^s\) are at most
\(s\), by localization for a compactification and the proper
weight bound \cite[8.2.4(iii)]{Del}.
Formula~\eqref{deg:eq:normalized-first-page} therefore
shows that the weights in total degree \(j\) are at most
\(j\). In particular, every possible source of a differential
entering degree zero has weights at most \(-1\), whereas its
target is pure of weight zero. A differential leaving degree
zero also vanishes, because its target has no weight-zero
graded piece. Apply Proposition~\ref{deg:prop:weights}(ii).
\end{proof}

\begin{corollary}[Pure first pages and parity]
\label{deg:cor:purity-parity}
Each of the following conditions is sufficient for
the resolution spectral sequence to degenerate at \(E_1\).
\begin{enumerate}
\item There are rational numbers \(\lambda\ne0\) and \(\kappa\)
such that every nonzero
\(\widehat E_1^{p,j-p}(m)\) is pure of weight
\(\lambda j+\kappa\), independently of \(p\).
\item The ordinary cohomology \(H^s(T_i;\Q)\) is pure of
weight \(s\) for every \(i\in I_m\) and every \(s\).
\item For one \(\epsilon\in\{0,1\}\), every nonzero
\(H_c^s(T_i;\Q)\), with \(i\in I_m\), has
\(s\equiv\epsilon\pmod2\).
\end{enumerate}
\end{corollary}

\begin{proof}
In (i), adjacent total degrees have distinct weights, so
Proposition~\ref{deg:prop:weights}(i) applies. In (ii),
Poincar\'e duality gives
\[
 H_c^s(T_i;\Q)\cong H^{2d-s}(T_i;\Q)^\vee(-d),
\]
which is pure of weight \(s\). Thus
\(H_c^{j+2a_{m,i}}(T_i)(a_{m,i})\) is pure of weight
\(j\), and (i) applies with \(\lambda=1\), \(\kappa=0\).
In (iii), the even shift \(2a_{m,i}\) makes the first page
concentrated in total degrees congruent to \(\epsilon\).
Every differential changes that parity and hence is zero.
\end{proof}

In particular, (iii) applies with \(\epsilon=0\) if every
\(T_i\), \(i\in I_m\), admits a finite filtration by closed
subvarieties whose successive differences are affine spaces:
the localization sequences for that filtration show inductively
that its compactly supported odd cohomology vanishes.

\begin{proposition}[Maximal purity and possible differentials]
\label{deg:prop:maximal-purity}
Suppose that, for every \(i\in I_m\) and every integer \(s\),
\begin{equation}\label{deg:eq:maximal-purity}
 H^s(T_i;\Q)\text{ is pure of weight }2s.
\end{equation}
If \(d_r:\widehat E_r^{p,j-p}(m)\to
\widehat E_r^{p+r,j+1-p-r}(m)\) is nonzero, then there are
\(i,i'\in I_m\) such that
\begin{equation}\label{deg:eq:drop-one}
 p_{m,i}=p,\qquad p_{m,i'}=p+r,\qquad
                       a_{m,i'}=a_{m,i}-1.
\end{equation}
Consequently the spectral sequence degenerates at \(E_1\)
if no such ordered pair exists. This holds, in particular, if
the integers \(a_{m,i}\) are constant, or if they all belong
to one residue class modulo an integer \(g\ge2\).
\end{proposition}

\begin{proof}
Poincar\'e duality turns \eqref{deg:eq:maximal-purity} into
purity of \(H_c^s(T_i)\) of weight \(2s-2d\). Thus the
normalized summand indexed by \(i\), in total degree \(j\),
is pure of weight
\[
                  2j+2a_{m,i}-2d.
\]
The weights of a later page are a subset of its first-page
weights. A nonzero differential must therefore preserve a
weight appearing on both sides, which requires
\[
 2j+2a_{m,i}-2d=2(j+1)+2a_{m,i'}-2d.
\]
This is exactly the last equality in
\eqref{deg:eq:drop-one}. A constant set of integers, or a
single residue class modulo \(g\ge2\), contains no two
integers differing by \(1\).
\end{proof}

\begin{corollary}[Proportional numerical data]
\label{deg:cor:proportional}
Assume \eqref{deg:eq:maximal-purity}. If a rational number
\(c\) satisfies \(\nu_i=cN_i\) for every \(i\in I_m\), then
the resolution spectral sequence degenerates at \(E_1\).
\end{corollary}

\begin{proof}
All the integers \(a_{m,i}\) equal \(m(c-1)\), so
Proposition~\ref{deg:prop:maximal-purity} applies.
\end{proof}

Finite disjoint unions of algebraic tori \((\C^\times)^d\)
satisfy \eqref{deg:eq:maximal-purity}; see
Example~\ref{ex:deg-toric} for a numerical application.
Numerical proportionality alone makes
the strata at fixed \(m\) equidimensional, but the proof above
also uses purity. Neither numerical proportionality nor purity
is required in the geometric cases below.

\subsection{Degeneration after angular descent}

\begin{corollary}[Unrestricted degeneration]
\label{deg:cor:unrestricted}
For a fixed contact order $m$, the unrestricted spectral sequence
of Theorem~\ref{thm:unrestricted-spectral} degenerates at $E_r$ if and
only if the invariant restricted spectral sequence
$E_s(m)^{T_m^*}$ degenerates at $E_r$. In particular, degeneration of
the entire restricted sequence implies unrestricted degeneration.

On a common separating resolution, each full-degree criterion of
this section also gives an unrestricted degeneration criterion with
$E_i^\circ$ in place of the angular cover $T_i$. In particular, it
suffices that $H^s(E_i^\circ;\Q)$ be pure of weight $s$ for every
contributing $i,s$. It also suffices that these groups be pure of
weight $2s$ and that no possible source and target shifts satisfy
$a_{m,i'}=a_{m,i}-1$; numerical proportionality $\nu_i=cN_i$ is
one sufficient condition for the latter requirement.
\end{corollary}

\begin{proof}
Formula~\eqref{eq:unrestricted-spectral} expresses every unrestricted
differential as a direct sum of an invariant restricted differential
and its negative on the $\vartheta$-summand. Thus all such
differentials vanish precisely when the invariant restricted ones do.
For the second assertion, apply the weight and parity arguments
above to $E_s(m)^{T_m^*}$. Its first page is the right hand side of
\eqref{deg:eq:normalized-first-page} with $E_i^\circ$ replacing $T_i$,
by Step~3 of Theorem~\ref{thm:unrestricted-spectral}. The proofs use
only this first page and strictness of mixed Hodge morphisms, so they
apply without change. One then uses the first assertion to recover
the unrestricted sequence.
\end{proof}

At each order with degeneration the resulting identification with
the associated graded respects the BV operator. It respects a
product whenever the two input orders and their sum use the same
ideal and all three sequences degenerate on the page in question.
The criteria are applied to the invariant restricted sequence,
not to a claim that the two angular summands together have one
pure weight in each total degree. Indeed, $\vartheta$ increases
cohomological degree by $1$ and weight by $2$.

The degree-zero criteria require a separate distinction. Formula
\eqref{eq:unrestricted-mhs} gives
\[
 \UAH_m^0(f)=C_m^0\oplus C_m^{-1}(-1).
\]
Thus degeneration in unrestricted degree zero requires the relevant
incoming and outgoing differentials to vanish in invariant restricted
degrees $-1$ and $0$. A criterion controlling only restricted degree
zero, such as Corollary~\ref{deg:cor:weight-zero}, does not by itself
control the additional summand. The later stabilization and
finite-generation results for $\AH^0(f)$ retain that restricted scope.

\subsection{Geometric cases of degeneration}

The following results concern the resolution filtrations
specified in their statements. They give additional cases which
need not satisfy Corollaries~\ref{deg:cor:purity-parity}
and~\ref{deg:cor:proportional}. Their filtrations are preserved by
source rotation, so Corollary~\ref{deg:cor:unrestricted} gives the
corresponding unrestricted BV degeneration statements.

\begin{proposition}[Essential central multi-arrangements]
\label{deg:prop:arrangements}
Let
\[
 f=\prod_{\alpha=1}^r\ell_\alpha^{s_\alpha}
       \in\C[x_1,\ldots,x_N],\qquad s_\alpha\ge1,
\]
where the \(\ell_\alpha\) are pairwise nonproportional nonzero
linear forms and \(\bigcap_\alpha\ker\ell_\alpha=\{0\}\).
Take the canonical arrangement resolution, obtained by blowing
up the proper transforms of its intersection subspaces of
codimension at least two in increasing order of dimension.
Refine it to an \(m\)-separating resolution by blowing up
intersections of boundary components. Then the centered
resolution spectral sequence
degenerates at \(E_1\), for every \(m\ge1\).
\end{proposition}

\begin{proof}
For the global restricted contact locus, the resolution pieces
are open and closed for the canonical resolution and the
specified refinements; this is
\cite[Propositions~7.2 and~7.4]{BT}.
They are indexed by the orders
\(v_\alpha=\operatorname{ord}_t\ell_\alpha(\gamma)\), with
\(\sum_\alpha s_\alpha v_\alpha=m\).
Since the arrangement is essential and central, the condition
\(\gamma(0)=0\) is equivalent to \(v_\alpha\ge1\) for every
\(\alpha\). Restricting to centered jets therefore selects a
union of these open and closed pieces. Localization for such
a decomposition is a direct-sum decomposition of complexes,
so all its spectral-sequence differentials vanish.
\end{proof}

The polynomial construction of $R_m$ and the resolution spectral
sequence apply here even for a non-isolated critical locus.
Restricting a clopen partition to centered jets always preserves
clopenness. Without essentiality, however, resolving the center
may require additional subdivisions of those pieces. In
Example~\ref{ex:deg-nonessential} the blowup of the origin is
additional to the canonical arrangement resolution, and the
resulting centered filtration has a nonzero differential.

\begin{proposition}[Semihomogeneous singularities]
\label{deg:prop:semihomogeneous}
Let \(N\ge3\), and write
\[
 f=h+g,\qquad h\text{ homogeneous of degree }e\ge2,
 \qquad\operatorname{ord}_0g>e.
\]
Assume that \(h\) has an isolated critical point at the origin,
or equivalently that \(\{h=0\}\subset\mathbb P^{N-1}\) is
smooth. The filtration of \(R_m\) by the closed subsets
\(\{\operatorname{ord}_t\gamma\ge a\}\cap R_m\) degenerates
at \(E_1\), for every \(m\ge1\).
It is equivalent, after relabeling columns, to the BBLN
resolution filtration for the resolution and relatively ample
divisor constructed in \cite[Section~2.2 and Lemma~2.10]{DLH}.
In particular, the same assertion holds for the cone \(f=h\)
over any smooth projective hypersurface of degree \(e\ge2\).
\end{proposition}

\begin{proof}
The identification of filtrations is
\cite[Proposition~3.2]{DLH}, and their degeneration is
\cite[Theorem~3.6]{DLH}. The latter theorem has no additional
restriction on $e$ relative to $N$. The vanishing in that proof
uses the pullback of $N_{Z/\mathbb P^{N-1}}=\mathcal O_Z(e)$
to the punctured cone over $Z=\{h=0\}\subset\mathbb P^{N-1}$.
There $\mathcal O_Z(-1)$ has its tautological nowhere-zero section,
so the pulled-back normal bundle has zero Euler class.
The comparison with the auxiliary filtered jet spaces in
\cite[Section~3.4]{DLH} then gives the vanishing on all pages.
For a direct proof from the contact equations, see
Section~\ref{sec:ordinary-arc} after \eqref{eq:ordinary-rows}.
\end{proof}

\subsection{Reduced plane curves and the choice of filtration}

For a reduced plane curve, the decomposition of
\cite[Theorem~3.5 and Corollary~3.7]{BDL} groups divisorial
pieces along the ends of the resolution graph into larger
pieces, together with the individual trunk pieces. These
larger pieces are open and closed in \(R_m\). Their direct-sum
decomposition computes the full compactly supported cohomology
and gives a degenerate filtration. Source rotation preserves their
valuation labels, so the grouped decomposition is also preserved by
\(T_m\) and gives a degenerate unrestricted localization filtration.
This last observation concerns degeneration; multiplicativity still
requires a filtration compatible with fusion. The grouped result does not imply
\(E_1\)-degeneration of the finer divisor-by-divisor resolution
filtration.

For \(f=y^2-x^3\) at contact order \(6\), the raw resolution
first page has total rank \(13\), whereas the abutment has total
rank \(3\); see Example~\ref{ex:deg-cusp}. Thus reduced plane
curves do not give a general degeneration theorem for that finer
restricted filtration. For the unrestricted sequence the precise
question is degeneration of its invariant part, as in
Corollary~\ref{deg:cor:unrestricted}; it cannot be decided merely by
quoting the grouped plane-curve decomposition.

\section{Marked theta bases in every degree}
\label{sec:marked-angular-basis}

We construct rational bases of both \(\AH_m^j(f)\) and
\(\UAH_m^j(f)\) for every \(m>0\) and \(j\in\Z\).
The restricted basis vectors are denoted \(\theta_{m,j,\lambda}\)
and called \emph{marked theta classes}. Their construction uses ordered
angular bases, the actual localization maps of the closed filtration,
and evaluations that normalize its extensions. Finite monodromy
invariants and the splitting \eqref{unres:splitting} then give the
unrestricted bases. This proves the basis assertions in the introduction
without a degeneration assumption.

\subsection{Ordered bases and absolute evaluation maps}

We first fix a linear-algebra convention. If a vector space \(C\) has
ordered basis \(e_1,\ldots,e_s\) and \(W\subset C\), put
\(W_i=W\cap\langle e_1,\ldots,e_i\rangle\). A \emph{pivot} is an
index \(i\) for which \(\dim W_i=\dim W_{i-1}+1\). There is a unique
basis \((w_i)\) of \(W\), indexed by its pivots, such that
\[
 w_i\in W_i,
 \qquad [e_i]w_i=1,
 \qquad [e_j]w_i=0\quad\text{for all earlier pivots }j<i.
\]
Here \([e_j]w\) denotes the coefficient of \(e_j\) in \(w\).
Existence follows by successively subtracting the earlier basis vectors.
For uniqueness, the difference of two possible vectors lies in
\(W_{i-1}\) and has zero coefficient at each of its pivots, so is zero.
We call this the normalized basis of \(W\). For a quotient of an
ordered space, we keep the first linearly independent images of its
basis vectors.

These conventions also give bases and dual evaluations for a finite
chain complex \((C_\bullet,\partial)\) with ordered bases. Fix a degree
\(r\), put \(B_r=\operatorname{im}\partial_{r+1}\), and let
\(\epsilon_1,\ldots,\epsilon_s\) be the coordinate functionals on
\(C_r\). Retain the first functionals whose restrictions form a basis
of \(B_r^\vee\), and let \(J\) be their index set. The evaluation map
\(B_r\to\Q^J\) is an isomorphism. Hence the map
\begin{equation}\label{eq:marked-chain-normalization}
 \ker\partial_r\cap\bigcap_{j\in J}\ker\epsilon_j
              \longrightarrow H_r(C_\bullet)
\end{equation}
is an isomorphism. In fact one obtains a unique representative in its
source by subtracting from a cycle the unique boundary with the same
\(J\)-coordinates. Normalize the basis of that source as above.
For each \(i\notin J\), subtract from \(\epsilon_i\) the unique
linear combination of \((\epsilon_j)_{j\in J}\) with the same
restriction to \(B_r\). The resulting functionals vanish on \(B_r\),
and their evaluations on cycles span \(H_r(C_\bullet)^\vee\).
All these operations are over \(\Q\).

We realize these complexes geometrically. For each smooth
quasi-projective $T_S$ choose a vector-bundle torsor $J_S\to T_S$
with affine total space \cite[Lemma~1.5]{Jouanolou}. The projection
is a homotopy equivalence. We explain the affine Lefschetz flags
used on these spaces and on the affine models below.

Start with a smooth affine variety $J$ and enlarge a closed affine
embedding by adjoining all monomials through degree three. On any
smooth slice of dimension $r>0$ the affine linear functions in the
enlarged coordinates separate second jets at one point and pairs
of first jets at distinct points. For the latter, multiply the
square of an affine function vanishing at the second point and
nonzero at the first by an affine function chosen to give the
prescribed jet at the first point. Interchange the two points and
add. For a fixed point, being critical with singular Hessian
therefore imposes at least $r+1$ conditions. For a fixed pair,
being critical at both points with the same value imposes $2r+1$.
Varying the point or pair leaves a proper exceptional set in
either case. Thus a generic pencil has only Morse critical points,
with distinct values.

At each step choose its axis transverse to a Whitney stratification
of the projective closure adapted to the boundary, as in the proof of
\cite[Theorem~2.5]{MaximTibar}. With $x_0$ the homogenizing
coordinate and $\ell$ the homogenized pencil function, the graph
over finite values is cut out on the product of the projective
closure with the parameter line by $\ell-tx_0=0$. Along $x_0=0$
this is a transverse stratified slice with boundary the axis times
the line. Projection is submersive on these boundary strata and
proper on the compactified graph. Thom's first isotopy lemma
\cite[Proposition~11.1]{Mather} gives local triviality of the pair
away from the interior critical values. Over small disks about
these values the same argument applies after removing the interiors
of disjoint Milnor balls, with their transverse spheres added as
strata.

Take a regular fiber as the next slice. Join its value by distinguished
paths to the critical values and orient the descending disks. To
compute homology relative to this fiber, retract the base to the
small disks joined by the paths, using the trivializations on the
regular part, including outside a large disk. Excision and triviality
off the Milnor balls reduce the relative groups to the direct sum
of the local Morse pairs. In Morse coordinates each local total
space over the small disk is contractible by radial contraction,
and the regular local fiber retracts onto the vanishing sphere
$S^{r-1}$. Thus the relative homology is concentrated in degree
$r$, with one generator for each oriented thimble. Iterating
gives the flag and its ordered generators.

For any smooth affine variety \(J\) with these choices, write its
flag as
\(J^0\subset J^1\subset\cdots\subset J^b=J\), and set
\(J^{-1}=\varnothing\). Its cellular complex is
\[
 C_r(J)=H_r(J^r,J^{r-1};\Q),
 \qquad
 \partial_r:C_r(J)\longrightarrow C_{r-1}(J).
\]
The ordered oriented descending disks, also called Lefschetz thimbles,
give its ordered basis. The differential is the boundary map of the
pair followed by the map to relative homology. In degree zero
the generators of $C_0$ are the oriented points of $J^0$.
For $r\ge1$, a cellular cycle
represents an absolute class: its attaching cycle bounds in
\(J^{r-1}\), since
\(H_{r-1}(J^{r-1})\to H_{r-1}(J^{r-1},J^{r-2})\) is injective.
Capping it produces a unique class in \(H_r(J^r)\), because
\(H_r(J^{r-1})=0\). Quotienting by
\(\operatorname{im}\partial_{r+1}\) gives \(H_r(J)\).
The construction in \eqref{eq:marked-chain-normalization} consequently
provides an ordered basis \(\mathcal B_{S,r}\) of
\(H_r(T_S;\Q)\) and an ordered spanning list of its dual space.
Set \(\mathcal B_{S,r}=\varnothing\) whenever this homology group is zero.
The correction of cocore evaluations by boundary evaluations is
necessary for these functionals to be defined on absolute homology.

We also need evaluations on the cohomology of each closed filtration
stage. Let \(X\subset V=\C^b\) be such a stage, with \(X\ne V\),
and choose generators \(P_1,\ldots,P_h\) of its reduced ideal. Put
\[
 J_X=\left\{(x,u)\in V\times\C^h:
                  \sum_{i=1}^h u_iP_i(x)=1\right\}.
\]
The variety \(J_X\) is smooth and affine. Indeed, some \(P_i(x)\)
is nonzero at every point, so differentiation with respect to \(u_i\)
is nonzero. Projection to \(V\setminus X\) is an affine-space bundle
of rank \(h-1\), trivial over \(P_i\ne0\). Alexander duality and
the homology sequence of \((V,V\setminus X)\) give
\begin{equation}\label{eq:marked-angular-alexander}
 H_c^q(X;\Q)\simeq H_{2b-q}(V,V\setminus X;\Q)
       \simeq \widetilde H_{2b-q-1}(J_X;\Q).
\end{equation}
We use the reduced cellular complex in degree zero. Empty stages
contribute zero. Choosing flags, paths and orientations for \(J_X\)
therefore gives an ordered spanning list of linear maps
\(H_c^q(X;\Q)\to\Q\), obtained by the preceding construction.
These are the absolute evaluations used below.

For \(X=R_m\subset V_m\) and \(q=2md+j\), the reduced homology
degree in \eqref{eq:marked-angular-alexander} is
\[
 2Nm-(2md+j)-1=2m-j-1.
\]
At level \(L\), the degree is the same after replacing \(q\) by
\(2md+2N(L-m)+j\). An explicit affine model of the complement is
available without assuming that \(R_m\) is smooth. Set
\[
 P_j(\gamma)=[t^j]f(\gamma)-\delta_{jm}\quad(1\le j\le m),
 \qquad K(\gamma,u)=\sum_{j=1}^m u_jP_j(\gamma),
\]
where \([t^j]\) means the coefficient of \(t^j\), and
\(\delta_{jm}\) is the Kronecker delta. The smooth affine variety
\(\{K=1\}\) is another permitted model of \(V_m\setminus R_m\):
the common zero set of the \(P_j\) is \(R_m\), which suffices for
the affine-bundle construction, even when these polynomials do not
generate its reduced ideal. Moreover,
\[
 \frac{\partial K}{\partial\gamma_{i,k}}
       =\sum_{j=k}^m u_j[t^{j-k}](\partial_i f)(\gamma).
\]
Thus critical points of a chosen linear function on an affine flag
slice are given by the usual Lagrange-multiplier equations for \(K=1\)
and the linear equations of that slice.

\subsection{Lifting classes through the localization sequences}

A \emph{marking} consists of the polynomial identification, ordered
resolution, and the affine models, embeddings, flags, paths and
orientations defining the angular bases. For each order \(m>0\), it
also specifies an \(m\)-separating refinement with its relatively very
ample divisor, a sufficiently large jet level, the resulting closed
filtration, and the affine models and flag data for its absolute
evaluations. All strata, bases and evaluation lists are ordered.
For \(m\le M\), one may use the common refinement and jet level of
Section~\ref{sec:resolution-strata}. The closed inclusions determine the
localization maps; the following algorithm uses their actual matrices.

\begin{theorem}\label{thm:angular-polar-basis}
A marking determines, for every \(m>0\) and \(j\in\Z\), a rational
basis
\[
 \{\theta_{m,j,\lambda}:\lambda\in\Lambda_{m,j}\}
 \quad\text{of}\quad \AH_m^j(f).
\]
Here \(\Lambda_{m,j}\) is a set of distinct labels
\(\lambda=(S,w,\beta)\) satisfying
\[
 m(w)=m,\qquad
 \beta\in\mathcal B_{S,\,2d-2a(w)-j}.
\]
Thus \(S\) is a connected resolution stratum, \(w\) is a positive
contact-order tuple, and \(\beta\) is an angular homology basis
vector in the displayed degree. The construction is natural under
isomorphisms transporting the marking. It uses the finitely many
angular varieties of the original resolution, together with the
localization maps and absolute evaluations at the chosen filtration
stages. The case \(j=0\) gives a basis of \(\AH_m^0(f)\).
\end{theorem}

\begin{proof}
Fix \(m\), \(L\), and its closed filtration. At one step let
\(Z\subset X\) be the preceding closed subset and put
\(U=X\setminus Z\). Write \(i:Z\hookrightarrow X\) and
\(\jmath:U\hookrightarrow X\) for the inclusions. For every integer \(q\), compact-support
localization gives an exact sequence
\begin{equation}\label{eq:marked-angular-extension}
 0\longrightarrow L_q\xrightarrow{\jmath_!}H_c^q(X;\Q)
          \xrightarrow{i^*}K_q\longrightarrow0,
\end{equation}
where
\[
 \begin{split}
 L_q&=\operatorname{coker}\bigl(
   H_c^{q-1}(Z;\Q)\xrightarrow{\partial}H_c^q(U;\Q)\bigr),\\
 K_q&=\ker\bigl(
   H_c^q(Z;\Q)\xrightarrow{\partial}H_c^{q+1}(U;\Q)\bigr).
 \end{split}
\]
The notation \(\jmath_!\) in this short exact sequence denotes the injection
induced by extension by zero.

Assume inductively that bases of \(H_c^q(Z;\Q)\) have been constructed
in every degree. Proposition~\ref{prop:marked-filtration} and the
angular bases give an ordered basis of \(H_c^q(U;\Q)\). Select the
first independent images in \(L_q\), and take the normalized basis of
\(K_q\) in the ordered coordinates of \(H_c^q(Z;\Q)\).
Let \(\ell_1,\ldots,\ell_s\) be the first absolute evaluations
on \(H_c^q(X;\Q)\) whose restrictions form a basis of
\((\jmath_!L_q)^\vee\), where \(s=\dim L_q\). Such a choice exists
because the absolute evaluations span the full dual. Evaluation gives
an isomorphism
\[
 \jmath_!L_q\longrightarrow\Q^s,
 \qquad v\longmapsto(\ell_1(v),\ldots,\ell_s(v)).
\]
Consequently every \(k\in K_q\) has a unique lift \(\widetilde k\)
satisfying
\[
 i^*\widetilde k=k,
 \qquad \ell_1(\widetilde k)=\cdots=\ell_s(\widetilde k)=0.
\]
To construct it, subtract from any lift the unique element of
\(\jmath_!L_q\) with the same evaluations. The selected basis of
\(\jmath_!L_q\), followed by these normalized lifts, is a basis of
\(H_c^q(X;\Q)\). Independence and spanning follow by applying
\(i^*\) and then using exactness.

This order of the basis also gives filtration compatibility.
For any earlier closed stage \(Z_s\subset Z\) let
\(F_s(X)=\ker(H_c^q(X)\to H_c^q(Z_s))\) and define \(F_s(Z)\)
similarly. Functoriality of restriction gives
\[
  F_s(X)=(i^*)^{-1}\bigl(K_q\cap F_s(Z)\bigr).
\]
Inductively $F_s(Z)$ is an initial span. The pivot vectors up to
its cutoff span precisely $K_q\cap F_s(Z)$, by the definition
of the normalized basis. Listing the new image basis first and
the normalized lifts in pivot order therefore makes every $F_s(X)$
an initial span as well.

Assign to a selected image in \(L_q\) the label of its angular basis
vector. Assign to a normalized vector in \(K_q\) its pivot label in
the already constructed basis on \(Z\). These labels are distinct
and are inherited by their lifts. Induction over the finite filtration
constructs the bases in every cohomological degree. Remove the
complex-oriented Thom factor
\(H_c^{2N(L-m)}(\C^{N(L-m)};\Q)\) and take degree \(2md+j\).
Denote the resulting basis vectors by \(\theta_{m,j,\lambda}\).
Equation~\eqref{eq:marked-angular-degree} identifies their angular
labels with the stated groups \(H_{2d-2a(w)-j}(T_S;\Q)\).

The boundary and restriction maps used here are determined by the
closed inclusions, without any degeneration assumption. For example,
if \(Z\subset X\subset V\) have columns \(P_Z,P_X\) generating
their reduced ideals, choose a polynomial matrix \(C\) with \(P_X=CP_Z\). The map
\[
 J_X\longrightarrow J_Z,
 \qquad (x,u)\longmapsto(x,C(x)^{\mathsf t}u)
\]
covers \(V\setminus X\hookrightarrow V\setminus Z\). Different
choices of \(C\) are homotopic by linear interpolation. Under
\eqref{eq:marked-angular-alexander} this induces restriction to \(Z\).
The triple \((V,V\setminus Z,V\setminus X)\) gives the other
localization maps. With front-face cap, the connecting morphism
out of \(H_c^q(Z)\) corresponds to \((-1)^{q+1}\) times the
boundary of the triple, by the cap differential formula.
Thus they may be calculated with a compatible triangulation even when
no formula for their matrices is available.

Finally, an isomorphism transporting the marking transports all the
maps, ordered bases and evaluations. The uniqueness in the two
normalization procedures proves naturality.
\end{proof}

The marked theta basis depends on the marking, including the
filtration, its boundary maps, and the evaluations that normalize the
lifts. A change of marking may change both the selected labels and the
basis vectors. The theorem constructs a rational vector-space basis;
it does not assert a canonical basis, a direct-sum identification with
all angular groups, or a splitting of mixed Hodge structures. In
particular, angular bases alone do not determine the theta classes.
The obstruction examples in the Examples section illustrate this
dependence.

\subsection{Monodromy eigenspaces and unrestricted bases}

The source rotation \(T_m\) preserves the resolution filtration.
Put \(\zeta_m=\exp(2\pi i/m)\). On the angular variety of the piece
with valuation \(w\), its action is
\[
 (p,(v_i))\longmapsto(p,(\zeta_m^{w_i}v_i)).
\]
Equation \(\sum_iN_iw_i=m\) shows that this preserves
\eqref{eq:marked-angular-torus}. Under Poincar\'e duality, pullback
on compact-support cohomology corresponds to the inverse of pushforward
on angular homology. We use this action on the angular groups.
Over \(\Q(\zeta_m)\), the induced endomorphism \(T_m^*\) is
 diagonalizable because \((T_m^*)^m=1\). For an \(m\)-th root of unity
\(\chi\), its eigenspace projector is
\[
 e_\chi=\frac1m\sum_{s=0}^{m-1}\chi^{-s}(T_m^*)^s.
\]
For each \(\chi\), apply \(e_\chi\) to the ordered angular basis and
retain the first linearly independent images. Restrict the ordered
absolute evaluations to the corresponding eigenspace; they still span
its dual. The localization maps commute with \(T_m^*\), so the proof of
Theorem~\ref{thm:angular-polar-basis} applies to each eigenspace.
This gives a marked eigenbasis in every degree. The field
\(\bigcup_{n\ge1}\Q(\zeta_n)\) is a common coefficient field for all
orders.

For the unrestricted theory, only \(\chi=1\) is needed, and the
projector \(e_1\) is rational. The following alternative procedure
works directly with the restricted marked basis already constructed.

\begin{corollary}[Marked bases for unrestricted contact loci]
\label{thm:unrestricted-basis}
Order the restricted marked basis compatibly with its chosen
filtration. Apply \(e_1\) to its vectors and retain the first linearly
independent images. Denote the resulting ordered basis of
\(C_m^j=\AH_m^j(f)^{T_m^*}\) by \(\mathcal B_m^j\).
Under \eqref{unres:splitting}, the ordered vectors
\[
 \mathcal B_m^j\ \sqcup\ \vartheta\mathcal B_m^{j-1}
\]
form a rational basis of \(\UAH_m^j(f)\), compatible with the induced
filtration. The construction is natural under isomorphisms transporting
the marking. For \(b\in\mathcal B_m^j\), the BV operator is
\[
 \Delta b=0,\qquad \Delta(\vartheta b)=m b.
\]
\end{corollary}

\begin{proof}
\emph{Step 1: obtain a filtered invariant basis.}
Every stage \(F\) of the chosen cohomological filtration is stable
under \(T_m^*\). Consequently \(e_1(F)=F^{T_m^*}\): inclusion in the
right side is immediate, and every invariant vector is fixed by
\(e_1\). The images of a basis of \(F\) therefore span \(F^{T_m^*}\).
Selecting the first independent images, stage by stage, gives exactly
\(\mathcal B_m^j\), and proves its filtration compatibility.

\emph{Step 2: pass to unrestricted cohomology.}
The finite-cover splitting \eqref{unres:splitting} is compatible with
all the filtration maps. It identifies the two displayed lists with
the two direct summands of \(\UAH_m^j(f)\), so their union is a
basis. Its BV formula is Theorem~\ref{thm:unrestricted-bv}.
All operations commute with an isomorphism transporting the marking,
which proves naturality.
\end{proof}

The corollary, like Theorem~\ref{thm:angular-polar-basis}, constructs
vector-space bases and does not assert a splitting of mixed Hodge
structures.

\section{Restriction to the leading homogeneous fiber}
\label{sec:contact-examples}

Let \(e=\operatorname{mult}_0(f)\), and let \(f_e\) be the homogeneous
part of degree \(e\) in the Taylor expansion of \(f\). Put
\[
 F=\{x\in\C^N:f_e(x)=1\}.
\]
Euler's identity \(\sum_i x_i\partial_i f_e=e f_e\) shows that \(F\)
is smooth. For a positive integer \(k\), consider the closed subvariety
\[
 Z_k=\{\gamma\in R_{ek}:\operatorname{ord}_t\gamma\geq k\},
 \qquad
 \operatorname{ord}_t\gamma
   =\min\{j:\text{the coefficient of }t^j\text{ in }\gamma\text{ is nonzero}\}.
\]
The defining contact equation on this subvariety is
\(f_e(\gamma_k)=1\), and hence
\[
 Z_k=F\times\C^{N(ek-k)}.
\]
Restriction to this closed subvariety followed by the complex-oriented
affine trace defines
\begin{equation}\label{eq:leading-restriction}
 \rho_k:\AH_{ek}^j(f)\longrightarrow H_c^{2k(N-e)+j}(F)(-N(ek-k)).
\end{equation}
Here the trace of an affine factor of complex dimension \(a\) is the
canonical isomorphism
\(H_c^{j+2a}(F\times\C^a)\cong H_c^j(F)(-a)\).

\begin{proposition}\label{prop:deep-cup}
For \(k,h\geq1\), \(a\in\AH_{ek}^i(f)\), and \(b\in\AH_{eh}^j(f)\),
\[
 \rho_{k+h}(a\star b)=\rho_k(a)\smile\rho_h(b).
\]
The cup product on the right is the compactly supported cup product on
\(F\), with the additive affine Tate twists understood.
\end{proposition}

\begin{proof}
Set \(m=ek\), \(\ell=eh\), \(r=k+h\), and \(n=m+\ell=er\).
Use the two centers \(0,L\) in the definition of fusion, and write
\(c=L^{-n}\). After replacing \(T\) by \(Lz\), its rational function
becomes
\[
 Y_c(z)=\gamma\left(\frac{a_c}{z}\right)
       +\delta\left(\frac{b_c}{z-1}\right),\qquad
 a_c=e^{-\pi\mathrm i h/k}c^{1/(ek)},\quad
 b_c=c^{1/(eh)}.
\]
In particular \(a_c^k=(-1)^h c^{1/e}\) and
\(b_c^h=c^{1/e}\). If \(M_j(c)\) denotes the coefficient of
\(z^{-j}\) in \(Y_c\), then the coefficient of \(t^j\) in the outgoing
jet is \(L^jM_j(c)\). Let
\[
 E_c=\{M_1(c)=\cdots=M_{r-1}(c)=0\}\subset V_m\times V_\ell,
 \qquad w_c=c^{-1/e}M_r(c)|_{E_c}.
\]
The inverse image of \(Z_r\) under the outgoing linear isomorphism is
therefore
\[
 W_c=\{v\in E_c:f_e(w_c(v))=1\}.
\]
We first identify the limit of the pair \((E_c,w_c)\).

Write \(\gamma=\sum_{j=1}^m\gamma_jt^j\) and
\(\delta=\sum_{j=1}^\ell\delta_jt^j\), and let
\[
 \begin{aligned}
 E=\{(\gamma,\delta):{}&\gamma_1=\cdots=\gamma_{k-1}=0,
              \ \delta_1=\cdots=\delta_{h-1}=0,\\
             &\gamma_k=\delta_h\},
 \qquad w(\gamma,\delta)=\gamma_k.
 \end{aligned}
\]
Both \(E_c\) and \(E\) have complex codimension \(N(r-1)\).
We claim that \(E_c\to E\) in the Grassmannian and that \(w_c\to w\)
after identifying these subspaces by linear maps tending to the identity.
The following calculation proves both assertions.

For bounded input coefficients, the terms of \(c^{-1/e}Y_c(z)\) having
pole orders greater than \(k\) at \(0\), or greater than \(h\) at \(1\),
tend to zero on fixed circles avoiding the two poles. The remaining
rational function belongs, componentwise, to
\[
 \left\{\frac{P(z)}{z^k(z-1)^h}:\deg P<r\right\}.
\]
On this \(r\)-dimensional vector space, the first \(r-1\) Laurent
coefficients at infinity together with the coefficient of \(z^{-k}\)
in the principal part at \(0\) are linear coordinates. Indeed, vanishing
of the first coefficients forces \(P\) to be constant, and the last
coefficient is then \((-1)^hP\). For an input in \(E_c\), the first
coordinates of the remaining rational function tend to zero, whereas
the last coordinate is \((-1)^h\gamma_k\). Thus, along any convergent
bounded sequence in \(E_c\),
\[
 c^{-1/e}Y_c(z)\longrightarrow\frac{w}{z^k(z-1)^h}.
\]
Comparing the principal parts gives
\(\gamma_j\to0\) for \(j<k\), \(\delta_j\to0\) for \(j<h\), and
\(\gamma_k,\delta_h\to w\). Comparing the coefficient of \(z^{-r}\)
gives \(w_c\to w\). The estimates are uniform on bounded inputs because
all maps involved are linear between fixed finite-dimensional spaces.
Every limiting subspace is consequently contained in \(E\); equality
of dimensions gives the claimed Grassmannian limit.

It follows that there are complex linear automorphisms
\(B_c:V_m\times V_\ell\to V_m\times V_\ell\), tending to the identity,
such that
\[
 B_c(E)=E_c,\qquad w_c\circ B_c|_E=w.
\]
Use the graph of \(E_c\) over \(E\) to obtain an isomorphism
\(A_c:E\to E_c\) converging to the inclusion. Since \(w_c A_c\to w\)
and \(w\) is surjective, \(w_c A_c\) admits bounded right inverses
\(J_c\) for small \(c\), by restriction to a fixed complement of
\(\ker w\). Take
\[
 B_c|_E=A_c\bigl(1+J_c(w-w_c A_c)\bigr)
\]
and extend by the identity on a fixed complement of \(E\).
Then \(B_c(W)=W_c\), where
\[
 W=\{v\in E:f_e(w(v))=1\}
   \cong F\times\C^{N(m-k)}\times\C^{N(\ell-h)}.
\]
The inclusion \(W\subset R_m\times R_\ell\) is, inside
\(Z_k\times Z_h\), the diagonal inclusion on the two copies of \(F\)
and the identity on both affine factors.

Work in the common ambient space \(V_m\times V_\ell\).
By \eqref{fus:duality}, restriction to a closed subset is represented
by enlarging the relative complement. If \(C_a,C_b\) represent
the Alexander duals of \(a,b\), then the chain
\[
                  C=(-1)^{ij}C_a\times C_b
\]
represents the dual of \(a\boxtimes b\) by the sign convention of
Section~\ref{fus:section}. The compact support of \(\partial C\)
misses \(R_m\times R_\ell\), hence also \(W\). For small \(c\) it
continues to miss \(W\) under the straight linear isotopy from the
identity to \(B_c^{-1}\). Thus \(C\) and \((B_c^{-1})_\# C\) represent
the same class relative to the complement of \(W\).

Let \(\Psi\) be the outgoing isomorphism. The preceding prism says
that pulling the restriction of \(a\star b\) to \(Z_r\) back by
\(\Psi B_c:W\to Z_r\) gives the restriction of \(a\boxtimes b\) to
\(W\). This isomorphism is over \(F\), since \(w_c B_c|_E=w\).
On each affine fiber of dimension \(N(n-r)\) it is a complex
affine isomorphism and preserves the trace. Taking traces therefore
gives
\[
 \Delta_F^*(\rho_k(a)\boxtimes\rho_h(b))
       =\rho_k(a)\smile\rho_h(b),
\]
where \(\Delta_F:F\to F\times F\) is the closed diagonal. Its properness
makes this pullback well defined on compactly supported cohomology.
The affine traces have even degrees.
\end{proof}

\begin{corollary}[Unrestricted leading-fiber multiplication]
\label{cor:unrestricted-leading}
Let \(\zeta_e=e^{2\pi i/e}\) and let \(S:F\to F\) be the scalar map
\(S(x)=\zeta_e x\). The maps \(\rho_k\) in
Proposition~\ref{prop:deep-cup} restrict to
\[
 C_{ek}^j\longrightarrow
 H_c^{2k(N-e)+j}(F;\Q)^{S^*}(-N(ek-k)).
\]
Under \(J_{ek}\), let \(\widetilde\rho_k\) act by \(\rho_k\) on
both summands, with the exterior factor \(\vartheta\) retained. Then
\[
 \widetilde\rho_{k+h}(x\widetilde\star y)
 =\widetilde\rho_k(x)\smile\widetilde\rho_h(y),
 \qquad x\in\UAH_{ek}^*(f),\quad y\in\UAH_{eh}^*(f),
\]
where the right side is compact-support cup product tensored with
exterior multiplication, with the usual graded tensor sign.
On the order-\(ek\) summand these maps intertwine \(\Delta\) with
\(ek\,\partial_\vartheta\).
\end{corollary}

\begin{proof}
The restriction defining \(\rho_k\) records the coefficient of
\(t^k\). Source rotation by \(\zeta_{ek}\) multiplies that coefficient
by \(\zeta_{ek}^k=\zeta_e\), and the affine trace is equivariant.
Thus \(\rho_kT_{ek}^*=S^*\rho_k\). Taking invariants in the cup
formula of Proposition~\ref{prop:deep-cup}, followed by
\eqref{unres:product} and \eqref{unres:bv-formula}, gives every assertion.
\end{proof}

\begin{remark}[De Rham form of the leading-fiber calculation]
\label{rem:leading-dr}
The preceding linear family also computes the de Rham product. In a
linear normal coordinate system \(z_1,\ldots,z_s\), the complex-oriented
Thom class is represented in the supported \v Cech--de Rham complex by
\[
 (2\pi i)^{-s}\frac{dz_1}{z_1}\wedge\cdots\wedge\frac{dz_s}{z_s}.
\]
For each fixed small \(c\), the map \(\Psi B_c\) identifies the
affine fibers over \(F\) by an invertible complex affine change.
The normalized residue above is unchanged by a change of normal
coordinates, by the change-of-variables formula. In particular
the affine traces have multiplicity one. The Betti calculation and
period comparison of Section~\ref{sec:compact-specialization} now give the
de Rham formula. On compactly supported de Rham classes of \(F\)
the resulting map is
\(\Delta_F^*(\eta\boxtimes\xi)=\eta\wedge\xi\).
The cocycles here
belong to the compact-support complex of Section~\ref{sec:compact-specialization}.
\end{remark}

\section{Adjacent orders in degree zero}
\label{sec:jacobian-stability}

This section proves the stabilization assertion of
Theorem~\ref{main:stable} for the restricted degree-zero groups.
In unrestricted degree zero the summand \(\vartheta C_m^{-1}\)
would also enter the calculation.

Throughout this section \(N\ge2\), \(d=N-1\), and \(df(0)=0\).
For a centered jet \(\gamma(t)\), write
\[
                 h_r(\gamma)=[t^r]f(\gamma(t)).
\]
Here \([t^r]\) denotes the coefficient of \(t^r\). Since \(df(0)=0\),
\(h_r\) depends only on the coefficients of \(\gamma\) of orders less
than \(r\). In particular \(h_{m+1}\) is a well-defined polynomial
on \(V_m\). We use the convention
\(H_c^{q+2a}(Y\times\C^a)=H_c^q(Y)(-a)\) for the complex orientation
trace. The symbol \((-a)\) denotes the Tate twist.

\subsection{The map between successive orders}

For \(m\ge1\), consider the morphism
\(p_m:\mathcal Z_m\to\C\), \(p_m(\gamma,b)=b\), where
\begin{equation}\label{eq:lowering-family}
 \mathcal Z_m=\left\{(\gamma,b)\in V_{m+1}\times\C:
 \begin{aligned}
 &h_i(\gamma)=0\quad(1\le i<m),\\
 &h_m(\gamma)=b,\quad h_{m+1}(\gamma)=1
 \end{aligned}\right\}.
\end{equation}
Its special fiber is \(R_{m+1}\). For \(b\ne0\), set
\[
 R_m^b=\{\gamma\in V_m:h_1(\gamma)=\cdots=h_{m-1}(\gamma)=0,
                              \ h_m(\gamma)=b\}.
\]
The space obtained from \(p_m^{-1}(b)\) by allowing \(h_{m+1}\) to
vary has two product decompositions
\[
 R_m^b\times\C^N
       \simeq p_m^{-1}(b)\times\C.
\]
The first records the free coefficient of \(t^{m+1}\).
For the second, substitute \(t/(1-\lambda t)\) for \(t\) and truncate
at order \(m+1\). This preserves the coefficient \(b\) and changes
\(h_{m+1}\) from \(1\) to \(1+mb\lambda\). From a jet in the larger
space recover \(\lambda=(h_{m+1}-1)/(mb)\) and apply the inverse
substitution \(t/(1+\lambda t)\). Thus the orientation traces give
\begin{equation}\label{eq:stability-trace}
 H_c^q(p_m^{-1}(b))\simeq H_c^{q-2d}(R_m^b)(-d).
\end{equation}
These isomorphisms vary over \(\C^*\). The substitution
\(t\mapsto b^{-1/m}t\) identifies \(R_m^b\) with \(R_m\) after a
choice of an \(m\)-th root of \(b\). The same trace results from
the quadratic substitution \(t+\lambda t^2\). Indeed, truncating
\[
 t+\lambda t^2+v\,\frac{\lambda^2t^3}{1-\lambda t},
 \qquad 0\le v\le1,
\]
gives product charts with the same formula for \(\lambda\).
The inverse truncated substitutions vary continuously with \(v\).
The charts form a homeomorphism over the compact interval, hence
a proper isotopy, which preserves compactly supported cohomology.

The constructible sheaf \(R^{2(m+1)d}(p_m)_!\Q\) is locally constant
on \(\C^*\). Its generization from \(0\) to a small positive real
\(b\), followed by transport to \(b=1\) and
\eqref{eq:stability-trace}, defines
\begin{equation}\label{eq:stability-lowering}
                 D_m:\AH_{m+1}^0(f)\longrightarrow \AH_m^0(f)(-d).
\end{equation}
More explicitly, the generization map is the natural map from the stalk
at \(0\) to the nearby stalk along the chosen ray. It is obtained by
representing a stalk element by a section on a sufficiently small disc
and then restricting that section to the ray. Compact-support base
change identifies these stalks with the cohomology of the fibers.

A section over the disk restricts to a monodromy-invariant section
on the punctured disk. In the above charts the monodromy acts through
the source rotation \(T_m\), up to inversion. Hence the image of
\(D_m\) lies in the invariants and the choice of continued root has
no effect on this map. Analytic right-equivalences of germs induce
isomorphisms of the entire families \eqref{eq:lowering-family} that
commute with source substitutions and preserve the affine traces.

The twist in \eqref{eq:stability-lowering} also follows directly
from Lemma~\ref{lem:dr-specialization}. Pull back the family by
\(b=u^m\) and take its product with \(\C\). Over \(u\ne0\) the
product chart above, followed by \(t\mapsto u^{-1}t\), gives a
trivialization with fiber \(R_m\times\C^N\). The specialization in
degree \(2(m+1)d+2\) is a morphism
\[
 \AH_{m+1}^0(f)(-1)\longrightarrow\AH_m^0(f)(-N).
\]
On the positive ray it is the generization just described, with
the one extra affine factor. Twisting by \(1\) gives \(D_m\) as a
morphism of mixed Hodge structures.

\subsection{The contribution of large Jacobian order}

Let \(J_f=(\partial f/\partial x_1,\ldots,\partial f/\partial x_N)\)
be the Jacobian ideal. For an arc, define
\[
 \ord_\gamma J_f=\min_{1\le i\le N}
       \ord_t\bigl((\partial f/\partial x_i)(\gamma(t))\bigr).
\]
For an integer \(e\ge0\), the condition \(\ord_\gamma J_f>e\)
is determined by the coefficients of \(\gamma\) through degree \(e\).
We use the same notation on jets of length at least \(e\).
Choose a simultaneous log resolution \(\pi:Y\to\C^N\) of
\((f)\), \(J_f\) and the maximal ideal at the origin, working
over a neighborhood of the origin. For each exceptional prime
divisor \(E_i\), put
\[
 N_i=\ord_{E_i}(f\circ\pi),\qquad
 \nu_i=1+\ord_{E_i}(\operatorname{Jac}\pi),\qquad
 a_i=\nu_i-N_i,\qquad
 \eta_i=\ord_{E_i}(J_f\mathcal O_Y).
\]
For a component of the strict transform of \(f^{-1}(0)\), the same
symbols have values \((N_i,\nu_i,a_i,\eta_i)=(1,1,0,0)\).
The Jacobian order is invariant under analytic right-equivalence,
by the chain rule and the invertibility of the coordinate Jacobian.

\begin{theorem}\label{thm:jacobian-stability}
Assume that \(a_i>0\) for every exceptional divisor of the chosen
resolution. Define
\[
 E=\left\lfloor d\max_i\frac{\eta_i}{a_i}\right\rfloor,
                         \qquad M=2E+1,
\]
where the maximum runs over the exceptional divisors. Then \(D_m\)
is an isomorphism for every \(m\ge M\).
This hypothesis holds if \(f^{-1}(0)\) is normal and has a canonical
isolated singularity.
\end{theorem}

\begin{proof}
We first prove that, for \(r>E\),
\begin{equation}\label{eq:stability-bad-dim}
 \dim_\C\{\gamma\in R_r:\ord_\gamma J_f>E\}\le rd-1.
\end{equation}
We give a dimension argument that also applies to an analytic
resolution with additional exceptional divisors of multiplicity
\(N_i=0\). Consider a convergent arc \(\gamma\) through a jet on
the left of \eqref{eq:stability-bad-dim}, whose generic point is
in the isomorphism locus of \(\pi\). It lifts uniquely to \(Y\).
Indeed the component of the pullback dominating the parameter
disk, after normalization, is proper of degree one over a smooth
disk and hence is the disk. Write \(u_i\) for the orders of this
lift along the divisors, including the strict transforms. Then
\[
             \sum_iN_i u_i=r,\qquad
             \ord_\gamma J_f=\sum_i\eta_i u_i.
\]
The strict transforms contribute zero to both
\(\sum_i a_i u_i\) and \(\sum_i\eta_i u_i\). If the former sum
were at most \(d\), the latter would be at most
\(d\max_{i\ {\rm exceptional}}(\eta_i/a_i)<E+1\).
Thus the bad condition forces \(\sum_i a_i u_i\ge d+1\).

Fix one such tuple \(u\). Put \(e'=\sum_i(\nu_i-1)u_i\) and
take \(L\ge e'+\max(r,\max_i u_i)\). In the space of \(L\)-jets
of \(Y\) the exact order conditions are smooth of codimension
\(\sum_i u_i\) in normal crossing coordinates. The equation for
the leading coefficient is
\[
             v(y)\prod_{u_i>0}z_{i,u_i}^{N_i}=1,
\]
where \(v\) is a unit and \(z_{i,u_i}\ne0\) are the first nonzero
normal coefficients. Since \(r>0\), some exponent in this product
is positive. The equation cuts out a smooth stratum of additional
codimension one.

We recall the differential calculation for the change of variables
on jets, cf.\ \cite[Theorem~6.2 and Corollary~6.4]{EM}.
At a lifted jet the differential of the jet map is multiplication by
\(d\pi\) modulo \(t^{L+1}\). The Smith exponents of this matrix
along any extending arc in the chart sum to \(e'\), by the divisor
of its determinant. Consequently its kernel has dimension \(e'\)
and lies in \(t^{L+1-e'}\) times the module of vector jets. This
kernel is tangent to the stratum, since it fixes the coefficients
through \(\max(r,\max_i u_i)\). The restricted map has constant rank
\[
 N(L+1)-1-\sum_i\nu_i u_i
    = N(L+1)-1-r-\sum_i a_i u_i
    \le N(L+1)-r-d-2 .
\]

To pass to level \(r\), let \(B\) be an irreducible component of
the bad locus. Use the Baire space
\[
 B_{\rm sm}\times\ell^2(\{j>r\},\C^N)
\]
of smooth points of \(B\) with square-summable tails. Its arcs
converge near zero and its finite truncations are open projections
onto \(B_{\rm sm}\times\C^{N(L-r)}\). Arcs contained in the
exceptional image form a nowhere dense set. Containment is closed
by the coefficient equations, and varying a higher vector coefficient
in an open ball rules out identical vanishing of a nonzero local
defining function, by evaluation at a small nonzero \(t\).

The remaining arcs have finite contact tuples, of which there are
at most countably many. For each tuple use the level \(L\) just
chosen and cover the lifted stratum by countably many compact
patches in constant-rank charts. If \(\dim B>rd-1\), then
\[
        \dim B+N(L-r)> N(L+1)-r-d-2.
\]
Each compact image would therefore meet the finite truncation
space in a closed subset with empty interior. Its inverse image
under the open projection would be nowhere dense. This contradicts
the Baire category theorem and proves \eqref{eq:stability-bad-dim}.

Fix \(m\ge2E+1\), set \(k=2(m+1)d\), and let
\[
 \mathcal B=\{(\gamma,b)\in\mathcal Z_m:\ord_\gamma J_f>E\},
                    \qquad \mathcal G=\mathcal Z_m\setminus\mathcal B.
\]
The condition defining \(\mathcal B\) is closed and depends only on
coefficients through order \(E\). The bound just proved gives
\(\dim\mathcal B_0\le(m+1)d-1\). For \(b\ne0\), the two product
decompositions preceding \eqref{eq:stability-trace} preserve Jacobian
order, and give the same bound for \(\mathcal B_b\). Hence
\[
                    H_c^{k-1}(\mathcal B_b)=H_c^k(\mathcal B_b)=0
                       \qquad(b\in\C).
\]
The localization sequence and compact-support base change imply
\[
 R^k(p_m|_{\mathcal G})_!\Q\simeq R^k(p_m)_!\Q.
\]

We now show that the left-hand sheaf is locally constant on the whole
line. Fix \(e\in\{0,\ldots,E\}\) and put \(n=m-e\). Consider the
stratum of \(\mathcal G\) on which \(\ord_\gamma J_f=e\). Since
\(n-1\ge e\), its coefficients \(x_1,\ldots,x_{n-1}\) determine
both this order and the nonzero row
\[
                     v=[t^e]df(\gamma(t)).
\]
They also determine all the equations \(h_j=0\) for \(j<m\).
Indeed, changing coefficients of order at least \(n\) changes the
linear Taylor term only from order \(n+e=m\), and the quadratic
Taylor terms only from order \(2n>m\).
Let \(L_e\) be the locally closed set of these lower coefficients
satisfying the stated conditions.

Over \(L_e\times\C_b\), the equation \(h_m=b\) is an affine
linear equation in \(x_n\) with nonzero row \(v\). After choosing
\(x_n\), the equation \(h_{m+1}=1\) is an affine linear equation
in \(x_{n+1}\), again with row \(v\). The possible quadratic term
in \(x_n\), when \(2n=m+1\), is already fixed at this step.
The coefficients \(x_{n+2},\ldots,x_{m+1}\) are free. On each open
set where an entry of \(v\) is invertible, the two equations eliminate
one coordinate each. The exact-order stratum is therefore a tower of
affine bundles, of total rank
\[
                         N(e+2)-2,
\]
over \(L_e\times\C_b\). Thus the orientation trace identifies its
compact-support direct image with a constant complex on \(\C_b\).
Filter \(\mathcal G\) by the closed conditions \(\ord_\gamma J_f\ge e\).
The localization triangles show inductively that all cohomology
sheaves of the compact-support direct image are locally constant,
since local systems are closed under kernels, cokernels and extensions.
In particular the generization of \(R^k(p_m|_{\mathcal G})_!\Q\)
at zero is an isomorphism. This proves the assertion about \(D_m\).

Finally suppose that the hypersurface is normal and canonical.
By Section~\ref{sec:resolution-strata} we may transport the germ
and the chosen resolution by a right-equivalence to a polynomial
germ.
Take a projective algebraic log resolution \(\pi_0:Y_0\to\C^N\)
of the divisor and the maximal ideal that is an isomorphism away
from zero in the germ. Its exceptional log discrepancies are positive.
Indeed inversion of adjunction for a normal Cartier hypersurface,
with center \(\{0\}\) and no additional boundary
\cite[Theorem~8.1]{EM}, identifies the minimal log discrepancy of
the ambient pair there with that of the hypersurface. The latter
is positive by canonicity.

To transfer this inequality to the chosen resolution, observe
that at a general point of an exceptional
divisor \(P\) of \(Y\), the map \(\pi_0^{-1}\pi\) extends
holomorphically to a map \(h\) into \(Y_0\). In projective
coordinates for \(Y_0\), pull back the homogeneous coordinates
of the rational inverse and cancel their common order along
\(P\). Some remaining coordinate is a unit at a general point.
If \(P\) lies over zero, let \(u_i\) be its orders along the
pullbacks of the local components \(D_i\) on \(Y_0\), of log
discrepancies \(a_i^0\). The normal crossing coordinates give
\[
 \begin{aligned}
 1+\ord_P\operatorname{Jac} h&\ge\sum_i u_i,\\
 a_P&=1+\ord_P\operatorname{Jac} h+\sum_i(a_i^0-1)u_i
     \ \ge\ \sum_i a_i^0 u_i>0.
 \end{aligned}
\]
For the first inequality wedge the differentials of the pulled-back
coordinates. At most one factor can lose a power of a local equation
of \(P\). The last inequality uses that at least one exceptional
component contains the image, since \(\pi_0\) principalizes the
maximal ideal. At the generic point of a positive-dimensional
exceptional center the hypersurface is absent or smooth. In the
latter case complete its equation by a second coordinate vanishing
on the center, which has codimension at least two. The same
differential estimate gives \(\nu_P\ge N_P+1\). In the former
case \(N_P=0\) and \(\nu_P\ge1\).
\end{proof}

\section{Compatibility and finite generation in degree zero}
\label{sec:balancing}

We continue to assume \(df(0)=0\), and use the complex orientations in
\eqref{fus:duality} and \eqref{eq:stability-trace}. In this section we
regard \(D_j\) as a map of rational vector spaces and omit the Tate twists.
Thus every equality below has its usual meaning after the corresponding
orientation trace identifications.

\begin{theorem}\label{thm:contact-balancing}
For integers \(k,\ell\ge1\), and classes \(x\in \AH_{k+1}^0(f)\),
\(y\in \AH_\ell^0(f)\), one has
\begin{equation}\label{eq:balancing-identity}
             D_{k+\ell}(x\star y)=(D_kx)\star y
                    \quad\text{in }\AH_{k+\ell}^0(f).
\end{equation}
Consequently, for \(x\in \AH_i^0(f)\), \(y\in \AH_j^0(f)\), with \(i,j\ge2\),
\begin{equation}\label{eq:stability-balance}
                 (D_{i-1}x)\star y=x\star(D_{j-1}y).
\end{equation}
\end{theorem}

\subsection{Relative cycles for the adjacent-order map}

For \(s\in\C\), define
\[
 X_j(s)=\{x\in V_{j+1}:h_i(x)=0\ (i<j),\quad
                         h_j(x)=s,\quad h_{j+1}(x)=1\}.
\]
This is the fiber of \(p_j\) in \eqref{eq:lowering-family}, and
\(X_j(0)=R_{j+1}\). Let \(C\) be a finite relative cycle for
\((V_{j+1},V_{j+1}\setminus X_j(0))\). Cover its boundary support
by a finite union \(B\) of open balls whose compact closure misses
\(X_j(0)\). Closedness of the family implies that \(\overline B\)
misses \(X_j(s)\) for all sufficiently small \(|s|\).
Under relative duality the class of \(C\) in
\(H_*(V_{j+1},B)\) comes from a single compactly supported class
on \(V_{j+1}\setminus B\). The family over a small disk is closed
in the product of this complement with the disk. Restriction from
that product commutes with generization of the compact-support
direct image. By naturality of relative duality the same chain
\(C\) therefore represents the generization on nearby fibers.
The argument applies also to any fixed finite relative bordism.

We will use \(s\) on the negative imaginary ray, with
\(\arg(s^{1/j})=-\pi/(2j)\). The substitution
\(t\mapsto s^{-1/j}t\) changes the two specified coefficients from
\((s,1)\) to \((1,b)\), where \(b=s^{-(j+1)/j}\). Set
\[
 Z_j(b)=\{p\in R_j:h_{j+1}(p)=b\},\qquad
 L_\lambda^j p(t)=\left[p\!\left(\frac{t}{1-\lambda t}\right)\right]_{\le j}
                   \quad(\lambda\in\C).
\]
The brackets \([\,\cdot\,]_{\le j}\) mean truncation at degree
\(j\) in \(t\). The polynomial \(h_{j+1}\) on \(V_j\) is well defined because
\(df(0)=0\). The maps \(L_\lambda^j\) form an algebraic action of
\((\C,+)\) on \(V_j\), preserve \(R_j\), and satisfy
\[
       h_{j+1}(L_\lambda^jp)=h_{j+1}(p)+j\lambda
                              \qquad(p\in R_j).
\]
It follows that \(R_j\simeq Z_j(b)\times\C\), via
\((z,\lambda)\mapsto L_\lambda^j z\). The normalized fiber of
\(X_j(s)\) is \(Z_j(b)\times\C^N\), with the last coefficient free.
These two product traces give \eqref{eq:stability-trace}. Indeed
source scaling conjugates the substitutions by a nonzero complex
rescaling of \(\lambda\), and the change in the last coefficient
is affine with invertible complex linear part. Continuing the
root from the positive ray yields the same map \(D_j\), by
monodromy invariance of its image.

We shall also use the following explicit inverse to the trace. If
\(P_1\) is a finite relative cycle for \((V_j,V_j\setminus R_j)\),
choose
\[
           M>1+\sup_{p\in |P_1|}|b-h_{j+1}(p)|/j,
\]
where \(|P_1|\) is the union of the images of its finitely many simplices.
The cycle for the upper fiber is obtained by the map
\begin{equation}\label{eq:balance-disk}
 P_1\times\{\lambda\in\C:|\lambda|\le M\}\longrightarrow V_{j+1},
              \qquad(p,\lambda)\longmapsto(L_\lambda^jp,0).
\end{equation}
The last coefficient is set to zero, representing inverse affine
trace in the \(\C^N\) factor. In \(V_j\times\C\) the inverse image
of the slice under \((p,\lambda)\mapsto L_\lambda^j p\) is
\[
  p\in R_j,\qquad \lambda=(b-h_{j+1}(p))/j.
\]
It misses the boundary of the product chain. The automorphism
\((p,\lambda)\mapsto(L_\lambda^j p,\lambda)\) identifies this
graph with \(Z_j(b)\times\C\). In the graph coordinate
\(\lambda-(b-h_{j+1}(p))/j\) the transverse multiplier is \(j\),
of real degree \(+1\). Thus the Thom isomorphism along the graph
recovers the original class on \(R_j\). Projection forgetting
\(\lambda\) now integrates along the free orbit coordinate of
\(R_j\simeq Z_j(b)\times\C\). This proves the claimed inverse
by excision and the product trace. One can translate the disk
coordinate by a continuous function of the other variables and
rescale it by a nonzero complex constant, provided the graph stays
strictly inside the disk. This will fix the scalar in
\eqref{eq:balancing-identity}.

For reference, the binary product with real ordered centers \(A,B\)
uses the expansion at infinity of
\[
 p\!\left(\frac{e_A}{T-A}\right)+
 q\!\left(\frac{e_B}{T-B}\right),\qquad
 e_A=(A-B)^{-j/i},\qquad e_B=(B-A)^{-i/j},
\]
when the contact orders are \(i,j\). The logarithm of a positive
real difference is real, and that of a negative real difference has
imaginary part \(\pi\). These conventions are continued along every
path of centers used below.

\subsection{A deformation preserving both contact coefficients}

Put \(n=k+\ell\) and
\[
 A_0=\ell R/n,\qquad B_0=-kR/n,
 \qquad A_0-B_0=R,\qquad kA_0+\ell B_0=0.
\]
Let \(R\to+\infty\) and set
\[
 e=R^{-\ell/(k+1)},\qquad
 w^\ell=\frac{1-sR}{(-R)^{k+1}},\qquad a=se .
\]
Choose the continuous \(\ell\)-th root \(w\) whose argument at
\(s=0\) is \(-\pi(k+1)/\ell\).
Fix \(a_0>0\) and let \(s\) run from \(0\) to \(-ia_0/e\)
on the straight segment. Let \(F\) be the Taylor polynomial of
\(f\) through total degree \(n+1\). It computes every coefficient
of \(f\) at infinity used below, while its evaluation near the poles
is an everywhere-defined rational function.

Take \(p\in V_{k+1}\), \(q\in V_\ell\), and write \(A=A_0+c\),
\(B=B_0+c\). Define
\begin{equation}
 \begin{split}
 P(T)&=(T-A)^k(T-B)^\ell,\\
 C_B&=\Res_{T=B}P(T)F\!\left(q\!\left(\frac w{T-B}\right)\right)dT,\\
 c&=-\chi(|s|R)\frac{C_B}{ns},\\
 Y(T)&=p\!\left(\frac e{T-A}\right)+q\!\left(\frac w{T-B}\right),
 \qquad H(T)=(T-A)P(T)F(Y(T)).
 \end{split}                                                    \label{eq:balance-slide}
\end{equation}
Here \(\Res_{T=B}\) is the coefficient of \((T-B)^{-1}dT\),
and \(\chi:[0,\infty)\to[0,1]\) is a fixed continuous function, zero on \([0,1]\)
and one on \([2,\infty)\), and \(c=0\) at \(s=0\).
The residue depends only on \(A-B=R\), so \eqref{eq:balance-slide} determines \(c\)
without an implicit equation. For a rational function of \(T\), let \([\,\cdot\,]_+\) denote
its polynomial part at infinity. Also let \([Y]_{\le r}\) denote
the centered \(r\)-jet obtained by substituting \(T=1/t\).
Expanding the first two terms at infinity gives
\begin{equation}
 [Y]_{\le n+1}\in X_n(s)
 \quad\Longleftrightarrow\quad
 [H]_+=1+s(T-A)-nsc .                                    \label{eq:balance-polypart}
\end{equation}
Indeed the degree-\(n\) coefficient of \((T-A)P\) is
\(-[(k+1)A+\ell B]=-A-nc\). 

\begin{lemma}\label{lem:balance-support}
Suppose that \(R\to+\infty\), \(p\in V_{k+1}\) and
\(q\in V_\ell\) remain in fixed compact sets, and
\eqref{eq:balance-polypart} holds. If
\((p,q,a)\to(p_0,q_0,a_*)\) along a subsequence, then
\[
                         p_0\in X_k(a_*),\qquad q_0\in R_\ell.
\]
\end{lemma}

\begin{proof}
All estimates in the proof are uniform for the chosen compact sets of
inputs and for \(s\) on the specified segment. Put \(K=|1-sR|\). Along the chosen ray, \(K\) is comparable to
\(1+|s|R\). Uniformly on the segment,
\[
 \frac eR\longrightarrow0,\qquad
 |w|\le C R^{-k/\ell+1/(k+1)},\qquad
 \frac{|w|}{R}\longrightarrow0,\qquad
 \frac{K e |w|}{R^2}=o(1).
\]
For the last estimate, \(|s|e\le a_0\) gives
\[
 \frac{Ke|w|}{R^2}\le C\left(\frac{e|w|}{R^2}+\frac{|w|}{R}\right)\longrightarrow0.
\]
On the circles
\(T=A+ez\) and \(T=B+wz\), with \(|z|=1\), the rational function
\(H\) has bounds \(O(1)\) and \(O(K)\), respectively. All bounds
are uniform on the chosen compact sets because both summands of
\(Y\) stay bounded there. The principal parts from a circle of radius \(\delta\)
on which a function is bounded by \(M\) have size \(O(M\delta/R)\)
and first derivative \(O(M\delta/R^2)\) at distance comparable to
\(R\). These follow by integrating the Cauchy kernel over that circle.

If \(G=P F(q(w/(T-B)))\) and \(\mathrm{pp}_B\) denotes the principal
part at \(B\), then
\[
 \mathrm{pp}_B((T-A)G)=(T-A)\mathrm{pp}_B(G)-C_B .
\]
In particular its value at \(A\) is exactly \(-C_B\).
On the \(B\)-circle, changing the argument of \(F\) from \(q\)
to \(Y\) costs \(O(e/R)\) in the value of \(F\).
The Cauchy estimates, including the variation from \(A\) to \(A+ez\),
give
\[
 \mathrm{pp}_B H(A+ez)=-C_B+O(K e|w|/R^2)\qquad(|z|=1).
\]
Also \(C_B=O(K|w|/R)\), by integrating \(G\) on the same circle.
Hence \((1-\chi)C_B=o(1)\), including throughout the transition
of the cutoff.

In the \(A\)-coordinate, the principal part at \(A\) has only negative
Laurent powers of \(z\). By \eqref{eq:balance-polypart}, the nonnegative Laurent coefficients
of \(H(A+ez)\) therefore agree, up to errors tending to zero, with
those of \(1+az\). On the circle itself,
\[
 H(A+ez)=z^{k+1}\bigl(F(p(1/z))+o(1)\bigr).
\]
Coefficient extraction gives \(h_i(p)\to0\) for \(i<k\),
\(h_k(p)-a\to0\), and \(h_{k+1}(p)\to1\).
For the other input, use the coordinate \(T=B+wz\) and divide by
\(1-sR\).
The polynomial part from \eqref{eq:balance-polypart}, in the coordinate \(T=B+wz\), is then
\(1+O(|w|/R)\), since \(sw/(1-sR)\) and \(nsc/(1-sR)\) are
\(O(|w|/R)\). The remote principal part from \(A\) is \(O(e/R)\)
even before division. On the \(B\)-circle the divided function is
\(z^\ell(F(q(1/z))+o(1))\). Extracting its nonnegative coefficients
gives \(q\in R_\ell\) in the limit.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:contact-balancing}}

\begin{proof}
Choose finite relative cycles representing \(x\) and \(y\) under
Alexander duality. By compactness choose \(a_0>0\) so that the
boundary of the first cycle misses \(X_k(a)\) throughout the
segment from \(0\) to \(-ia_0\). The boundary of the exterior
product then misses \(X_k(a)\times R_\ell\) there.
Lemma~\ref{lem:balance-support}
now gives one \(R_0\) such that the transported boundary misses \(X_n(s)\)
throughout the slide whenever \(R\ge R_0\). At \(s=0\) the cycle is
the upper fusion cycle. The first pole is on the right, so this is the
real ordering corresponding to \(y\star x=x\star y\). Its output
centroid can be translated at fixed separation without changing its
class since the translation acts on jets by the path of substitutions \(L_\lambda^{n+1}\),
which preserves \(R_{n+1}\).

Near \(s=0\) this moving cycle represents generization of its central
value because a short prism to the constant chain has boundary in the required
complement by compactness. Along the punctured ray the fibers form a
trivial family of ambient pairs after source scaling and an
\(L_\lambda^n\) translation of the upper slice. Consequently the slide
transports the same class to its endpoint. There \(a=-ia_0\) is
fixed. The first cycle represents the generization to \(X_k(a)\)
by the argument above, taking \(a_0\) small at the outset.
Choose a finite relative bordism there to the inverse trace
representative of \(D_kx\) described below. The support lemma
applies also to this bordism crossed with the second cycle.
Indeed all boundary terms outside the desired comparison lie on
compact sets disjoint from \(X_k(a)\times R_\ell\). We may
therefore make this replacement for every sufficiently large
\(R\), chosen after the bordism.

At the endpoint let \(S=s^{1/n}\), and normalize input and output by
source scalings. The first normalized input chain is relative to the slice
with \(b_{\rm in}=a^{-(k+1)/k}\), and the upper output slice parameter is
\(b_{\rm out}=s^{-(n+1)/n}\). After \(T=ST'\), put
\begin{equation}
 \begin{gathered}
 R'=\frac R S,\qquad u_A=\frac{e\,a^{1/k}}S,\qquad u_B=\frac wS,\\
 u_A^k(R')^\ell=1,\qquad u_B^\ell(-R')^k=1-\frac1{sR},\qquad
 b_{\rm out}=u_A b_{\rm in}.
 \end{gathered}
                                                                    \label{eq:balance-scales}
\end{equation}
The separation tends to infinity since
\(|R'|=a_0^{-1/n}R^{1-\ell/(n(k+1))}\).
By \eqref{eq:balance-scales} and \(|sR|\to\infty\) both widths
tend to zero. Write \(A'=A_0/S\), \(B'=B_0/S\) for the poles
before restoring their common translation. Put
\[
 P'(T')=(T'-A')^k(T'-B')^\ell,\qquad
 C'_B=\Res_{T'=B'}P'(T')F\!\left(q\!\left(\frac{u_B}{T'-B'}\right)\right)dT'.
\]
The common translation in the scaled coordinates is
\begin{equation}
                     c'=\frac cS=-\frac{C'_B}{n}.                      \label{eq:balance-res-shift}
\end{equation}
Indeed \(C'_B=S^{-(n+1)}C_B\), and the cutoff equals one at the
endpoint for \(R\) large.

Choose a finite relative cycle \(P_1\) for \(D_kx\) and use
\eqref{eq:balance-disk} for the normalized first input. The second
cycle remains fixed. For lower jets \(p\in V_k\), \(q\in V_\ell\)
write
\[
 Y'=p\!\left(\frac{u_A}{T'-A'}\right)+
      q\!\left(\frac{u_B}{T'-B'}\right),\qquad
 z=\Psi(p,q)=[Y']_{\le n}.
\]
The upper coefficient on \(z\) agrees with that obtained from
the entire rational sum because \(df(0)=0\). Whenever \(z\in R_n\),
the residue theorem and the zero weighted centroid give
\[
 h_{n+1}(z)=\Res_{A'} P'F(Y')\,dT'+\Res_{B'} P'F(Y')\,dT'.
\]
At the first pole put \(T'=A'+u_A\xi\), \(|\xi|=1\).
Then \(P'/\xi^k=1+O(|u_A/R'|)\), the remote input has size
\(O(|u_B/R'|)\), and \(dT'=u_A\,d\xi\). At the second pole
\(P'\) is bounded on the corresponding circle and the remote
input has size \(O(|u_A/R'|)\).
Integration therefore gives the uniform estimates
\begin{equation}
 \begin{split}
 \Res_{A'} P'F(Y')\,dT'
   &=u_A h_{k+1}(p)
       +O\!\left(\frac{|u_A|(|u_A|+|u_B|)}{|R'|}\right),\\
 \Res_{B'} P'F(Y')\,dT'-C'_B
   &=O\!\left(\frac{|u_Au_B|}{|R'|}\right).
 \end{split}                                                        \label{eq:balance-res-errors}
\end{equation}
The bounds use the fixed polynomial \(F\) on the indicated compact
sets, and hold also with \(\lambda\) in a fixed compact disk.
After division by \(u_A\), both error terms tend to zero, because
they are bounded by a constant times
\((|u_A|+|u_B|)/|R'|\).

Choose \(M\) larger than
\(1+\sup_{p\in |P_1|}|b_{\rm in}-h_{k+1}(p)|/k\).
Move the input disk to the output, using the maps to \(V_n\)
\begin{equation}
 (p,\lambda,q)\longmapsto
 L^n_{c'+v(k/n)u_A\lambda}
      \Psi\bigl(L^k_{(1-v)\lambda}p,q\bigr),
 \qquad 0\le v\le1,\quad |\lambda|\le M.                             \label{eq:balance-homotopy}
\end{equation}
At \(v=0\) this is the first \(n\) coefficients of the scaled
upper construction. Indeed a common translation by \(c'\) acts
on the outgoing jet by \(L^n_{c'}\). The last upper coefficient
can be contracted to zero since it is free in the slice.
For an output in the upper slice the jet inside \(L^n\) belongs to
\(R_n\). The lower fusion support estimate then forces \(p,q\) in
the limit into \(R_k,R_\ell\), since \(L^k_{(1-v)\lambda}\) preserves
\(R_k\). The estimate holds for \eqref{eq:balance-scales} since the second width differs
from an exactly normalized width by a factor tending to one.
In particular the boundaries coming from \(P_1\) or from the second
cycle miss the upper slice for sufficiently large \(R\).

For sequences with normalized lower output, \eqref{eq:balance-res-shift} and \eqref{eq:balance-res-errors} give, after
subtracting \(b_{\rm out}\) from the upper coefficient in \eqref{eq:balance-homotopy} and
dividing by \(u_A\),
\begin{equation}
                  h_{k+1}(p)+k\lambda-b_{\rm in}+o(1).                 \label{eq:balance-crossing}
\end{equation}
For inputs merely approaching \(R_k\), the lower coefficients
\(h_1,\ldots,h_{k-1}\) tend to zero and \(h_k\) tends to one.
The polynomial substitution formula consequently gives
\(h_{k+1}(L^k_{(1-v)\lambda}p)
 =h_{k+1}(p)+k(1-v)\lambda+o(1)\), uniformly on this compact disk.
This explains the use of \eqref{eq:balance-crossing} on the entire relevant locus. It also
shows that the circle \(|\lambda|=M\) misses the upper slice throughout
\eqref{eq:balance-homotopy}, for all sufficiently large \(R\).

At \(v=1\), hold the lower output \(z=\Psi(p,q)\) fixed and move
the center from \(c'\) to the exact value
\(\eta(z)=(b_{\rm out}-h_{n+1}(z))/n\) along a straight segment.
For \(z\in R_n\), \eqref{eq:balance-res-errors} gives
\[
            \frac{\eta(z)-c'}{u_A}
               =\frac{b_{\rm in}-h_{k+1}(p)}{n}+o(1).
\]
The preceding choice of \(M\) keeps the crossing strictly inside the
disk along this last homotopy. At the exact center the transverse
multiplier is \(k u_A\), a nonzero complex number. By \eqref{eq:balance-disk} this cycle
is the positively oriented upper Thom representative of the lower
fusion class. Thus removal of the output Thom factor yields precisely
the lower product for the endpoint widths.

It remains to identify the branches in this lower product. Write
\(\theta=\arg(R')=\pi/(2n)\). The phases in \eqref{eq:balance-scales} are
\[
 \begin{aligned}
 \arg u_A&=-\frac{\pi}{2k}+\frac{\pi}{2n}=-\frac{\ell\theta}{k},\\
 \lim_{R\to\infty}\arg u_B
   &=\frac{\pi/2-\pi(k+1)}{\ell}+\frac{\pi}{2n}
    =-\frac{k(\pi+\theta)}{\ell}.
 \end{aligned}
\]
The second equality uses the continuously increasing argument of
\(1-sR\) from zero to a limit of \(\pi/2\). These are the continued
coherent phases for the right and left poles, with lifted argument
\(\pi+\theta\) for the left-pointing difference. Correct the second
width by the unique factor tending to one that restores the exact
normalization, then rotate the separation through \(-\theta\), continuing
the widths. Both homotopies preserve compact boundary avoidance by the
lower fusion support estimate. Their endpoint is the real coherent
lower product. This proves \eqref{eq:balancing-identity}. Applying that identity after
interchanging the two factors, and using commutativity, gives
\eqref{eq:stability-balance}.
\end{proof}

\subsection{Annihilation and finite generation}

\begin{corollary}\label{cor:stable-indecomposables}
Assume the hypotheses of Theorem~\ref{thm:jacobian-stability}, and let
\(M\) be its bound. Then
\[
       \left(\bigoplus_{m\ge M}\AH_m^0(f)\right)\star
       \left(\bigoplus_{j>0}\AH_j^0(f)\right)=0.
\]
The algebra \(\AH^0(f)\) is finitely generated over \(\Q\) if and only if
\(\AH_M^0(f)=0\).
\end{corollary}
\begin{proof}
Let \(x\in \AH_i^0(f)\) with \(i\ge M\), and let \(y\in \AH_j^0(f)\), where
\(j>0\). Since \(df(0)=0\), the locus \(R_1\) is empty and
\(\AH_1^0(f)=0\). We may therefore assume \(j\ge2\). The maps
\(D_i,\ldots,D_{i+j-2}\) are surjective. Choose
\(\widetilde x\in \AH_{i+j-1}^0(f)\) such that
\[
              D_iD_{i+1}\cdots D_{i+j-2}\widetilde x=x,
\]
where compositions are read from right to left. Repeated application
of \eqref{eq:stability-balance} gives
\[
 x\star y=\widetilde x\star
                (D_1D_2\cdots D_{j-1}y)=0.
\]
This proves the asserted annihilation.

If \(\AH_M^0(f)=0\), stabilization gives \(\AH_m^0(f)=0\) for all \(m\ge M\).
Every \(\AH_m^0(f)\) is finite-dimensional, so \(\AH^0(f)\) is then
finite-dimensional and hence finitely generated. Conversely, if
\(\AH_M^0(f)\ne0\), then \(\AH_m^0(f)\ne0\) for every \(m\ge M\). For
\(n>2(M-1)\), any decomposition \(n=i+j\) with \(i,j>0\) has
\(i\ge M\) or \(j\ge M\), so \(\AH_i^0(f)\star \AH_j^0(f)=0\). Thus the
space of indecomposables
\[
 \left(\bigoplus_{m>0}\AH_m^0(f)\right)\bigg/
      \left(\bigoplus_{m>0}\AH_m^0(f)\right)^2
\]
has a nonzero summand in every sufficiently large degree. A finitely
generated positively graded algebra with degree-zero part \(\Q\)
has finite-dimensional space of indecomposables. This contradiction
proves the converse.
\end{proof}

The annihilation argument uses only eventual surjectivity of the maps
\(D_m\). If \(e=\operatorname{mult}_0(f)\), then \(R_m=\varnothing\)
for \(0<m<e\). Consequently, under the hypotheses of the corollary,
the positive-degree ideal \(I=\bigoplus_{m>0}\AH_m^0(f)\) satisfies
\[
                              I^{\lceil M/e\rceil+1}=0.
\]
Indeed, a product of \(\lceil M/e\rceil\) homogeneous positive-degree
classes has degree at least \(M\), and multiplication by one more
positive-degree class is zero.

\section{Degree-zero multiplication for smooth projective tangent cones}
\label{sec:ordinary-arc}

Assume that the initial homogeneous part \(g=f_e\), of degree
\(e=\operatorname{mult}_0(f)\geq2\), defines a smooth hypersurface in
\(\mathbb P^{N-1}\). This is the semihomogeneous case. Put
\[
 d=N-1,\qquad \Delta=N-e,\qquad
 F=\{v\in\C^N:g(v)=1\},\qquad
 L=\{g=0\}\cap S^{2N-1}.
\]
Use the unit sphere in the definition of \(L\). Positive radial
scaling identifies \(\{g=0\}\setminus\{0\}\) with
\(L\times\R_{>0}\), and \(F\) with the open Milnor page
\(\{g/|g|=1\}\) on the sphere. The germ of \(g\) has an isolated
critical point by the smoothness assumption. Thus \(F\) is
connected, smooth of complex dimension \(d\), and has the homotopy
type of a bouquet of \(d\)-spheres \cite[Theorem~6.5]{Milnor68}.
By Poincar\'e duality
\begin{equation}\label{eq:ordinary-F-degrees}
 H_c^q(F;\Q)=0\quad\text{unless }q=d\text{ or }q=2d,
 \qquad H_c^{2d}(F;\Q)=\Q.
\end{equation}
We use the complex orientation to normalize the last isomorphism.

\begin{theorem}\label{thm:ordinary-arc}
The following statements hold for every semihomogeneous germ as above,
including germs with nonzero terms of degree greater than \(e\).
\begin{enumerate}
\item If \(\Delta\leq0\), then \(\AH_m^0(f)=0\) for every \(m>0\).
\item Suppose \(\Delta>0\). If \(d/(2\Delta)\) is not an integer,
then \(\AH_m^0(f)\star \AH_\ell^0(f)=0\) for all \(m,\ell>0\).
\item Suppose \(b=d/(2\Delta)\) is a positive integer. The only
nonzero multiplication between positive orders is
\[
 \AH_{eb}^0(f)\otimes \AH_{eb}^0(f)\longrightarrow \AH_{2eb}^0(f).
\]
Restriction to the last source-order stratum identifies
\(\AH_{eb}^0(f)\) with \(H_c^d(F;\Q)\). There is a unique
\(\tau\in\ker(D_{2eb-1}:\AH_{2eb}^0(f)\to \AH_{2eb-1}^0(f))\) whose restriction,
after integration over the affine factor, has trace one on \(F\).
Under the preceding identification,
\begin{equation}\label{eq:ordinary-product}
 a\star a'=\left(\int_F a\smile a'\right)\tau
 \qquad(a,a'\in H_c^d(F;\Q)).
\end{equation}
The form in \eqref{eq:ordinary-product} is nonzero.
\end{enumerate}
\end{theorem}

\subsection{The source-order filtration}
For an \(m\)-jet \(\gamma=\sum_{j=1}^m\gamma_jt^j\), set
\(\operatorname{ord}_t\gamma=\min\{j:\gamma_j\ne0\}\).
The closed subsets \(\{\operatorname{ord}_t\gamma\geq a\}\cap R_m\)
give a finite filtration of \(R_m\). Denote its stratum of order exactly
\(a\) by \(S_{m,a}\). It is empty when \(ea>m\).

Suppose \(ea<m\), and write \(v=\gamma_a\).
The first equation is \(g(v)=0\), with \(v\ne0\). For
\(1\leq i\leq m-ea\), the equation at degree \(ea+i\) has the form
\[
 dg_v(\gamma_{a+i})+
 P_i(v,\gamma_{a+1},\ldots,\gamma_{a+i-1})
 =\begin{cases}0&i<m-ea,\\1&i=m-ea,\end{cases}
\]
where \(P_i\) is a polynomial determined by the Taylor coefficients of
\(f\). Smoothness of the projective hypersurface implies \(dg_v\ne0\).
Thus each equation defines an affine hyperplane bundle over the choices
made at the preceding steps. All remaining coefficients are free.
It follows that \(S_{m,a}\) is an iterated affine bundle over
\(\{g=0\}\setminus\{0\}\), of total rank
\[
 N(m-a)-(m-ea)=md-a\Delta.
\]
If \(ea=m\), the stratum is instead the closed subset
\[
 S_{m,a}=F\times\C^{N(m-a)}.
\]
The Thom isomorphisms therefore give
\begin{equation}\label{eq:ordinary-rows}
 H_c^{2md+j}(S_{m,a};\Q)=
 \begin{cases}
 H^{2a\Delta+j-1}(L;\Q)&ea<m,\\
 H_c^{2a\Delta+j}(F;\Q)&ea=m.
 \end{cases}
\end{equation}
An affine bundle here has complex fibers and hence its orientation local
system is trivial.

We give a direct proof of first-page degeneration for this
filtration. For \(N\ge3\) this is the result of
\cite[Theorem~3.6]{DLH}. Write \(Z_{\ge a}\) for the closed stage
of source order at least \(a\). Suppose \(e(a+1)\le m\).
Enlarge \(Z_{\ge a}\) by deleting the equation \(h_{ea+1}=0\).
Its closed subset of order at least \(a+1\) is still \(Z_{\ge a+1}\)
because \(ea+1<e(a+1)\).

On the open stratum of order \(a\), choose a continuous right
inverse to the row \(dg_v\) using a Hermitian metric. Each fresh
coefficient \(\gamma_{a+i}\) is uniquely determined by its kernel
component and the value of \(h_{ea+i}\), once the preceding
coefficients are fixed. The triangular equations thus identify
the enlarged open stratum with \(S_{m,a}\times\C\), with extra
coordinate \(h_{ea+1}\). The original open stratum is its zero
section. Restriction in compactly supported cohomology along
this section is zero by K\"unneth, since the restriction from
\(\C\) to a point is zero. Compare the localization sequences
by closed restriction from the enlarged stage to \(Z_{\ge a}\).
On \(Z_{\ge a+1}\) the vertical arrow is the identity. Naturality
therefore forces the connecting map
\[
  H_c^q(Z_{\ge a+1})\longrightarrow H_c^{q+1}(S_{m,a})
\]
to be zero for every \(q\). If \(e(a+1)>m\), the deeper stage
is empty. Induction now gives additivity of dimensions in each
degree, hence degeneration. In particular,
\begin{equation}\label{eq:ordinary-dimensions}
 \dim \AH_m^0(f)=
 \sum_{1\leq a<m/e}\dim H^{2a\Delta-1}(L;\Q)
 +\begin{cases}
 \dim H_c^{2(m/e)\Delta}(F;\Q)&e\mid m,\\
 0&e\nmid m.
 \end{cases}
\end{equation}
For every decomposition into an earlier open union \(U\) of
strata and its closed complement \(Z\), localization gives short exact
sequences
\begin{equation}\label{eq:ordinary-split-exact}
 0\longrightarrow H_c^q(U;\Q)\longrightarrow H_c^q(R_m;\Q)
 \longrightarrow H_c^q(Z;\Q)\longrightarrow0.
\end{equation}
Indeed localization and the filtrations on
\(U,Z\) imply
\[
 \dim H_c^q(R_m)\leq\dim H_c^q(U)+\dim H_c^q(Z)
 \leq\sum_a\dim H_c^q(S_{m,a}).
\]
The first and last quantities agree by additivity. Thus both
inequalities are equalities in every degree, and both adjacent
connecting maps vanish. We use \eqref{eq:ordinary-split-exact}
without choosing a splitting.

\subsection{Adjacent contact orders}
We study \(D_m\) of Section~\ref{sec:jacobian-stability} on this
filtration. We work with the underlying rational vector spaces.

\begin{lemma}\label{lem:ordinary-D}
Assume \(N\geq3\) and \(\Delta>0\).
For every \(a\geq1\), the map \(D_{ea-1}\) is surjective and
restriction induces an isomorphism
\[
 \ker D_{ea-1}\xrightarrow{\ \sim\ }H_c^{2a\Delta}(F;\Q).
\]
The map \(D_{ea}\) is surjective unless \(2a\Delta=d\).
If neither \(m\) nor \(m+1\) is divisible by \(e\), then \(D_m\)
is an isomorphism.
\end{lemma}
\begin{proof}
Write \(h_j(\gamma)=[t^j]f(\gamma(t))\). The family used to define
\(D_m\) has equations
\(h_j=0\) for \(j<m\), \(h_m=s\), and \(h_{m+1}=1\),
where \(s\) is the parameter. On the part with \(ea<m\), the
triangular equations remain solvable with the same nonzero linear
functional \(dg_v\), for every \(s\), including \(s=0\).
Each exact-order stratum there is a tower of affine bundles over
the product of the punctured cone with the parameter line. The
orientation traces give locally constant compact-support direct
images in every degree. Successive localizations give the same
conclusion for the union. Source substitutions preserve orders,
as does forgetting the free last coefficient on the nonzero
fibers. Thus generization and trace are isomorphisms on the
earlier open parts. This proves the assertion when neither
\(m\) nor \(m+1\) is divisible by \(e\).

When \(m=ea-1\), the central fiber gains one closed stratum with
leading coefficient in \(F\). On the earlier open part, extension
by zero followed by \(D_m\) is an isomorphism onto the target
by naturality of generization. Thus \(D_m\) is surjective, and
its kernel maps isomorphically to the quotient by that open part.
By \eqref{eq:ordinary-split-exact} and the affine trace on the
new closed stratum the quotient is \(H_c^{2a\Delta}(F)\).

When \(m=ea\), the last stratum in the family has base
\[
 \{(v,s)\in(\C^N\setminus\{0\})\times\C:g(v)=s\}.
\]
Its next equation is
\[
 dg_v(\gamma_{a+1})+
 \begin{cases}f_{e+1}(v)&a=1,\\0&a>1\end{cases}=1.
\]
The differential \(dg_v\) is nonzero on this base. After its affine
trace, the target of the last-stratum map is
\(H_c^{2a\Delta}(F)\). By \eqref{eq:ordinary-F-degrees}, it vanishes
unless \(2a\Delta=d\) or \(2a\Delta=2d\).
In degree \(2d\) the map is surjective. A submersion chart for
\(g\) at a nonzero smooth point of \(g^{-1}(0)\) supplies a
product of open disks over a small parameter disk. The compact
orientation class in the fiber varies constantly in this product.
By naturality for open extension its image on the central fiber
generizes to a class of trace one on a nearby fiber. Source
scaling identifies the latter with the connected fiber \(F\)
and preserves its orientation. Finally generization and the
affine traces commute with the localization maps of the earlier
open parts and the last closed strata. The two short exact
sequences \eqref{eq:ordinary-split-exact} therefore imply
surjectivity on the whole group in the asserted cases.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ordinary-arc}]
If \(\Delta\leq0\), every degree occurring in
\eqref{eq:ordinary-rows} with \(j=0\) is negative, except possibly
\(H_c^0(F)\), which is zero because \(F\) is connected and noncompact.
The filtration gives \(\AH_m^0(f)=0\), including for \(N=2\).

Assume \(\Delta>0\), so \(N\geq3\).
If \(d/(2\Delta)\) is not an integer, every \(D_m\) is surjective by
Lemma~\ref{lem:ordinary-D}. Hence any positive-order class has lifts
through arbitrarily many consecutive maps \(D_m\).
The balancing identity of Theorem~\ref{thm:contact-balancing} moves these
maps from one factor to the other. It reduces every positive-order
product to one with a factor in \(\AH_1^0(f)=0\). All such products vanish.

Now suppose \(b=d/(2\Delta)\) is an integer.
The compact Milnor page has boundary \(L\) and interior
diffeomorphic to \(F\). Its exact sequence with its boundary,
together with \eqref{eq:ordinary-F-degrees} and the bouquet
description, gives \(H^q(L)=0\) for \(0<q<d-1\).
For \(1\le a<b\) we have \(0<2a\Delta-1<d-1\), so the link
terms in \eqref{eq:ordinary-rows} vanish. The terminal terms in
this range vanish by \eqref{eq:ordinary-F-degrees}.
It follows that \(\AH_m^0(f)=0\) for \(m<eb\), and that restriction gives
\(\AH_{eb}^0(f)=H_c^d(F)\). All maps above this order are surjective by
Lemma~\ref{lem:ordinary-D}. Thus every class of order greater than
\(eb\) has arbitrarily long inverse lifts and annihilates every
positive-order class by balancing.
For \(a,a'\in \AH_{eb}^0(f)\), balancing also gives
\[
 D_{2eb-1}(a\star a')=(D_{eb-1}a)\star a'=0.
\]
The kernel in question restricts isomorphically to
\(H_c^{4b\Delta}(F)=H_c^{2d}(F)=\Q\).
Proposition~\ref{prop:deep-cup} identifies the restriction of the product
with \(a\smile a'\), proving \eqref{eq:ordinary-product} and the
uniqueness of \(\tau\).
Finally \(d=2b\Delta\) is even. We recall why the cup pairing
is nonzero. Work first in a Milnor ball for \(g\), with a fixed
small regular value \(c\ne0\). For \(e>2\) take the perturbation
\(g_\epsilon=g+\epsilon\sum_i x_i^2\) with sufficiently small
\(\epsilon\ne0\). For \(e=2\) take \(g_\epsilon=g\).
In both cases the origin is a holomorphic Morse point. In Morse
coordinates a nearby positive regular fiber contains the real
sphere \(\sum_i x_i^2=c'\), \(x_i\in\R\), for \(c'>0\)
sufficiently small. Its normal bundle in the fiber is the image
of its tangent bundle under the complex structure. Interlacing
a tangent frame and its complex multiples gives self-intersection
\[
                  (-1)^{d(d-1)/2}\chi(S^d)=2(-1)^{d(d-1)/2}.
\]
The critical values are finite since the highest homogeneous
parts of the partial derivatives have no common projective zero.
Thus \(c'\) can be joined to \(c\) through small regular values.
The boundary of the ball remains transverse over this disk for
all sufficiently small perturbations, and \(c\) remains regular
while the perturbation is removed, by compactness. Transport in
these proper submersions with boundary, then scaling the fiber
of \(g\) at \(c\) into \(F\), preserves the self-intersection.
The compactly supported dual class of the transported sphere
therefore has nonzero square.
\end{proof}

For completeness, \eqref{eq:ordinary-dimensions} makes the eventual
rank explicit when \(\Delta>0\). For all sufficiently large \(m\),
\begin{equation}\label{eq:ordinary-stable-rank}
 \dim \AH_m^0(f)=\sum_{a\geq1}\dim H^{2a\Delta-1}(L;\Q).
\end{equation}
This is a finite sum because \(L\) has dimension \(2d-1\).
If the sum is zero, every \(\AH_m^0(f)\) is zero. In fact, a nonzero terminal
term would require \(2a\Delta=d\) or \(2a\Delta=2d\), and either
condition would make \(2a'\Delta=2d\) for some integer \(a'>0\).
Then the nonzero top group \(H^{2d-1}(L;\Q)\) would occur in the sum,
a contradiction. If the sum is positive, the stable groups provide
indecomposables in arbitrarily large orders by
Corollary~\ref{cor:stable-indecomposables}. Its discrepancy hypothesis
holds here. Blowing up the origin resolves the zero divisor
since the projective tangent cone is smooth. The initial partial
derivatives of \(g\) have no common projective zero, so the same
blowup principalizes \(J_f\) with order \(e-1\) and also resolves
the maximal ideal. The exceptional divisor has
\(a=\nu-e=N-e=\Delta>0\).
Thus in this family
\(\AH^0(f)\) is finitely generated if and only if \(\AH^0(f)=\Q\).

\section{Examples}\label{sec:examples}

We first compute fusion and the BV bracket at a smooth point.
Three examples illustrate how the choice of resolution affects
the first page of the spectral sequence. We then calculate several
degree-zero products and examine the role of the markings in
Section~\ref{sec:marked-angular-basis}. Section~\ref{sec:plane-cusp}
gives the full calculation for the plane cusp.
Unless a Tate twist is displayed, we identify cohomology groups as
rational vector spaces. An affine factor of dimension \(a\) contributes
the twist \((-a)\) under the trace of \eqref{eq:dr-affine-trace}.

\begin{example}[A smooth germ and a nonzero BV bracket]\label{ex:smooth-bv}
The finite-jet construction also applies to the smooth germ
\(f=x_1\) on \(\C^N\). Put \(d=N-1\). Its contact loci are
\[
 R_m\simeq\A^{md},\qquad
 X_m\simeq\mathbb G_m\times\A^{md}.
\]
Let \(e_m\in\AH_m^0(f)=\Q(-md)\) be the complex-oriented class
of trace one. The source action is trivial on this one-dimensional
cohomology group, and
\begin{equation}\label{eq:smooth-restricted-product}
 e_m\star e_\ell=e_{m+\ell}.
\end{equation}
Indeed, for \(n=m+\ell\), the first component of the principal-parts
map is an isomorphism on the \(n\) coefficient variables normal to
the input affine spaces. The outgoing equations prescribe all these
variables. Their unique solution is obtained by taking the partial fractions of
\(1/(T^m(T-L)^\ell)\). After division by the prescribed scale powers,
the top input coefficients are \(1\), and every lower input coefficient
tends to \(0\) as \(L\to\infty\). Thus the solution lies in the chosen
small normal disks for large \(L\). It is transverse and has local
degree \(+1\), because the normal map is complex linear and invertible.
The remaining coordinate blocks supply the complex-oriented affine
traces. This proves \eqref{eq:smooth-restricted-product}.

Writing \(z^m=e_m\), the unrestricted algebra is therefore
\begin{equation}\label{eq:smooth-unrestricted-algebra}
 \UAH^*(f)=\Q1\oplus z\Q[z]\oplus\vartheta z\Q[z],
 \qquad |z|=0,\quad |\vartheta|=1,
 \quad\vartheta^2=0.
\end{equation}
Here \(z\) has contact order \(1\), and \(\vartheta z^m\) has
contact order \(m\). The symbol \(\vartheta\) alone is not an
order-zero class. The mixed Hodge structures on \(z^m\) and
\(\vartheta z^m\) are respectively \(\Q(-md)\) and
\(\Q(-md-1)\). The circle operator and its bracket are
\[
 \Delta(z^m)=0,\qquad
 \Delta(\vartheta z^m)=m z^m,\qquad
 \{\vartheta z^m,\vartheta z^\ell\}
       =(m-\ell)\vartheta z^{m+\ell}.
\]
Thus the source-circle operator is not a derivation of fusion, and its
BV bracket is nonzero. No choice of theta basis enters this calculation.
\end{example}

\subsection{Degeneration and the choice of filtration}

\begin{example}[A monomial with equal multiplicities]\label{ex:deg-toric}
Take \(f=(x_1\cdots x_N)^s\), with \(s\ge1\),
and a toric \(m\)-separating resolution. A divisor with primitive
ray \(v=(v_1,\ldots,v_N)\) has
\[
 N_v=s\sum_{\alpha=1}^N v_\alpha,
 \qquad \nu_v=\sum_{\alpha=1}^N v_\alpha.
\]
Thus \(\nu_v=N_v/s\). Each open divisor stratum over the center
is a \(d\)-dimensional torus. Its angular cover is obtained by taking
a root of a character times a nonzero constant. Diagonalizing the
character on the lattice exhibits this cover as a finite disjoint
union of \(d\)-dimensional tori.
Corollary~\ref{deg:cor:proportional} applies to the restricted sequence,
and Corollary~\ref{deg:cor:unrestricted} gives degeneration of the
unrestricted sequence. Its angular terms are the underlying toric
strata, with the exterior factor of
Theorem~\ref{thm:unrestricted-spectral}.
\end{example}

\begin{example}[A centered filtration for a nonessential arrangement]\label{ex:deg-nonessential}
With \(f=x\) on \(\C^2\)
and \(m=2\), one has \(R_2=\mathbb{A}^2\), with coordinates \(y_1,y_2\).
To resolve the center we blow up the origin, an extra step
for this arrangement. Blowing up the intersection of the two
boundary components then gives the two pieces
\[
 \{y_1=0\}\cong\mathbb{A}^1,\qquad
 \{y_1\ne0\}\cong\C^\times\times\mathbb{A}^1.
\]
Its connecting map
\(H_c^2(\mathbb{A}^1)\to H_c^3(\C^\times\times\mathbb{A}^1)\)
is an isomorphism since the neighboring terms
\(H_c^2(\mathbb{A}^2)\) and \(H_c^3(\mathbb{A}^2)\) in
localization are zero. Thus this centered resolution filtration does
not degenerate at \(E_1\). Source rotation acts trivially on the
cohomology of these two pieces. The connecting map therefore remains
nonzero after taking invariants, and its two angular copies give
nonzero differentials in the unrestricted sequence as well.
\end{example}

\begin{example}[The cusp and the divisor-by-divisor filtration]\label{ex:deg-cusp}
Take \(f=y^2-x^3\) and \(m=6\). In the minimal embedded
resolution the first two exceptional curves and the strict
transform meet the third exceptional curve at three distinct points.
The three exceptional components have numerical data
\[
                    (N_i,\nu_i)=(2,2),(3,3),(6,5).
\]
The smallest sum at a crossing is \(6+1>6\), so this is a \(6\)-separating resolution. The first
two angular covers are respectively two and three copies of
\(\mathbb A^1\). The angular cover of the
third component is a genus-one curve with six points removed.
Indeed, its degree-six cover of a three-punctured projective
line has \(2\), \(3\), and \(1\) punctures above the three
missing points. The single puncture over the strict transform
implies connectedness. The Euler characteristic of the cover is
\(6(2-3)=-6\), so its genus is one.
Formula~\eqref{deg:eq:normalized-first-page} therefore gives
\begin{equation}\label{deg:eq:cusp-first-page}
 \sum_p\dim E_1^{p,j-p}(6)=
 \begin{cases}
 5,&j=2,\\
 7,&j=3,\\
 1,&j=4,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
On the other hand, the jet equations are
\(x_1=y_1=y_2=0\) and \(y_3^2-x_2^3=1\). The remaining
seven coefficients are free. Thus
\[
 R_6\cong F\times\mathbb{A}^7,
 \qquad F=\{(x,y)\in\C^2:y^2-x^3=1\}.
\]
The curve \(F\) has genus one and one puncture. Hence
\[
 \dim\AH_6^3(f)=2,
 \qquad\dim\AH_6^4(f)=1,
 \qquad\AH_6^j(f)=0\quad(j\ne3,4).
\]
The first page has total rank \(13\), and the abutment has
total rank \(3\). Thus the raw resolution spectral sequence
does not degenerate at \(E_1\). Its five classes in degree
\(2\) have the same normalized Hodge weight, namely \(2\),
as the five puncture classes in degree \(3\). Accordingly,
the disjoint-weight hypothesis of
Proposition~\ref{deg:prop:weights} does not hold.

The unrestricted sequence also does not degenerate for this filtration.
Taking deck invariants replaces the first two angular covers by
\(\mathbb A^1\), and the third by a three-punctured projective line.
The invariant restricted first page thus has total ranks \(2,2,1\)
in degrees \(2,3,4\), respectively. Source rotation has no invariants
on \(H_c^1(F)\) and fixes \(H_c^2(F)\). Hence the invariant abutment
has rank one in degree \(4\) only. Formula
\eqref{eq:unrestricted-spectral} gives unrestricted first-page ranks
\(2,4,3,1\) in degrees \(2,3,4,5\), whereas its abutment has rank
one in each of degrees \(4,5\). The complete unrestricted cusp
multiplication and BV operator are computed in
Example~\ref{ex:cusp-unrestricted}.
\end{example}

\subsection{Products from the leading homogeneous fiber}

\begin{example}[The quadratic surface singularity]\label{ex:quadratic-product}
Take \(N=3\) and \(f=Q=x_1^2+x_2^2+x_3^2\).
The ordinary blowup of zero resolves \((f)\), \(J_f\), and the maximal ideal of the origin. Its exceptional
divisor has \((N_1,\nu_1,\eta_1)=(2,3,1)\), so \(E=2\) and \(M=5\).
We compute the groups and the map \(D_4\), and then the product. Put
\(U=\{Q=0\}\setminus\{0\}\) and \(F=\{Q=1\}\).
The quadratic cone \(Q^{-1}(0)\) is isomorphic to the quotient
\(\C^2/\{\pm1\}\). Hence
\(U\) is homeomorphic to \(\mathbb R_{>0}\times\mathbb{RP}^3\).
In particular \(H_c^2(U)=H_c^3(U)=0\), while \(H_c^4(U)=\Q(-2)\).
Also \(F\) is a connected smooth complex surface, so \(H_c^4(F)=\Q(-2)\).

Write a centered jet as \(\gamma(t)=\sum_j v_jt^j\), with
\(v_j\in\C^3\). On the open subset \(v_1\ne0\) of \(R_4\),
the equations are
\[
 Q(v_1)=0,\qquad 2v_1\cdot v_2=0,\qquad
                  2v_1\cdot v_3+Q(v_2)=1.
\]
The first identifies \(v_1\) with a point of \(U\). The second
and third each eliminate one coordinate, and \(v_4\) is free. This
open subset is therefore a tower of affine bundles of total rank seven
over \(U\). Its groups in degrees 16 and 17 are therefore zero.
The closed locus \(v_1=0\) is \(F\times\C^6\), with \(v_2\in F\).
Localization gives \( \AH_4^0(f)=\Q(-8)\).

In \(R_5\) the open locus \(v_1\ne0\) has affine rank nine over \(U\).
Its groups in degrees 20 and 21 are zero.
On the closed locus \(v_1=0\) the equations are
\[
 Q(v_2)=0,\qquad 2v_2\cdot v_3=1 .
\]
Thus \(v_2\in U\), the choices of \(v_3\) have affine rank two, and
\(v_4,v_5\) are free. Restriction gives
\( \AH_5^0(f)\simeq H_c^4(U)(-8)=\Q(-10)\).

The same equations determine \(D_4\), including its scalar.
Orient the top compactly supported cohomology of each connected smooth
fiber by its complex orientation. In
\(\mathcal Z_4\), the open locus \(v_1\ne0\) still has affine rank nine
over \(U\times\C\) and has zero fiber groups in degrees 20 and 21.
The closed locus \(v_1=0\) has relative affine rank eight over the
family \(q=Q:\C^3\setminus\{0\}\to\C\), now with \(Q(v_2)=b\) and
\(2v_2\cdot v_3=1\). The restriction of \(Q\) to \(\C^3\setminus\{0\}\) is smooth
of relative dimension two and has connected nonempty fibers. Its
relative orientation trace therefore gives
\(R^4 q_!\Q\simeq\Q(-2)\) on the whole line, as one sees on each stalk.
Hence \(D_4\) identifies the orientation generators. Together with
Theorem~\ref{thm:jacobian-stability}, this yields
\[
                     \AH_m^0(f)=\Q(-2m)\qquad(m\ge4).
\]

For the smaller orders we find
\(\AH_1^0(f)=\AH_3^0(f)=0\) and \(\AH_2^0(f)=\Q(-4)\).
Indeed,
\(R_3\) is an affine bundle of rank five over \(U\), given by
\(Q(v_1)=0\) and \(2v_1\cdot v_2=1\), with \(v_3\) free.
Thus \(H_c^{12}(R_3)=H_c^2(U)(-5)=0\).
At order two one has \(R_2=F\times\C^3\). The smooth projective
completion of \(F\) is \(\mathbb P^1\times\mathbb P^1\), with a
smooth \((1,1)\)-conic at infinity. Restriction to this conic
on \(H^2\) is the sum of the two coordinates. Localization gives
\[
  H_c^2(F)=\ker\bigl(\Q(-1)^2\longrightarrow\Q(-1)\bigr)=\Q(-1),
  \qquad \AH_2^0(f)=H_c^2(F)(-3).
\]

Let \(a\in \AH_2^0(f)\) correspond to the compact Poincar\'e dual of the real
vanishing sphere \(S^2=F\cap\R^3\), and let \(\tau_4\in \AH_4^0(f)\) have
trace one under \(\rho_2:\AH_4^0(f)\to H_c^4(F)\). The complex structure
identifies the normal bundle of this sphere with its tangent bundle.
Relative to the complex orientation of the surface, this identification
reverses the normal orientation. Its Euler number is therefore
\(-\chi(S^2)=-2\). Proposition~\ref{prop:deep-cup} gives
\begin{equation}\label{eq:node-square}
                         a\star a=-2\tau_4.
\end{equation}
By Theorem~\ref{thm:ordinary-arc} with \(e=2\) and \(\Delta=1\),
every other pair of positive orders has zero product in \(\AH^0(f)\).
The nonzero groups in all orders \(m\ge4\) and
Corollary~\ref{cor:stable-indecomposables} show that \(\AH^0(f)\) is not
finitely generated.
\end{example}

\begin{example}[A cubic fourfold fiber]\label{ex:cubic-product}
Let \(f=x_1^3+\cdots+x_5^3\), and put \(F=\{f=1\}\).
Here \(d=4\), \(e=3\), \(\Delta=2\), and
\(R_3=F\times\C^{10}\). Affine trace and Poincar\'e duality give
\[
 \AH_3^0(f)=H_c^4(F;\Q)=H_4(F;\Q).
\]
Let \(\omega=e^{2\pi\mathrm i/3}\), and let \(u_i\) multiply the
\(i\)-th coordinate by \(\omega\). Orient the real simplex
\[
 \mathcal D=\{x_i\geq0:\textstyle\sum_{i=1}^5x_i^3=1\}
\]
by the ordered coordinates. Its boundary faces are fixed by the
corresponding \(u_i\), so
\(P=(1-u_1)\cdots(1-u_5)\mathcal D\) is a cycle.
The Pham basis consists of the 32 cycles
\[
 u_1^{\epsilon_1}\cdots u_5^{\epsilon_5}P,
 \qquad \epsilon_i\in\{0,1\},
\]
in \(H_4(F;\Z)\), cf.~\cite[Proposition~2.1]{LooijengaFermat}.
To verify this precise choice, put \(w_i=x_i^3\) and
\[
 r_i=\frac{\max(0,\Re w_i)}{\sum_j\max(0,\Re w_j)} .
\]
The denominator is at least one, since \(\sum_i w_i=1\).
The segment from \(w_i\) to \(r_i\) lifts to
\[
 x_i(t)=x_i\big(1-t+t r_i/w_i\big)^{1/3}\quad (0\le t\le1)
\]
for \(w_i\ne0\), using the continuous root on the closed right
half-plane. Put \(x_i(t)=0\) if \(w_i=0\). This is continuous
since \(r_i\le|w_i|\). It gives an equivariant deformation
retraction onto the join of five copies of \(\mu_3\), the union
of the translates of \(\mathcal D\). Its fourth homology is
\(\bigotimes_{i=1}^5\widetilde H_0(\mu_3;\Z)\).
Under the join identification the cycles above are tensor products
of the two successive differences of the three points in each factor.
In particular, \(\dim\AH_3^0(f)=32\).

We compute the rank of the intersection form explicitly.
Let
\[
 Y=\{x_1^3+\cdots+x_5^3=w^3\}\subset\mathbb P^5,
 \qquad X=Y\cap\{w=0\}.
\]
Both hypersurfaces are smooth and \(F=Y\setminus X\).
The homology sequence with the Thom isomorphism for \(X\subset Y\)
gives
\begin{equation}\label{eq:cubic-intersection-sequence}
 0\longrightarrow H_3(X;\Q)\longrightarrow H_4(F;\Q)
 \longrightarrow H_4(Y;\Q)\longrightarrow H_2(X;\Q).
\end{equation}
The initial zero follows from \(H_5(Y;\Q)=0\).
If \(h\) denotes the hyperplane class, the tangent bundle sequences give
\[
 c(TY)=\frac{(1+h)^6}{1+3h},\qquad
 c(TX)=\frac{(1+h)^5}{1+3h}.
\]
Their top Chern numbers are \(\chi(Y)=27\) and \(\chi(X)=-6\).
The Lefschetz hyperplane theorem and Poincar\'e duality then give
\(b_4(Y)=23\), \(b_3(X)=10\), and \(b_2(X)=1\).
The last map in \eqref{eq:cubic-intersection-sequence} is surjective since
a linear section has nonzero intersection with \(X\).
Its kernel is the orthogonal complement of \(h^2\) in \(H_4(Y;\Q)\),
which has dimension \(22\). The intersection form is nondegenerate
there because \(h^2\cdot h^2=3\ne0\).
Compact cycles in \(F\) have the same intersection numbers when viewed
in \(Y\). Thus the form on \(H_4(F;\Q)\) has rank \(22\), and its
radical is the ten-dimensional image of \(H_3(X;\Q)\).

By Theorem~\ref{thm:ordinary-arc}, there is a unique
\(\tau_6\in\ker D_5\subset \AH_6^0(f)\) restricting to the trace-one class
in \(H_c^8(F;\Q)\). In degree zero the multiplication between
positive orders is
\[
 a\star b=(a\cdot b)\tau_6\quad(a,b\in \AH_3^0(f)),
 \qquad \AH_m^0(f)\star \AH_\ell^0(f)=0\quad\text{if }(m,\ell)\ne(3,3).
\]
Here \(a\cdot b\) denotes the intersection pairing under the preceding
identification with \(H_4(F;\Q)\).

The same rank and radical dimension hold whenever the cubic
initial form \(g\) defines a smooth projective hypersurface in
\(\mathbb P^4\). Join the Fermat form to \(g\) by a smooth path
of cubic forms \(g_t\) avoiding the discriminant. Such a path exists
since a complex line through the two forms meets the discriminant
in finitely many points. The projective pairs
\[
  Y_t=\{g_t(x)=w^3\},\qquad X_t=Y_t\cap\{w=0\}
\]
form smooth proper families over the path. A lift of the time
vector field on the total space of \(X_t\) extends to a lift on
the total space of \(Y_t\) by a partition of unity. Its flow
identifies the oriented pairs and hence the intersection forms on
their complements. Theorem~\ref{thm:ordinary-arc} gives the same
product formula for every germ with initial form \(g\).
\end{example}

\subsection{Boundary maps and a surface product}
\label{subsec:coefficient-boundary}
We give a local degree calculation for the boundary map used in
Example~\ref{ex:D4}.
\begin{lemma}\label{lem:coefficient-boundary}
Fix integers \(K\ge r\ge1\), a point \(a\in\C^r\) and
a polynomial map \(s_v:\C^K\to\C^r\) depending polynomially on
\(v\in\C\). Put \(k=K-r\) and set
\[
 W=\{(v,w):s_v(w)=a\},\qquad Y=\{w:s_0(w)=a\}.
\]
Assume that \(W\cap\{v\ne0\}\) is isomorphic over \(\C^*\) to
\(\C^*\times\C^k\), and that the isomorphism is obtained by solving
\(r\) coordinate equations with nonzero complex Jacobian. Affine trace
and the generator of \(H_c^1(\C^*;\Q)\) given by the image of
\(1\in H_c^0(\{0\};\Q)\) in the localization sequence for
\(\{0\}\subset\C\) identify the boundary homomorphism with a linear functional
\[
 \partial:H_c^{2k}(Y;\Q)\longrightarrow
 H_c^{2k+1}(W\setminus Y;\Q)=\Q.
\]
For \(\eta\in H_c^{2k}(Y;\Q)\), let \(C\) be a finite relative
\(2r\)-cycle in \((\C^K,\C^K\setminus Y)\) representing its
Alexander dual. Then
\begin{equation}\label{eq:coefficient-boundary-degree}
 \partial\eta=
 \deg_a((s_0)_\#C).
\end{equation}
The degree on the right is the coefficient of the positively oriented
generator of \(H_{2r}(\C^r,\C^r\setminus\{a\};\Q)\).
In particular, \(\partial=0\) if arbitrarily close to \(a\) there are
points outside \(s_0(\C^K)\).
\end{lemma}
\begin{proof}
Choose an open disk \(D\) about zero and a finite union \(U\)
of open balls in \(\C^K\) containing the support of \(\partial C\)
such that \(s_v(U)\) misses \(a\) for every \(v\in D\).
This is possible by compactness. Put \(Z=\C^K\setminus U\).
By Alexander duality \(C\) defines a class
\(\bar\eta\in H_c^{2k}(Z)\). Its restriction to each closed fiber
\(s_v^{-1}(a)\subset Z\) is the dual of the same chain \(C\).
At \(v=0\) this gives \(\eta\).

Write \(D^*=D\setminus\{0\}\) and \(W_D=W\cap(D\times\C^K)\).
Apply localization to the proper inclusion
\(W_D\hookrightarrow D\times Z\) over \(D\).
The connecting class on \(D^*\times Z\) is
\(\partial_D(1)\boxtimes\bar\eta\), where \(\partial_D\)
is the connecting map for \(0\in D\). Its restriction to
\(W_{D^*}\) gives the boundary of \(\eta\) there. Under
\(W_{D^*}\simeq D^*\times\C^k\) the affine trace multiplies
\(\partial_D(1)\) by the trace of \(\bar\eta\) on any fiber.
Indeed, represent \(\partial_D(1)\) on a compact annulus
relative to its boundary and apply the projection formula on
that annulus. The restriction of \(W_D\to Z\) over the compact
annulus is proper.
The fiber trace is \(\deg_a((s_v)_\# C)\) since the solved
coordinates have positive real normal Jacobian. This degree
equals \(\deg_a((s_0)_\# C)\) by the homotopy in \(D\).
Extension by zero from \(D^*\) sends \(\partial_D(1)\) to the
generator in the statement, proving
\eqref{eq:coefficient-boundary-degree}.
For the last assertion, fix \(C\) and choose a point \(a'\) outside
\(s_0(\C^K)\), in a ball about \(a\)
disjoint from \(s_0(\partial C)\). Degree is unchanged when the target
moves from \(a\) to \(a'\), and is zero at \(a'\).
\end{proof}

\begin{example}[The orders \(4,6,10\) for a \(D_4\) surface]\label{ex:D4}
Let
\[
 f=x^2+y^3+z^3,\qquad F=\{f=1\},\qquad \AH_m^0(f)=H_c^{4m}(R_m;\Q).
\]
For \(\gamma=(x(t),y(t),z(t))\), write
\(x(t)=\sum_jx_jt^j\), and similarly for \(y,z\). Define its
weighted order by
\[
 \sigma(\gamma)=\min\{2\operatorname{ord}_t x,
                         3\operatorname{ord}_t y,
                         3\operatorname{ord}_t z\}.
\]
The conditions \(\sigma\geq s\) define closed subsets and therefore a
finite filtration. A stratum with \(\sigma<m\) has a nonzero leading
coefficient on the zero set of the sum of its active monomials, namely
those for which the corresponding exponent divides \(\sigma\).
The later equations solve successively for one coefficient because a
partial derivative at that leading point is nonzero.
Writing
\[
 B(s)=\lfloor s/2\rfloor+2\lfloor s/3\rfloor-s,
\]
one finds an affine bundle of rank \(2m-B(s)\) over that punctured
leading cone. To check the rank, the number of coefficient variables
at or above the weighted order is
\(3m-\lfloor s/2\rfloor-2\lfloor s/3\rfloor+q\), where \(q\)
is the number of active variables. Remove the \(q\) leading variables
and the \(m-s\) later equations. If \(L_s\) denotes the link of the
leading cone, the stratum contributes
\begin{equation}\label{eq:D4-stratum-groups}
 H^{2B(s)+j-1}(L_s;\Q)
 \quad\text{in degree }4m+j.
\end{equation}
At \(s=m\) the corresponding group is
\(H_c^{2B(m)+j}(\{f|_{I_m}=1\};\Q)\), where \(I_m\) is the set
of variables whose exponent divides \(m\).

The first nonempty stratum is \(\sigma=3\).
Let \(\xi\) range over the three roots of \(\xi^3=-1\). Its three
components have
\(x_1=0\), \(y_1=v\ne0\), and \(z_1=\xi v\).
Put \(h_j=[t^j](x(t)^2+y(t)^3+z(t)^3)\).
For each \(\xi\), the remaining equations are
\[
 s_v=(h_4,\ldots,h_m)=(0,\ldots,0,1)
\]
on the \(3m-3\) variables
\((x_2,\ldots,x_m,y_2,\ldots,y_m,z_2,\ldots,z_m)\).
For \(v\ne0\), the coefficient of \(z_{j-2}\) in \(h_j\) is
\(3\xi^2v^2\). Successive solution for
\(z_2,\ldots,z_{m-2}\) gives \(\C^*\times\C^{2m}\).
Let \(Y_m\) be the complementary closed subset \(\sigma>3\).
Localization gives
\begin{equation}\label{eq:D4-first-localization}
 \AH_m^0(f)=\ker\left(H_c^{4m}(Y_m;\Q)
                 \xrightarrow{\partial}\Q^3\right),
\end{equation}
since \(H_c^{4m}(\C^*\times\C^{2m})=0\).
For each \(\xi\), the closed subvariety
\(W_\xi=R_m\cap\{z_1=\xi y_1\}\) has central fiber \(Y_m\),
and its complement of \(Y_m\) is the \(\xi\)-th open component.
Naturality of localization for \(W_\xi\subset R_m\) identifies the
\(\xi\)-coordinate of \(\partial\) with the boundary map for
\(Y_m\subset W_\xi\). The three coordinates are therefore the degrees in
\eqref{eq:coefficient-boundary-degree} for the three choices of \(\xi\).

For \(m=4\), the set \(Y_4\) is
\(\{x_2=1,-1\}\times\C^8\), and \(s_0=x_2^2\).
Both roots have complex local degree one. Thus the boundary sends
\((c_+,c_-)\) to \((c_++c_-,c_++c_-,c_++c_-)\), and
\begin{equation}\label{eq:D4-A4}
 \AH_4^0(f)=\{(c_+,c_-)\in\Q^2:c_++c_-=0\}.
\end{equation}
Let \(\alpha\) be its element \((1,-1)\).
For \(m=6\) and \(m=10\), the first two components of \(s_0\) are
\(x_2^2\) and \(2x_2x_3\). Their joint image misses every point
\((0,\eta)\) with \(\eta\ne0\).
Lemma~\ref{lem:coefficient-boundary} therefore
makes every coordinate of \(\partial\) zero in these two cases.

At order six, the closed subset \(Y_6\) has equations
\(x_2=0\) and
\(x_3^2+y_2^3+z_2^3=1\), with eleven free coefficients. Hence
\begin{equation}\label{eq:D4-A6}
 \AH_6^0(f)=H_c^{24}(F\times\C^{11};\Q)=H_c^2(F;\Q).
\end{equation}
At order ten, the only further stratum before \(\sigma>6\) has
\(\sigma=6\). Its leading zero cone is the \(D_4\) surface cone,
whose link \(L_6\) is a rational homology three-sphere.
Indeed, the join construction of Example~\ref{ex:cubic-product}
with exponents \(2,3,3\) gives the four eigenvalues
\(-\omega^2,-1,-1,-\omega\) of monodromy on \(H^2(F;\C)\),
where \(\omega=e^{2\pi\mathrm i/3}\). The other reduced
cohomology groups vanish. Scaling with weights \(3,2,2\)
identifies the complement of the zero fiber up to homotopy
both with \(S^5\setminus L_6\) and with the mapping torus of
\((x,y,z)\mapsto(-x,\omega y,\omega z)\) on \(F\).
None of the four eigenvalues is one, so the Wang sequence and
Alexander duality give \(H^1(L_6;\Q)=H^2(L_6;\Q)=0\).
Since \(B(6)=1\), these are exactly the
stratum groups in degrees \(40,41\).
Localization therefore identifies \(\AH_{10}^0(f)\) with
\(H_c^{40}(\{\sigma>6\}\cap R_{10};\Q)\).

This last closed subset is the union of three varieties \(Z_\xi\),
with equations
\begin{equation}\label{eq:D4-tail}
 \begin{gathered}
 x_j=0\quad(j<5),\qquad y_j=z_j=0\quad(j<3),\\
 z_3=\xi y_3,\qquad
 x_5^2+3y_3^2(y_4+\xi^2z_4)=1.
 \end{gathered}
\end{equation}
Indeed, after imposing \(\sigma>6\), the coefficient at degree eight
forces \(x_4=0\), that at degree nine factors as
\(y_3^3+z_3^3=0\), and that at degree ten is the last displayed equation.
Each \(Z_\xi\) is smooth of dimension twenty. Smoothness follows
because, on its defining hypersurface, simultaneous vanishing of the
partial derivatives would force \(x_5=y_3=0\), contrary to its equation.
The open subset \(y_3\ne0\) is irreducible, since one can solve for
\(y_4\), and it is dense. Distinct \(Z_\xi\) intersect only where
\(y_3=z_3=0\), a subset of dimension nineteen.
Top compact cohomology consequently has one trace coordinate on each
irreducible component. We obtain an isomorphism
\begin{equation}\label{eq:D4-A10}
 (q_\xi)_\xi:\AH_{10}^0(f)\xrightarrow{\ \sim\ }\Q^3,
 \qquad q_\xi(\eta)=\int_{Z_\xi}\eta|_{Z_\xi}.
\end{equation}
In particular, \(q_\xi\) uses the entire component, including
the locus \(y_3=0\).

\smallskip\noindent\emph{The product in orders four and six.}
For \(\xi^3=-1\), let
\(L_{\pm,\xi}=\{x=\pm1,\ z=\xi y\}\subset F\).
For every \(\beta\in \AH_6^0(f)=H_c^2(F;\Q)\),
\begin{equation}\label{eq:D4-product}
 q_\xi(\alpha\star\beta)
 =\int_{L_{+,\xi}}\beta-\int_{L_{-,\xi}}\beta
 =2\int_{L_{+,\xi}}\beta.
\end{equation}
The image of \(\AH_4^0(f)\otimes \AH_6^0(f)\to \AH_{10}^0(f)\), under
\eqref{eq:D4-A10}, is the plane \(\sum_\xi q_\xi=0\).
We compute the restriction to \(Z_\xi\) by pulling it back under the
linear isomorphism of principal parts.
Use poles \(0,1\), a positive number \(c\) tending to zero, and widths
\[
 \epsilon_A=c^{1/4}e^{-6\pi\mathrm i/4},\qquad
 \epsilon_B=c^{1/6}.
\]
These are obtained from the fusion centers \(0,L\) by setting
\(c=L^{-10}\) and replacing the rational coordinate by its quotient
by \(L\). Scale the resulting \(x\)-coordinate by \(c^{-1/2}\)
and its \(y,z\)-coordinates by \(c^{-1/3}\). Since \(f\) is weighted
homogeneous, this changes the outgoing coefficient from \(c\) to one.

On bounded sets of input coefficients, the normalized contributions
of the \(x\)-terms of pole order greater than two at the first pole
or greater than three at the second tend to zero.
Setting the first four moments of this coordinate to zero leaves, in the
limit, the rational function
\[
 \frac{X}{T^2(T-1)^3}.
\]
Its leading coefficients at the two input poles are both \(X\),
because \(\epsilon_A^2=-c^{1/2}\) and
\(\epsilon_B^3=c^{1/2}\). Its fifth outgoing coefficient is \(X\).
For \(y,z\), the two vanishing moments leave the functions
\[
 \frac{Y}{T(T-1)^2},\qquad \frac{Z}{T(T-1)^2}.
\]
Their third and fourth outgoing coefficients are respectively
\((Y,2Y)\) and \((Z,2Z)\). The two equations remaining from
\eqref{eq:D4-tail} are therefore
\[
 Z=\xi Y,\qquad X^2+3Y^2(2Y+2\xi^2Z)=1,
\]
or, using \(\xi^3=-1\), simply \(Z=\xi Y\) and \(X^2=1\).

To justify passage to the limit, use the inverse image of \(Z_\xi\)
in the product of the two ambient jet spaces. Take \(X,Y,Z\) to be
the normalized coefficients of the highest retained poles at \(1\).
They are the second input coefficients \(x_3,y_2,z_2\), so they
are bounded on every compact input set. Together with the four
vanishing \(x\)-moments and the two vanishing moments of each of
\(y,z\), they form linear coordinates on the eleven retained
principal coefficients. Indeed a rational function with the indicated
pole bounds and vanishing moments has constant numerator over the
common denominator, and its coefficient at the highest pole at \(1\)
determines the constant.

Keep the other nineteen coefficients as independent variables.
After inverting these fixed linear systems, higher pole terms
contribute errors tending to zero with all derivatives on compact
sets, by their strictly positive powers of \(c\). On returning to the
input coordinates the lower \(x\)-coefficients at each pole vanish
in the limit, as do \(y_1,z_1\) at both poles.
The two remaining equations converge to \(Z=\xi Y,\ X^2=1\)
after subtracting a multiple of \(Z-\xi Y\) in the second.
The two differentials are independent even at \(Y=0\).
The implicit function theorem therefore gives smooth convergence
on compact sets, with multiplicity one, to the disjoint union
\[
  \coprod_{\varepsilon=\pm1}
   \big(\{x_2=\varepsilon\}\times\A^8\big)
       \times\big(L_{\varepsilon,\xi}\times\A^{11}\big)
       \ \subset\ Y_4\times Y_6 .
\]
Here the vanishing lower input coefficients are understood.
Boundedness of the chosen free coordinates excludes further
branches meeting any fixed compact set.

Choose finite relative Alexander representatives of \(\alpha\)
and \(\beta\). Their exterior product has boundary disjoint from
\(R_4\times R_6\). Perturb this chain in the smooth ambient
product to be transverse to the limiting submanifolds, keeping
the boundary away from \(R_4\times R_6\). The perturbation and
its homotopy have compact support, so Lemma~\ref{fus:support}
also keeps the moving boundary disjoint from the inverse image
of \(Z_\xi\) for small \(c\). Smooth convergence preserves the
intersection number. By naturality of Alexander duality,
intersection with the two limiting pieces computes restriction
to them followed by the trace. The first factors give \(1,-1\)
and the second give the two line integrals in
\eqref{eq:D4-product}. This proves its first equality.
The divisor of the function \(z-\xi y\) on \(F\) is
\(L_{+,\xi}+L_{-,\xi}\), with multiplicity one on each component.
Its Borel--Moore homology class is zero, which gives the second equality.

It remains to determine the relations among the three line traces.
Compactify \(F\) to the smooth cubic surface
\[
 S=\{x^2w+y^3+z^3=w^3\}\subset\mathbb P^3.
\]
Its boundary consists of the three lines
\(M_i=\{w=0,z=\xi_i y\}\), where \(\xi_1,\xi_2,\xi_3\)
are the roots of \(-1\). Let \(\overline L_{\pm,i}\) denote the
projective closures of \(L_{\pm,\xi_i}\).
Their intersections with the boundary satisfy
\(\overline L_{\pm,i}\cdot M_j=\delta_{ij}\).
The hyperplane \(x=w\) cuts out \(\sum_i\overline L_{+,i}\),
while \(w=0\) cuts out \(\sum_iM_i\). Hence
\(\sum_i[L_{+,\xi_i}]=0\) in \(H_2^{\mathrm{BM}}(F;\Q)\).

If \(\sum_i c_i[L_{+,\xi_i}]=0\), the localization sequence for
\(S\setminus F\) implies that
\(\sum_i c_i[\overline L_{+,i}]\) is a linear combination of the
\([M_j]\). Intersect this relation with
\(\overline L_{+,j}-\overline L_{-,j}\).
Every boundary term has zero intersection. On the other side the
matrix is
\[
 \begin{pmatrix}-2&1&1\\1&-2&1\\1&1&-2\end{pmatrix}.
\]
Indeed a line on a smooth cubic surface has self-intersection \(-1\),
the two lines with the same index meet once on the boundary, and
distinct plus lines meet once whereas a plus line and a minus line
with different indices are disjoint. This matrix has kernel
\(\Q(1,1,1)\). The displayed sum is therefore the only relation.
The three integration functionals span a two-dimensional space, proving
the final assertion.
\end{example}

\subsection{Stabilization}

\begin{example}[Failure of stabilization in the log canonical case]
\label{ex:logcanonical-nonstability}
The maps \(D_m\) can fail to be surjective at arbitrarily large orders
for an isolated log canonical hypersurface. Consider the germ in \(\C^4\)
\[
 f(x,y)=x^6+x^2(y_1^2+y_2^2+y_3^2)+y_1^4+y_2^4+y_3^4 .
\]
Its gradient equations give \(y_i=0\) or \(y_i^2=-x^2/2\).
If \(k\) of the \(y_i\) are nonzero, the remaining equation is
\(x^3(6x^2-k)=0\). Thus zero is an isolated singularity.
For a positive weight with \(x\)-weight \(p\) and smallest \(y\)-weight
\(t\), the least monomial weight is
\[
 c=\min(6p,\,2p+2t,\,4t)\le p+3t\le p+\textstyle\sum_i\mathrm{wt}(y_i).
\]
The initial forms are nondegenerate on the torus, also after restriction
to any coordinate subspace. Indeed a pure sum of powers has nonvanishing
gradient on the torus. For a face with a term \(x^2y_i^2\) and no fourth
powers, one can use the \(y_i\) derivative. In the remaining mixed case
the form is \(x^2\sum_{i\in I}y_i^2+\sum_{i\in I}y_i^4\). At a
simultaneous zero of its \(y_i\) derivatives, all \(y_i^2=-x^2/2\)
for \(i\in I\), so its \(x\) derivative is nonzero. A toric log resolution
of the Newton polyhedron therefore resolves this germ
\cite[Theorem~12]{Howald}. The weight bound proves log canonicity
at zero. For the ordinary blowup the exceptional coefficient
after adjunction to the strict transform is \(3-4=-1\).
The projectivized tangent cone is generically reduced, since
its defining quartic is smooth on the dense torus and has no
coordinate factor. Thus at a general point of an exceptional
component the strict transform is smooth and this coefficient
shows that the hypersurface is not canonical.

Fix \(s\ge5\), put \(p=s-2\) and \(m=4s-4\). We show that
\(D_m:\AH_{m+1}^0(f)\to\AH_m^0(f)(-3)\)
fails to be surjective. Let \(B\) be the closed
subset of \(R_m\) where every individual monomial of \(f(\gamma)\)
has order at least \(m\). In \(B\) consider the locus \(P\) given by
\(\ord x=p\), \(\min_i\ord y_i=s\). It is open and closed in \(B\).
Indeed, adding the closed inequalities \(\ord x\ge p\) and
\(\ord y_i\ge s\) already forces the indicated equalities, because
\(6p,4s>m\) and \(2p+2s=m\). Conversely the open inequalities
\(\ord x\le p\), \(\min_i\ord y_i\le s\) force both equalities in \(B\),
by the lower bound on the orders of the terms \(x^2 y_i^2\).
On \(P\), with \(u=x_p\), \(v=u(y_{1,s},y_{2,s},y_{3,s})\), one has
\[
 P\simeq\C^*\times \{v_1^2+v_2^2+v_3^2=1\}
               \times\C^{4m-p-3s}.
\]
The residual cohomological degree in \(H_c^{6m}(P)\) is
\(2(p+3s-m)=4\). It contains the line
\(H_c^2(\C^*)\otimes H_c^2(\{\sum v_i^2=1\})\), with the affine trace
twist understood. Rotation \(t\mapsto\zeta_m t\), for
\(\zeta_m=\exp(2\pi\sqrt{-1}/m)\), sends \(v\) to
\(\zeta_m^{p+s}v=-v\). The quadric retracts equivariantly for this
involution to its real sphere \(S^2\): writing \(v=a+\sqrt{-1}b\)
identifies it with \(TS^2\) through \((a/|a|,b)\).
The antipodal map has degree \(-1\) on \(S^2\). Poincar\'e duality
therefore gives eigenvalue \(-1\) on that line.

For completeness, all compactly supported cohomology of \(R_m\setminus B\)
has trivial rotation action. Stratify by the exact order vector of the
individual coordinate jets, allowing a coordinate to be identically zero.
In a stratum, use only the nonzero coordinate jets, of orders \(w_i\).
Its initial form \(f_w\) has weight \(c<m\). Its leading coefficients
range over the smooth angular hypersurface \(f_w=0\) in the corresponding
torus. For \(1\le j\le m-c\) the condition on \(h_{c+j}\) is affine
linear in the fresh coefficients of orders \(w_i+j\) with row
\(\nabla f_w\). At least one entry of this row is nonzero, with
\(w_i\le c\), so the corresponding coefficient is available at every
step. The projections to the leading hypersurface form an equivariant
tower of affine bundles (free coefficients may be added at the last
step). Rotation acts trivially on its compact cohomology: on the base
it is in the connected action
\((z_i)\mapsto(\lambda^{w_i}z_i)\), \(\lambda\in\C^*\), and the affine
traces preserve the complex orientation. The finite order-vector
stratification admits a closed filtration by upper order conditions.
The localization sequences, and semisimplicity of rational
representations of the finite cyclic rotation group, give the asserted
triviality for \(R_m\setminus B\).
Localization now identifies the \((-1)\)-eigenspaces of
\(H_c^{6m}(R_m)\) and \(H_c^{6m}(B)\). The line from the open and closed
piece \(P\) survives. Since the image of \(D_m\) consists of monodromy
invariants, \(D_m\) fails to be surjective for every \(m=4s-4,\ s\ge5\).
\end{example}

\subsection{Obstructions to choosing bases}

\begin{example}[A stratum class killed by localization]
\label{ex:marked-death}
Let \(f=x^2+y^2+z^2\) and
\(F=\{x^2+y^2+z^2=1\}\). Then
\(R_2=F\times\C^3\), so \(\AH_2^0(f)=H_c^2(F;\Q)\).
Consider the closed subset
\(C=F\cap\{z=0\}\simeq\C^*\). It gives the closed stage
\(C\times\C^3\subset R_2\) obtained by blowing up the origin and
then a line in the exceptional plane transverse to the strict-transform
conic. Its degree-eight compactly supported cohomology is
\[
 H_c^8(C\times\C^3;\Q)=H_c^2(C;\Q)=\Q.
\]
Nevertheless the restriction
\(H_c^8(R_2;\Q)\to H_c^8(C\times\C^3;\Q)\) is zero.
Indeed, if \(i:C\hookrightarrow F\), then the integration formula
for a smooth divisor gives
\[
 \int_C i^*\alpha=\int_F\alpha\smile i_*1
 \qquad(\alpha\in H_c^2(F;\Q)).
\]
Here \(i_*1=c_1(\mathcal O_F(C))=0\), since \(C\) is the divisor
of the regular function \(z\). Integration identifies
\(H_c^2(C;\Q)\) with \(\Q\), proving the assertion. Therefore the
connecting map from this one-dimensional group to
\(H_c^9((F\setminus C)\times\C^3;\Q)\) is injective. An angular
class can thus fail to lift even in the first nonempty contact order.
\end{example}

\begin{example}[A germ with no invariant basis of lines]
\label{ex:marked-klein}
Let
\[
 g(x_0,\ldots,x_4)=\sum_{i\in\Z/5\Z}x_i^2x_{i+1},
 \qquad D=\{g=0\}\subset\mathbb P^4.
\]
The cubic threefold \(D\) is smooth. In fact its critical equations
are \(x_{i-1}^2+2x_ix_{i+1}=0\). If one coordinate is zero, they
force all coordinates to be zero. Otherwise their product gives
\(1=(-2)^5\), a contradiction.

At contact order four, write
\(\gamma=v_1t+v_2t^2+v_3t^3+v_4t^4\). Its equations are
\[
 g(v_1)=0,\qquad dg(v_1)v_2=1.
\]
Thus \(v_1\ne0\), and projection to \(v_1\) is an affine-space
bundle of rank fourteen over the punctured affine cone
\(C_D^\times=\{g=0\}\setminus\{0\}\). Let \(L\) be the link
of this cone for an invariant Hermitian norm. Since
\(C_D^\times\simeq(0,\infty)\times L\),
\[
 \AH_4^0(g)=H_c^{32}(R_4;\Q)
      \simeq H_c^4(C_D^\times;\Q)
      \simeq H^3(L;\Q)
      \simeq H^3(D;\Q).
\]
For the last isomorphism, use the circle-bundle Gysin sequence for
\(L\to D\). One has \(H^1(D;\Q)=0\), and multiplication by the
hyperplane class is an isomorphism
\(H^2(D;\Q)\to H^4(D;\Q)\).

The group \(G=\operatorname{PSL}_2(\mathbb F_{11})\) has a linear
action preserving \(g\) by \cite[Lemma~3.2 and Section~6]{Hartlieb},
after reversing the cyclic indexing. The action on
\(H^3(D;\C)\) is nontrivial.
For example, an element of order eleven is
\[
 \operatorname{diag}(\zeta,\zeta^9,\zeta^4,\zeta^3,\zeta^5),
 \qquad \zeta=\exp(2\pi i/11).
\]
The exponents satisfy \(2a_i+a_{i+1}\equiv0\pmod{11}\), so this
matrix preserves \(g\). Its fixed points in \(D\) are the five
coordinate points. Each is nondegenerate of index \(+1\), since the
eigenvalues in projective tangent coordinates are nontrivial
complex roots of unity. By the Lefschetz fixed point formula,
\[
  5=4-\operatorname{Tr}\bigl(g_{11}^*\mid H^3(D;\C)\bigr),
\]
where \(g_{11}\) denotes this automorphism and the four even
cohomology groups are generated by powers of the hyperplane class.
Thus the trace is \(-1\). The cubic threefold calculation in
Example~\ref{ex:cubic-product} gives \(\dim H^3(D;\C)=10\).

Suppose that \(G\) preserved a set of ten lines whose direct sum is
\(H^3(D;\C)\). Permuting the lines would give a homomorphism
\(G\to S_{10}\). Since \(G\) is simple and \(S_{10}\) has no
element of order eleven, the homomorphism would be trivial. Each line
would then define a character of the perfect group \(G\), hence a
trivial character. The representation on \(H^3(D;\C)\) would be
trivial, a contradiction. Consequently even an unordered basis of
lines of \(\AH_4^0(g)\) need not be preserved by the symmetries of the germ.
\end{example}

\begin{example}[An extension with unipotent monodromy]
\label{ex:marked-unipotent}
Fix distinct numbers \(a_1,\ldots,a_4\in\C\), and put
\[
 Q_4(X,Y)=\prod_{i=1}^4(X-a_iY),\qquad
 B_a(X,Y)=Q_4(X,Y)(X-aY)^2,
 \qquad a\in\C\setminus\{a_1,\ldots,a_4\}.
\]
In eleven variables consider the family
\[
 f_a(X,Y,u_1,\ldots,u_9)
       =B_a(X,Y)+\sum_{i=1}^9u_i^6+Y^7.
\]
Each \(f_a\) has an isolated critical point at the origin. To check
this, put \(g_a=B_a+Y^7\). If an irreducible factor occurred at
least twice in \(g_a\), it would divide both \(g_a\) and
\((X\partial_X+Y\partial_Y)g_a\). It would therefore divide
\[
 (X\partial_X+Y\partial_Y)g_a-6g_a=Y^7.
\]
It would have to be \(Y\), whereas \(Y\nmid B_a\). Thus the plane
curve germ \(g_a=0\) is reduced and has an isolated singularity.
The equations \(\partial f_a/\partial u_i=6u_i^5=0\) reduce the
critical locus of \(f_a\) to that of \(g_a\).

At order six the term \(Y^7\) does not contribute. Consequently
\[
 R_6(f_a)=F_a\times\C^{55},
 \qquad
 F_a=\left\{B_a+\sum_{i=1}^9u_i^6=1\right\}.
\]
The homogeneous Euler identity shows that \(F_a\) is smooth of
complex dimension ten. Poincar\'e duality and the natural
Sebastiani--Thom isomorphism give
\begin{equation}\label{eq:marked-unipotent-ST}
 \AH_6^0(f_a)\simeq H_{10}(F_a;\Q)
 \simeq H_1(\{B_a=1\};\Q)
           \otimes\widetilde H_0(\mu_6;\Q)^{\otimes9},
\end{equation}
where \(\mu_6=\{z\in\C:z^6=1\}\).
We justify the identification in families, since the binary
polynomial has a nonisolated critical locus.

Near \(a_0\) choose a continuous family of homeomorphisms
\(\psi_a\) of \(\mathbb P^1\), equal to the identity near the
four simple roots and infinity, and to translation by \(a-a_0\)
near \(a_0\). One obtains these by cutting off the translation
in a small disk. The homogeneous lift
\(P_a(X,Y)=(Y\psi_a(X/Y),Y)\) extends by the identity near
the direction \(Y=0\). The ratio
\(B_{a_0}/(B_a\circ P_a)\) descends to a continuous nonvanishing
function on \(\mathbb P^1\), since the vanishing factors cancel
in the specified charts. Taking its sixth root near one gives
a homogeneous homeomorphism
\[
 H_a=\left(\frac{B_{a_0}}{B_a\circ P_a}\right)^{1/6}P_a,
 \qquad B_a\circ H_a=B_{a_0},
\]
where the root acts by scalar multiplication. Indeed \(H_a\) covers \(\psi_a\) and is an invertible linear
map on each line. These trivializations extend by the identity
on the nine remaining coordinates.

Apply the Sebastiani--Thom isomorphism of \cite{MasseyST}
to \(B_a\), viewed as a function of \((a,X,Y)\), and to
\(\sum_i u_i^6\), and restrict the vanishing cycles to the
parameter axis. The local trivializations identify the stalks
with the vanishing cohomology in each fiber. Homogeneity
identifies this with the reduced cohomology of the global
level one. Indeed positive radial scaling identifies that level
with the page of the Milnor fibration. On the sphere the maps
induced by \(H_a\) are normalized by positive radial scaling,
so these identifications are compatible with transport. Each added sixth power suspends once and
contributes the constant reduced cohomology of \(\mu_6\).
Dualizing gives \eqref{eq:marked-unipotent-ST} as local systems.

The curve \(\{B_a=1\}\) is a cyclic degree-six cover of
\(\mathbb P^1\setminus\{a_1,\ldots,a_4,a\}\). Divide by its
subgroup of deck transformations of order three. The quotient is
\[
 U_a=E\setminus\{q_1,\ldots,q_4,p_+(a),p_-(a)\},
\]
where \(E\to\mathbb P^1\) is the fixed double cover branched at
\(a_1,\ldots,a_4\), \(q_i\) is the ramification point over \(a_i\),
and \(p_\pm(a)\) are the two points over \(a\). In the affine
coordinate \(x=X/Y\), the double cover has equation
\(y^2=Q_4(x,1)\). On the sextic cover one may take
\(y=(Y^3(x-a))^{-1}\), which verifies the quotient description.
The curve \(E\) has genus one. Transfer for the finite unramified
cover realizes \(H_1(U_a;\Q)\) as a monodromy-invariant direct
summand of \(H_1(\{B_a=1\};\Q)\).

After passing to the double cover of the parameter space that labels
\(p_+\) and \(p_-\), there is an exact sequence of local systems
\begin{equation}\label{eq:marked-unipotent-extension}
 0\longrightarrow
 \Q\langle c_1,\ldots,c_4,c_+,c_-\rangle/
       \langle c_1+\cdots+c_4+c_++c_-\rangle
 \longrightarrow H_1(U_a;\Q)
 \longrightarrow H_1(E;\Q)\longrightarrow0.
\end{equation}
The symbols \(c_i,c_+,c_-\) are the positively oriented small loops
around the six punctures. Both end local systems are constant.

Choose a loop of \(p_+\) in \(E\) whose homology class
\(\alpha\in H_1(E;\Z)\) is nonzero, avoiding the ramification points
and the points over infinity. Its projection is a loop of admissible
parameters. The deck involution acts as \(-1\) on \(H_1(E;\Z)\),
so \(p_-\) follows a loop of class \(-\alpha\). Transporting an
absolute cycle through these moving punctures fixes each puncture
loop and acts on a lift of \(v\in H_1(E;\Q)\) by
\begin{equation}\label{eq:marked-point-push}
 \widetilde v\longmapsto
 \widetilde v+\langle v,\alpha\rangle(c_+-c_-),
\end{equation}
up to a common choice of intersection sign. Here
\(\langle-,-\rangle\) is the oriented intersection pairing on
\(H_1(E;\Q)\). To verify the formula, represent the two paths and
the cycle by transverse curves. Every crossing of the moving puncture
with the cycle inserts its signed small puncture loop. Summing the
crossings gives the displayed intersection numbers.

The map in \eqref{eq:marked-point-push} is \(1+N\), with
\(N^2=0\) and \(N\ne0\). Indeed, \(N\) vanishes on the puncture
subspace, while a class \(v\) with
\(\langle v,\alpha\rangle\ne0\) has nonzero image, since
\(c_+-c_-\ne0\). Every finite-index subgroup of the parameter
fundamental group contains a positive power of this loop. Its action
is \((1+N)^k=1+kN\), which remains nontrivial. Therefore
\eqref{eq:marked-unipotent-extension} has no flat splitting after
any finite cover.

The same monodromy also obstructs a flat set of basis lines in the
full group \(\AH_6^0(f_a)\). If a linear map permutes finitely many basis
lines, some positive power is diagonal and hence diagonalizable.
A restriction of a diagonalizable map to an invariant subspace is
diagonalizable. This contradicts the nontrivial unipotent action on
the summand just constructed. Thus recording only finitely many
branch or sheet labels cannot replace the paths and lift choices
in Theorem~\ref{thm:angular-polar-basis}.
\end{example}

\section{The plane cusp as an example}\label{sec:plane-cusp}

For \(f(x,y)=y^2-x^3\) the cusp already gives nonzero products
with distinct multiplicities in small orders. We compute them in
all orders, first with angular coefficient one and then with a
variable angular coefficient. Here \(N=2\), \(d=1\) and
\[
  \AH_m^j(f)=H_c^{2m+j}(R_m;\Q)
\]
for the reduced contact loci of \eqref{eq:intro-R}.
The order-zero summand is the scalar unit.

\subsection{The restricted algebra}\label{cusp:algebra}
Write
$F=\{(X,Y)\in\C^2:Y^2-X^3=1\}$.
The smooth compactification \(E\) of \(F\) is elliptic with
one point at infinity. Extension by zero identifies \(H_c^1(F)\)
with \(H^1(E)\) and preserves the cup pairing. Choose
\(\alpha,\beta\in H_c^1(F;\Q)\) with
\(\int_F\alpha\smile\beta=1\), and let \(\tau\in H_c^2(F;\Q)\)
have integral one.

\begin{example}[Restricted fusion for the cusp]\label{ex:cusp-arc-table}
The positive-order part of $\AH^*(f)$ has the following homogeneous
basis. In the last two rows $m>6k$, and in the rows involving $p,q,r$ the
integer $k$ is nonnegative.
\begin{equation}\label{cusp:basis}
\begin{array}{c|c|c|c}
\text{classes}&\text{indices}&\text{contact order}&\text{degree }j\\ \hline
 \alpha_k,\beta_k&k\ge1&6k&2k+1\\
 \tau_k&k\ge1&6k&2k+2\\
 p_{k,\varepsilon}&k\ge0,\ \varepsilon\in\{1,-1\}&6k+2&2k+2\\
 q_{k,\zeta}&k\ge0,\ \zeta^3=-1&6k+3&2k+2\\
 r_{k,\varepsilon}&k\ge0,\ \varepsilon\in\{1,-1\}&6k+4&2k+2\\
 u_{k,m}&k\ge1,\ m>6k&m&2k+1\\
 t_{k,m}&k\ge1,\ m>6k&m&2k+2
\end{array}
\end{equation}
Every $\tau_k$, $u_{k,m}$, and $t_{k,m}$ annihilates the positive-order
ideal. The nonzero products, together with those obtained by graded
commutativity, are
\begin{equation}\label{cusp:odd-products}
 \alpha_k\star\beta_\ell=\tau_{k+\ell},\qquad
 \beta_k\star\alpha_\ell=-\tau_{k+\ell}\qquad(k,\ell\ge1)
\end{equation}
and, writing $K=k+\ell+1$,
\begin{equation}\label{cusp:point-products}
\begin{aligned}
 p_{k,\varepsilon}\star r_{\ell,\eta}
       &=\delta_{\varepsilon,\eta}\tau_K,\\
 q_{k,\zeta}\star q_{\ell,\xi}
       &=\delta_{\zeta,\xi}\tau_K,\\
 q_{k,\zeta}\star r_{\ell,\varepsilon}
       &=t_{K,6K+1},\\
 r_{k,\varepsilon}\star r_{\ell,\varepsilon}
       &=p_{K,\varepsilon},\\
 r_{k,\varepsilon}\star r_{\ell,-\varepsilon}
       &=3t_{K,6K+2}.
\end{aligned}
\end{equation}
Here $\delta_{a,b}$ is $1$ for $a=b$ and $0$ otherwise.
The remaining products in positive orders vanish. The degrees in
\eqref{cusp:basis} give \(\AH^0(f)=\Q1\).
\end{example}

\subsection{The components in every contact order}
For \(m>6k\), define
\[
 B_{m,k}=\{\gamma\in R_m:\ord_t x=2k,\ \ord_t y=3k\},
 \qquad k\ge1.
\]
Define also the terminal subset
\[
 Z_m=\{\gamma\in R_m:\ord_t x\ge\lceil m/3\rceil,
                         \ \ord_t y\ge\lceil m/2\rceil\}.
\]
An identically zero coordinate has order $+\infty$. Comparing the two
lowest terms of $y^2-x^3$ shows that these subsets partition $R_m$.
If either $3\ord_t x$ or $2\ord_t y$ is smaller than $m$, both are
$6k<m$, and their leading coefficients cancel. Otherwise the jet lies
in $Z_m$.

To identify these subsets with the resolution packages, use the chart
$x=u^2v$, $y=u^3v$ near the meeting point of the rupture divisor and
the strict transform. Here $f=u^6v^2(1-v)$. A jet in $B_{m,k}$ has
$\ord_tu=k$ and $\ord_t(1-v)=m-6k$. Indeed
\(u=y/x\) and \(v=x^3/y^2\) on the punctured arc.
The pair \((k,m-6k)\) lies on a ray of an \(m\)-separating
subdivision. Indeed, a lift meeting an intersection of two boundary
divisors would have order at least the sum of their multiplicities,
which exceeds \(m\). Distinct \(k\) give distinct rays.
The terminal subset is the remaining rupture package,
including the two end chains when present. By
\cite[Theorem~3.5 and Corollary~3.7]{BDL} the finite-jet
images of these packages are open and closed. Hence each
contributes a direct summand of \(H_c^*(R_m)\).

On $B_{m,k}$ write $x_{2k}=a^2$ and $y_{3k}=a^3$, with $a\in\C^*$.
The parameter is unique, since $a=y_{3k}/x_{2k}$. Successive contact
equations solve for $y_{3k+1},\ldots,y_{m-3k}$ with invertible linear
coefficient $2a^3$. The coefficients $x_{2k+1},\ldots,x_m$ and
$y_{m-3k+1},\ldots,y_m$ are free. Thus
\begin{equation}\label{cusp:tail-variety}
 B_{m,k}\simeq\C^*\times\C^{m+k}.
\end{equation}
The two compactly supported degrees of $\C^*$ give $u_{k,m}$ and
$t_{k,m}$ in shifted degrees $2k+1$ and $2k+2$, respectively. Normalize
$t_{k,m}$ by the complex orientation and trace one. Choose the sign of
$u_{k,m}$ by the positively oriented circle in the $a$-coordinate under
Poincar\'e duality.

Directly from the remaining leading-coefficient equation,
\begin{equation}\label{cusp:terminal-varieties}
\begin{array}{c|c}
m&Z_m\\ \hline
6k\ (k\ge1)&F\times\C^{7k}\\
6k+2&\{\varepsilon:\varepsilon^2=1\}\times\C^{7k+3}\\
6k+3&\{\zeta:\zeta^3=-1\}\times\C^{7k+4}\\
6k+4&\{\varepsilon:\varepsilon^2=1\}\times\C^{7k+5}\\
6k+1\text{ or }6k+5&\varnothing.
\end{array}
\end{equation}
For example, at order $6k+2$ the coefficient $y_{3k+1}$ equals
$\varepsilon$, whereas $x$ starts at order at least $2k+1$.
Integration over the affine factors identifies the first row with
$H_c^*(F)$ and defines $\alpha_k,\beta_k,\tau_k$. The trace-one
orientation classes of the components in the next three rows define
$p_{k,\varepsilon},q_{k,\zeta},r_{k,\varepsilon}$. Equations
\eqref{cusp:tail-variety} and \eqref{cusp:terminal-varieties}
now give all the classes and degrees of \eqref{cusp:basis}.

\subsection{Products of terminal classes}

At contact order $m$, a terminal class has a relative Alexander
representative supported in the linear coefficient space
\begin{equation}\label{cusp:terminal-normal-bounds}
 \deg_t x\le\lfloor m/3\rfloor,\qquad
 \deg_t y\le\lfloor m/2\rfloor.
\end{equation}
For a point component, this is a small complex normal disk at its
leading monomial jet. At order $6k$, take a normal disk to $F$ in the
space of these coefficients and fiber it over a finite cycle in $F$.
Such cycles may be chosen to avoid any prescribed finite set of points.
The normal disk has complex dimension $5k-1$. A point of $F$ represents
$\tau_k$, and the compact one-cycles dual to $\alpha,\beta$ represent
$\alpha_k,\beta_k$. The other normal dimensions are $5k+1$, $5k+2$,
and $5k+3$ at orders $6k+2$, $6k+3$, and $6k+4$, respectively. These
are precisely the codimensions of the corresponding reduced components
of $R_m$ in the $2m$-dimensional coefficient space.

Apply \eqref{fus:psi} with the two poles at $0,L$, where $L>0$.
The root convention \eqref{fus:parameters} gives the normalized scales
\[
 \epsilon_1=\exp\bigl(-n(\log L+\pi i)/m\bigr),\qquad
 \epsilon_2=L^{-m/n}.
\]
Thus $\epsilon_1^m(-L)^n=\epsilon_2^nL^m=1$. Let $R_x(T),R_y(T)$
be the rational coordinates obtained from the two normal representatives
by principal parts. Put $M=m+n$ and $B(T)=T^m(T-L)^n$. The bounds
\eqref{cusp:terminal-normal-bounds} imply that
$B(R_y^2-R_x^3)$ is a polynomial. The outgoing contact condition says
that its polynomial part is $1$, hence
\begin{equation}\label{cusp:exact-rational-equation}
 B(T)\bigl(R_y(T)^2-R_x(T)^3\bigr)=1.
\end{equation}
The equations below therefore compute actual relative intersections,
not just leading terms of the collision.

For two periodic inputs of orders $6k,6\ell$, all possible products
except odd--odd products vanish by the degrees in \eqref{cusp:basis}.
For an odd--odd product, only the terminal top class at order
$6(k+\ell)$ can occur. The outgoing orders and the pole bounds force
\[
 R_x=\frac{X}{T^{2k}(T-L)^{2\ell}},\qquad
 R_y=\frac{Y}{T^{3k}(T-L)^{3\ell}},\qquad Y^2-X^3=1.
\]
After dividing by the indicated scale powers, the two incoming
leading points are both \((X,Y)\). The moment conditions giving these numerators are independent
linear equations by uniqueness of partial fractions. The remaining
equation cuts out the smooth curve \(F\), and each input projection
on the leading coefficients is the identity on this curve. We may
therefore take transverse compact one-cycles in \(F\) and compute
by restriction to the diagonal. By the sign convention
of Section~\ref{fus:section}, the exterior product of the two
odd relative representatives carries a minus sign. It cancels
the Koszul sign for the exterior product under Alexander duality.
With the affine traces of Remark~\ref{rem:leading-dr}, the
coefficient is therefore
\[
   \int_F\alpha\smile\beta=1 .
\]
This gives \eqref{cusp:odd-products}, including its sign on
reversing the inputs, and
\(\alpha_k\star\alpha_\ell=\beta_k\star\beta_\ell=0\).

A periodic input and a point input have total degree exceeding
the largest degree at their output order. Their product vanishes.
For two point inputs, the degrees leave only the five cases in
\eqref{cusp:point-products}. For a $p$-input and an $r$-input, the
outgoing terminal order of $x$ exceeds its total pole capacity.
Consequently $R_x=0$. Equation \eqref{cusp:exact-rational-equation}
then leaves a single sign for $R_y$, and the incoming signs must agree.
The reduced terminal equations are transverse normal-coordinate
equations, followed by the simple equation $Y^2=1$. Thus the
intersection number is one for matching signs and zero otherwise.
The same argument for two $q$-inputs gives $R_y=0$ and the simple
equation $X^3=-1$. It proves the first two rows of
\eqref{cusp:point-products}.

For the remaining two pairs it is useful to retain all coefficients.
For $m=6k+3$, $n=6\ell+4$, put $K=k+\ell+1$. The only possible
output is $t_{K,6K+1}$. Its orders and the pole bounds give
\[
 R_x=\frac{C}{T^{2k+1}(T-L)^{2\ell+1}},\qquad
 R_y=\frac{D}{T^{3k+1}(T-L)^{3\ell+2}}.
\]
Equation \eqref{cusp:exact-rational-equation} becomes
\[
 (D^2-C^3)T+LC^3=1,
 \qquad\text{or equivalently}\qquad C^3=D^2=L^{-1}.
\]
The normalized first \(x\)-label is
\(C(-L)^{-(2\ell+1)}\epsilon_1^{-(2k+1)}\), with cube
\(-LC^3=-1\). The second \(y\)-label is
\(D L^{-(3k+1)}\epsilon_2^{-(3\ell+2)}\), with square
\(LD^2=1\). Thus the six solutions realize each ordered pair
once. The Jacobian is invertible at every solution, so each
local degree is \(+1\)
by complex orientation. This gives
$q_{k,\zeta}\star r_{\ell,\varepsilon}=t_{K,6K+1}$.

For $m=6k+4$, $n=6\ell+4$, the possible outputs are the two terminal
classes $p_{K,\varepsilon}$ and $t_{K,6K+2}$, again with
$K=k+\ell+1$. For a tail output the rational functions have the form
\[
 R_x=\frac{C}{T^{2k+1}(T-L)^{2\ell+1}},\qquad
 R_y=\frac{DT+E}{T^{3k+2}(T-L)^{3\ell+2}},\qquad C\ne0.
\]
The exact equations are
\begin{equation}\label{cusp:four-four-equations}
 D^2=C^3,\qquad D(2E+LD)=0,\qquad E^2=1.
\end{equation}
The normalized input signs are $E$ and $E+LD$. If the signs are
opposite, then
\[
 D=-2E/L,\qquad C^3=4/L^2.
\]
The other normal equations are transverse. Their traces are one,
and the remaining de Rham residue is
\[
 \sum_{C^3=4/L^2}\operatorname{Res}_{z=C}
              \frac{3z^2\,dz}{z^3-4/L^2}=3.
\]
Each root is simple, so every summand is one in the complex-oriented
normalization. If the signs agree, no solution with $C\ne0$ exists. The
terminal output has $R_x=0$ and $D=0$. Indeed its reduced
equations impose $C=0$ and $D=0$ linearly, so $E^2=1$ gives
one transverse intersection with the component labelled $E$.
The cubic equation in \eqref{cusp:four-four-equations} was derived
for the tail and contributes no multiplicity here. This proves the last two
rows of \eqref{cusp:point-products}.

These are intersections with the chosen small normal disks
for all sufficiently large \(L\). To see the convergence directly,
expand the denominators at each pole in the local coordinate
\((T-b_i)/\epsilon_i\), with \(b_1=0,b_2=L\). Each step below
the leading pole of a constant numerator gains a factor
\(O(|\epsilon_i|/L)\). In the \(r,r\) case the linear numerator
has \(D=O(1/L)\), so its variation satisfies the same estimate.
For \(q,r\) the unused leading \(y\)-coefficient at the first
pole and \(x\)-coefficient at the second tend to zero. Their
absolute values are respectively
\((|\epsilon_1|/L)^{1/2}\) and \((|\epsilon_2|/L)^{1/3}\)
when those poles are present. For \(r,r\) the unused leading
\(x\)-coefficients are \(O((|\epsilon_i|/L)^{1/3})\).
The periodic calculation has the same convergence uniformly
over the compact cycles. Conversely the pole bounds and
\eqref{cusp:exact-rational-equation} force every intersection
into the described loci. Lemma~\ref{fus:support} makes the
result independent of the sufficiently large separation.

\subsection{Products with a tail class}

Use the section of \eqref{cusp:tail-variety}
\begin{equation}\label{cusp:tail-section}
 x=a^2t^{2k},\qquad
 y=a^3t^{3k}+(2a^3)^{-1}t^{m-3k},\qquad a\in\C^*.
\end{equation}
Indeed its square minus $x^3$ equals $t^m$ modulo $t^{m+1}$ because
$m>6k$. Vary the coefficients
\[
 x_1,\ldots,x_{2k-1},\qquad
 y_1,\ldots,y_{m-3k}
\]
in a small normal disk. These are $m-k-1$ independent complex normal
directions. The coefficient $x_{2k}=a^2$ is fixed and nonzero. Fiber
the disk over a point of $\C^*$ for $t_{k,m}$ and over a positive
circle for $u_{k,m}$. These represent the Alexander duals of the
corresponding tail classes. In either case
\begin{equation}\label{cusp:tail-pole-bound}
 \deg_t x\le2k,\qquad |x_{2k}|\text{ is bounded away from zero}.
\end{equation}

Suppose first that the other input is a terminal point class of order
$n=6\ell+r$, with $r\in\{2,3,4\}$. The total $x$-pole capacity is
\[
 A=2k+\lfloor n/3\rfloor.
\]
A tail output of level at most $k+\ell$ has degree at most
$2(k+\ell)+2$, smaller than the input degree. Every remaining tail
has $x$-order greater than $A$. The terminal output, if present, has
$x$-order at least $\lceil(m+n)/3\rceil>A$, since $m>6k$.
A rational function vanishing at infinity to order greater than its
total pole capacity is identically zero. Applied to $R_x$, this
contradicts its nonzero principal coefficient at the first pole in
\eqref{cusp:tail-pole-bound}. Thus this product is zero.

The same argument applies when the second input is $\tau_\ell$, or
when one input is $t_{k,m}$ and the other is any periodic or tail
class. The capacity is $2k+2\ell$ both for two tail inputs and
for a tail and a periodic input of order $6\ell$. The only cases not
already excluded are
\[
 u_{k,m}\star u_{\ell,n},\qquad
 u_{k,m}\star\alpha_\ell,\qquad
 u_{k,m}\star\beta_\ell.
\]
The preceding pole bound excludes every terminal output. Among tail
outputs, degree considerations leave only the top class of level
$k+\ell$ as a possible output.

For two tail inputs, this remaining output forces
\[
 R_x(T)=\frac{C}{T^{2k}(T-L)^{2\ell}},\qquad C\ne0.
\]
Let $a,b\in\C^*$ be the two section parameters. Comparing the
highest principal coefficients at the two poles gives
\begin{equation}\label{cusp:ratio-escape}
 \frac{|a|^2}{|b|^2}
   =L^{2(m+n)(k/m-\ell/n)}.
\end{equation}
If $k/m\ne\ell/n$, the right side tends to zero or infinity as
$L\to\infty$, whereas the left side ranges in a fixed compact subset
of $\R_{>0}$. There is no intersection for large $L$. If
$k/m=\ell/n$, represent the two positively oriented base circles by
circles of distinct radii. They represent the same respective
homology generators, but make \eqref{cusp:ratio-escape} impossible.
Thus $u_{k,m}\star u_{\ell,n}=0$ also in this case.

For a periodic odd input, represent its compact one-cycle in $F$ away
from the finitely many points with $X=0$. Its leading $x$-coefficient
then has modulus bounded above and away from zero. The same coefficient
comparison applies, with $|b|^2$ replaced by this modulus and
$n=6\ell$. Now $k/m<1/6=\ell/n$, so the right side of
\eqref{cusp:ratio-escape} tends to zero. This proves the vanishing of
the other two products.

Since the output packages are open and closed, these exclusions
give vanishing on the whole contact locus. This completes the
calculation in Example~\ref{ex:cusp-arc-table}.

\subsection{Source monodromy and the unrestricted cusp algebra}
\label{cusp:unrestricted}

\begin{example}[The unrestricted cusp BV algebra]
\label{ex:cusp-unrestricted}
For \(k\ge0\), put
\[
 \bar p_k=p_{k,1}+p_{k,-1},\qquad
 \bar q_k=\sum_{\zeta^3=-1}q_{k,\zeta},\qquad
 \bar r_k=r_{k,1}+r_{k,-1}.
\]
A homogeneous basis of the positive-order part of the invariant
subalgebra \(C\) consists of
\[
 \bar p_k,\ \bar q_k,\ \bar r_k\quad(k\ge0),\qquad
 \tau_k\quad(k\ge1),\qquad
 u_{k,m},\ t_{k,m}\quad(k\ge1,\ m>6k).
\]
The contact orders and degrees are those of the corresponding rows
in \eqref{cusp:basis}. Writing \(K=k+\ell+1\), the only nonzero
products between these positive-order basis vectors are
\begin{equation}\label{eq:cusp-invariant-table}
 \begin{aligned}
 \bar p_k\star \bar r_\ell&=2\tau_K,&
 \bar q_k\star \bar q_\ell&=3\tau_K,\\
 \bar q_k\star \bar r_\ell&=6t_{K,6K+1},&
 \bar r_k\star \bar r_\ell&=\bar p_K+6t_{K,6K+2},
 \end{aligned}
\end{equation}
and those obtained by graded commutativity.
The classes \(\tau_k,u_{k,m},t_{k,m}\) annihilate every
positive-order class.

The complete unrestricted algebra has, in each positive contact
order, this basis and its \(\vartheta\)-copies. Its product is
\eqref{unres:product}, and
\begin{equation}\label{eq:cusp-bv}
 \begin{aligned}
 \Delta(\vartheta \bar p_k)&=(6k+2)\bar p_k,&
 \Delta(\vartheta \bar q_k)&=(6k+3)\bar q_k,\\
 \Delta(\vartheta \bar r_k)&=(6k+4)\bar r_k,&
 \Delta(\vartheta\tau_k)&=6k\tau_k,\\
 \Delta(\vartheta u_{k,m})&=m u_{k,m},&
 \Delta(\vartheta t_{k,m})&=m t_{k,m}.
 \end{aligned}
\end{equation}
The operator \(\Delta\) vanishes on the basis vectors without
\(\vartheta\) and on the unit.
\end{example}

\noindent\emph{Source monodromy.}
Write \(\zeta_m=\exp(2\pi i/m)\). The coefficient of \(t^a\) in
an input jet is multiplied by \(\zeta_m^a\) under \(T_m\).
At contact order \(6k+2\), the label of a terminal component is
\(y_{3k+1}=\varepsilon\). Since
\(\zeta_{6k+2}^{3k+1}=-1\), the two components are exchanged.
The same calculation with \(y_{3k+2}\) exchanges the two terminal
components at order \(6k+4\). At order \(6k+3\), the label
\(x_{2k+1}\) is multiplied by \(\exp(2\pi i/3)\), so the three
components are cyclically permuted. On the trace-one classes
pullback acts by the inverse permutation,
\(T_{6k+3}^*q_{k,\zeta}=q_{k,e^{-2\pi i/3}\zeta}\).
The three invariant spaces thus have bases
\(\bar p_k,\bar q_k,\bar r_k\), respectively.

At contact order \(6k\), the action on the angular curve \(F\) is
\[
 (X,Y)\longmapsto(\exp(2\pi i/3)X,-Y).
\]
It extends to the elliptic compactification and multiplies its
holomorphic differential \(dX/Y\) by
\(-\exp(2\pi i/3)=\exp(-\pi i/3)\). Its two eigenvalues on
\(H_c^1(F;\C)\) are consequently \(\exp(\pi i/3)\) and
\(\exp(-\pi i/3)\). This group has no invariants. The trace-one
class in \(H_c^2(F)\), and hence \(\tau_k\), is fixed.
Finally the tail parameter in \eqref{cusp:tail-variety} is
\(a=y_{3k}/x_{2k}\), so source rotation sends
\(a\mapsto\zeta_m^k a\). Multiplication by a nonzero complex number
acts trivially on \(H_c^*(\mathbb G_m;\Q)\). Naturality of the affine
trace therefore fixes both \(u_{k,m}\) and \(t_{k,m}\).
This proves the complete invariant-basis assertion.

\smallskip\noindent\emph{Fusion and rotation.}
Expand the orbit sums using \eqref{cusp:point-products}. For \(\bar p_k\bar r_\ell\)
exactly two matching-sign terms survive, and for \(\bar q_k\bar q_\ell\) exactly
three equal-label terms survive. All six terms of \(\bar q_k\bar r_\ell\)
are \(t_{K,6K+1}\). In \(\bar r_k\bar r_\ell\), the two equal-sign terms
sum to \(\bar p_K\), while the two opposite-sign terms contribute
\(6t_{K,6K+2}\). This gives \eqref{eq:cusp-invariant-table}. Every
other product vanishes by Example~\ref{ex:cusp-arc-table}.
Theorem~\ref{thm:unrestricted-bv} supplies the doubled basis, product,
and \eqref{eq:cusp-bv}.

For example, the bracket convention \eqref{unres:bracket} gives
\[
 \{\bar q_0,\vartheta \bar r_0\}=18t_{1,7}\ne0.
\]
Averaging over the source rotations is not multiplicative.
Indeed \(\alpha_k\) and \(\beta_\ell\) average to zero while
their product \(\tau_{k+\ell}\) is fixed.

\end{document}